\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,booktabs,xcolor}
\usepackage[a4paper,textwidth=157mm,top=27mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{RGB}{17,70,98}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,pdftitle={Point counts, Frobenius powers and isogenies of abelian varieties},
pdfauthor={Wenxuan Chen},pdfsubject={Arithmetic geometry}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}

\newcommand{\OO}{\mathcal O}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\Kbar}{\overline K}
\newcommand{\eps}{\varepsilon}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\conn}{\mathrm{conn}}
\newcommand{\one}{\mathbf 1}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\Cl}{Cl}

\title[Point counts, Frobenius powers and isogenies]{Point counts, Frobenius powers and isogenies\\ of abelian varieties}
\author{Wenxuan Chen}
\date{20 December 2026}

\begin{document}
\begin{abstract}
Let $A$ and $B$ be abelian varieties over a number field.
Outside a single set of good places of density zero, equality
of their point counts over any one finite extension of the
residue field implies isogeny over that extension. The degree
can be chosen after the place, without a bound.
For geometrically nonisogenous varieties of dimension $g$, the
density of places admitting such an equality is at most $1-1/(2g)$.
We attain this bound at degree one in every dimension, classify
the densities near it, and realize every rational density as the
dimension varies. On a cyclic subgroup of the component group
we determine all possible patterns of equality of power traces
and point counts. If the geometric endomorphisms of one variety
are defined over the ground field, agreement of one Frobenius
power trace at each place of a set of positive upper density
implies potential isogeny in equal dimension.
The proofs use a sieve over all positive powers.
Separately, using a truncated height inequality of OpenAI, we
characterize the sufficiently large extension degrees for which
a single count determines the isogeny class over the original
finite field.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Two elliptic curves over a finite field are isogenous if they have the
same number of points. In higher dimension this fails, even for ordinary
abelian surfaces over arbitrarily large finite fields
\cite[Lemma~7.1]{CK}. We study two ways in which a single point count
can still detect an isogeny. The first fixes a pair of abelian varieties
and varies the place of reduction. The second fixes only a dimension
bound and uses a sufficiently large extension degree.

Let $K$ be a number field. Write $k_v$ for the residue field of a finite
place $v$, $q_v=\#k_v$, and $k_{v,a}$ for the extension of degree $a$
inside a chosen algebraic closure. We always take $a\geq 1$.
For an abelian variety $A/K$ and a place of good reduction put
\[
 P_{A,v,a}(u)=\det(1-u F_{A,v}^{a}),\qquad
 N_{A,v}(a)=P_{A,v,a}(1)=\#A_v(k_{v,a}),\qquad
 t_{A,v}(a)=\Tr(F_{A,v}^{a}).
\]
Here $F_{A,v}$ denotes arithmetic Frobenius on the rational Tate module,
at a prime different from the residue characteristic.
We use $\sim_k$ for isogeny over $k$. Densities are natural densities
of prime ideals ordered by norm. All sets of places in comparisons are
restricted to common good reduction.

\subsection{One count after reduction}

\begin{theorem}\label{thm:local}
Fix two abelian varieties $A,B$ over $K$. Outside one set of places
of density zero, for every $a\geq 1$,
\[
 N_{A,v}(a)=N_{B,v}(a)
 \quad\Longleftrightarrow\quad
 P_{A,v,a}=P_{B,v,a}
 \quad\Longleftrightarrow\quad
 A_v\sim_{k_{v,a}} B_v .
\]
Let $\Sigma$ be the component group of the algebraic monodromy group
of $A\times B$. For each $\sigma\in\Sigma$ of order $f$ there is a
set $D_\sigma$ of divisors of $f^2$ such that, at every retained place
of Frobenius class $[\sigma]$, these conditions hold exactly when
some $d\in D_\sigma$ divides $a$.
\end{theorem}

The exceptional set depends on the pair. The result makes no
assumption on endomorphisms, simplicity or connectedness.
Even for abelian surfaces the degree matters. In an example over
$\Q$ the reductions are isogenous over $k_v$ at a proportion $5/16$
of the primes. At a further $4/16$ they become isogenous exactly
in degrees divisible by eight. At the remaining $7/16$ they never
become isogenous, up to a set of density zero
(Proposition~\ref{prop:surface}).

The exponent $f^2$ is sharp for every $f$. Every set allowed by
the divisibility description occurs on a component of order $f$.
We also characterize and realize the possible tables simultaneously
on that component and all its powers (Theorem~\ref{thm:realization}).
For a cyclic component group of order $p^e$ there are exactly
$\binom{2e+2}{e+1}$ point count tables.

\subsection{A sharp density threshold}

Put $E_A=\End_{\Kbar}(A)\otimes_\Z\Q$ and let $Z(E_A)$ be its centre.
A subalgebra of $E_A$ is said to be defined over $K$ when $\Gal(\Kbar/K)$
fixes it pointwise. Write
\[
 \mathcal P(A,B)=\{v:\ \exists a\geq 1,\ N_{A,v}(a)=N_{B,v}(a)\},
 \qquad
 \mathcal T(A,B)=\{v:\ \exists a\geq 1,\ t_{A,v}(a)=t_{B,v}(a)\}.
\]
Both sets have natural densities. The first has the same density as the
set of places at which the reductions are geometrically isogenous.

\begin{theorem}\label{thm:density}
Let $\dim A=\dim B=g\geq 1$. If $A\not\sim_{\Kbar}B$, then
\[
 \operatorname{dens}\mathcal P(A,B)\leq 1-\frac{1}{2g}.
\]
If $E_A$ is commutative the same bound holds for $\mathcal T(A,B)$.
For every $g$ there exist a number field and two geometrically simple,
geometrically nonisogenous abelian varieties of dimension $g$ with
commutative geometric endomorphism algebras attaining both bounds.
For these pairs even the set where $A_v\sim_{k_v}B_v$ has density
$1-1/(2g)$.
\end{theorem}

The obstruction producing the bound is a Galois orbit of highest weights
on which the two multiplicities differ. The size of any such orbit can
replace $2g$ in the denominator for point counts. A fixed highest weight
therefore gives a particularly strong criterion.
More precisely, if $h$ is the common dimension left after cancelling
the common geometric factors, the point count density is either
$1-1/(2h)$ or at most $1-3/(4h)$. Section~\ref{sec:gap} gives the second largest density in every
dimension. More generally, writing $N=2h$, Theorem~\ref{thm:range}
determines all values strictly above $1-2/N$. They are
$1-(2-1/d)/N$, where $d=1$ or $d$ is an odd prime power dividing
$N$, with every power of two dividing $N$ also allowed when $N$
is a power of two.

Conversely, allow the dimension and the number field to vary.
Every rational number in $[0,1]$ occurs as the density of
$\mathcal P(A,B)$, even if we require the same density of isogeny
over $k_v$ itself (Theorem~\ref{thm:rational-density}). The smallest
dimension giving $1-1/f$ for $f\ge2$ is $f/\gcd(2,f)$
(Corollary~\ref{cor:mindim}).

\begin{theorem}\label{thm:global}
Suppose $\dim A=\dim B$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $Z(E_A)$ is defined over $K$, then $\mathcal P(A,B)$ has
positive upper density if and only if $A\sim_{\Kbar}B$.
\item If $E_A$ is defined over $K$, the same criterion holds with
$\mathcal T(A,B)$ in place of $\mathcal P(A,B)$. Outside one set of
density zero, the three conditions
\[
 t_{A,v}(a)=t_{B,v}(a),\qquad N_{A,v}(a)=N_{B,v}(a),\qquad
 A_v\sim_{k_{v,a}}B_v
\]
are equivalent for all $a\geq1$. If $A\sim_{\Kbar}B$, they hold exactly
when $a$ is a multiple of the order of Frobenius on
$\Hom_{\Kbar}(A,B)\otimes_\Z\Q$.
\end{enumerate}
In either criterion, positive upper density implies density one.
\end{theorem}

Thus for two smooth projective geometrically connected curves of the
same genus, if all the geometric
endomorphisms of the first Jacobian are defined over $K$, agreement of
the \emph{curve} counts over one extension at each place in a set of
positive upper density forces their Jacobians to be geometrically
isogenous. The extension degrees may be unrelated.

\subsection{Relation to previous results}

Tate's theorem \cite{Tate} supplies the equivalence between the last two
conditions in Theorem~\ref{thm:local}. Hui \cite[Theorem~8.1]{Hui},
with a proof due to Zywina, showed that equality of the counts over $k_v$
on a set of density one implies isogeny over $K$. The proof varies the
common scalar in an identity of determinants. The same argument on
each component, combined with algebraic Chebotarev
\cite[Theorem~2.1]{PR}, proves the first equivalence for any \emph{fixed}
$a$ off an exceptional set depending on $a$. Taking the union of those
exceptional sets gives no density bound.

Patankar and Rajan \cite[Theorem~1.2 and Remark~1.3]{PR} ask about
replacing a fixed exponent in a trace comparison by an exponent
depending on the place. Their Corollary~1.2 and Remark~1.5 concern
potential isogeny from local potential isogeny at a set of positive
upper density. That corollary assumes connected monodromy on one side,
rationality of geometric endomorphisms on the other, and excludes
complex multiplication. Theorem~\ref{thm:global} gives a positive
answer to the varying exponent question for Tate modules of abelian
varieties under their connectedness assumption on one side, and weakens
the hypothesis further. It treats $\Tr(F^a)$, which is different from
$(\Tr F)^a$.

Without additional hypotheses, positive density alone cannot force
potential isogeny. In the example of Kulkarni, Patankar and Rajan
\cite[Remark~6]{KPR}, two elliptic curves over $\Q$ with distinct CM
fields have trace zero at primes $p\ge5$ of good reduction inert in
both fields. These primes have density $1/4$. Theorem~\ref{thm:density}
determines the optimal threshold in every dimension, allowing the
number field to vary.
For comparisons of geometric factors, see also
Khare and Larsen \cite{KL} and Fit\'e and Perucca
\cite[Theorem~21]{FP}. In \S\ref{sec:descent} we give a criterion for
a whole isogeny factor to descend at a specified place and degree.

\subsection{Simultaneous control of powers}

For a finite family $A_i/K$ with product $X$ of positive dimension,
let $G_\ell$ be the Zariski closure of the image of
$\Gamma_K=\Gal(\Kbar/K)$ on $V_\ell X$. Set $H_\ell=G_\ell^\circ$.
The common inverse image of $H_\ell$ cuts out a finite Galois extension
$K^\conn/K$ independent of $\ell$ \cite[\S1.1]{ZywinaOpen}. We identify
$\Sigma=\Gal(K^\conn/K)$ with the geometric component group.
Use a common polarization multiplier $\nu$ on $G_\ell$.

\begin{theorem}\label{thm:uniform}
Fix finitely many polynomial equations with algebraic coefficients
in $q_v^a$ and the coefficients of the polynomials $P_{A_i,v,a}$.
Outside a single set of places of density zero, the following holds
simultaneously for all $a\geq1$ and all the equations.
An equation holds at $(v,a)$ if and only if it holds identically on
the component $\sigma H_\ell$ of Frobenius, with $q_v^a$ replaced by
$\nu(x)^a$ and $P_{A_i,v,a}$ by $\det(1-u x^a\mid V_\ell A_i)$.
Here $x$ ranges over the component over $\overline{\Q}_\ell$.
The answer depends only on the conjugacy class of the cyclic subgroup
$\langle\sigma\rangle$ and on $\gcd(a,\ord(\sigma)^2)$.
\end{theorem}

We use $\sigma H_\ell$ for the inverse image of $\sigma$.
One may choose any prime $\ell$ and any embedding of the coefficient field
when testing the identity. The conclusion also covers Boolean combinations,
by testing the constituent equations separately. Each prescribed pattern
of answers for \emph{all} degrees has density equal to the proportion of
elements of $\Sigma$ giving that pattern. For instance, writing $d$ for an upper bound for the connected
monodromy dimensions and $r$ for the common rank, the number of
exceptions of norm at most $x$ is
$O_\eta(x/(\log x)^{1+\eta})$ for every $0<\eta<1/(d-r)$
when $d>r$. For a torus one can take any $\eta>0$.
Under the Riemann hypothesis for Dedekind zeta functions we obtain
$O(x^{1-1/(2d+2)})$. See Theorem~\ref{thm:bounds} for sharper versions.

On a component we parametrize eigenvalues by characters of a torus
times roots of unity. The uniformity problem becomes one of avoiding
zeros of finitely many Laurent polynomials at all positive powers of
a point. A bound of Corvaja and Zannier for curves in a torus
\cite{CZ} treats powers that move on a finite grid. Powers returning
to its identity are treated by one further digit of $\ell$-adic precision.
A positive proportion of elements pass the resulting test at each
of many independent primes. To deduce Theorem~\ref{thm:global} we use
the fact that the joint weights of abelian varieties can be put in
a single cube of zeroes and ones \cite{Pink,Orr}. Projection onto
a fixed torus cannot merge a fixed vertex with any other weight.

\subsection{A single count for all finite fields}

There is another way to address the quantifier over $a$. The next
theorem uses the truncated Vojta inequality of OpenAI
\cite[Theorem~A]{OAI}. The preceding theorems and their proofs are
independent of that input.

\begin{theorem}\label{thm:finite}
Assume the height inequality of \cite[Theorem~A]{OAI}.
For each $g\geq1$ there is an $N(g)$ such that, for every $n>N(g)$,
every finite field $\F_q$ and all abelian varieties $A,B$ over $\F_q$
of dimensions at most $g$,
\[
 \#A(\F_{q^n})=\#B(\F_{q^n})
       \quad\Longleftrightarrow\quad A\sim_{\F_{q^n}}B .
\]
For each such $n$, this single count determines the isogeny class over
$\F_q$ for every $q$ if and only if every prime divisor of $n$ exceeds
$2g+1$. If this prime divisor condition fails, examples of dimension
exactly $g$ obstruct recovery over the original field for every such
degree, however small.
\end{theorem}

In particular one can choose a single large prime degree depending only
on $g$. The size condition matters even for a prime degree greater
than $2g+1$. Two surfaces over $\F_4$ with the same number of points
over $\F_4$ and $\F_{4^7}$ are still nonisogenous over $\F_{4^7}$
in Proposition~\ref{prop:small}. Chidambaram and Keller \cite[Theorem~1.1]{CK} use the first
$g$ consecutive counts for sufficiently large $q$ and give an explicit
lower bound on $q$. Here the field size is unrestricted. With the effective version
of the height input we give an algorithm for an admissible degree
in Proposition~\ref{prop:effective}. A common exponent estimate of
Goel \cite[\S6.3]{Goel} provides another route to the height step.
Section~\ref{sec:powertraces} also gives a uniform power theorem for
individual $\ell$-adic representations whose Frobenius roots have
bounded degree over $\Q$. This extension uses the height input.

Finally, Theorem~\ref{thm:one-trace} determines when a single trace
$\Tr(F^n)$ detects isogeny over the extension $\F_{q^n}$ for pairs
of dimension $g\ge4$, again for sufficiently large $n$ and with the
same height input. Here large prime degrees fail. The criterion requires
divisibility and a check for coincidences between sums of prime
powers. For instance, $7+9=16$ yields an obstruction in dimension
six.

\section{What a component determines}\label{sec:components}

We first work over an algebraically closed field of characteristic
zero. Let $G$ be a linear algebraic group with reductive identity
component $H$, and fix a faithful representation $V$.
We write $V=\bigoplus_i V_i$ with each summand $G$-stable.
The application will be to the rational Tate modules of the $A_i$.
The following description also applies to a torus or a trivial $H$.

\subsection{A finite-order representative}
Fix a maximal torus $T$ and a Borel subgroup $B$ of $H$ containing
$T$. Let $\sigma\in G/H$ have order $f$. By conjugacy of pairs
there is a representative $g_0$ of $\sigma$ normalizing $(T,B)$.
Conjugation by $g_0$ induces an automorphism $\theta$ of $T$.
We use the left action on characters, so that
$\theta\lambda=\lambda\circ\theta^{-1}$. Put
\[
 S=(T^\theta)^\circ,\qquad
 N_\theta(t)=\prod_{j=0}^{f-1}\theta^j(t).
\]
The normalizer of $(T,B)$ in $H$ is $T$. Thus $g_0^f\in T^\theta$
and $\theta^f=1$. The image of $N_\theta$ is $S$, as it is connected,
is fixed by $\theta$, and contains all $f$th powers in $S$.

\begin{lemma}\label{lem:component}
Write $c_\sigma$ for the order of $g_0^f$ in $T^\theta/S$, and put
$M_\sigma=fc_\sigma$. Then $c_\sigma\mid f$, and $M_\sigma$ is
independent of the pair and representative. There is a representative
$s$ normalizing $(T,B)$, commuting with $S$, of order $M_\sigma$,
such that the $H$-conjugates of $sS$ are dense in $\sigma H$.
For each summand the eigenvalues on $sz$ are
\begin{equation}\label{eq:eigen}
                   \xi_{i,j}\lambda_{i,j}(z),\qquad
 \xi_{i,j}^{M_\sigma}=1,\quad \lambda_{i,j}\in X^*(S).
\end{equation}
The $\lambda_{i,j}$ are the restrictions of the $T$-weights, counted
with multiplicities.
\end{lemma}

\begin{proof}
The element $(g_0^f)^f=N_\theta(g_0^f)$ belongs to $S$.
Replacing $g_0$ by $g_0t$ multiplies $g_0^f$ by $N_\theta(t)$,
and changing the pair amounts to conjugation. This proves the
independence. Choose $z_0\in S$ with $z_0^{M_\sigma}=g_0^{M_\sigma}$
and put $s=g_0z_0^{-1}$. Its order is exactly $M_\sigma$, since this
is the first positive exponent taking $g_0$ into $S$.

Every root of $H$ restricts nontrivially to $S$. For a positive root
$\alpha$, the pullback by $N_\theta$ is a nonempty sum of positive
roots and hence is nonzero. The negative roots follow by inversion.
Consequently $(g_0t)^{f^2}=g_0^{f^2}N_\theta(t)^f$ is regular in $H$
for general $t\in T$. Here regularity for an element of $T$ means
that no root takes the value $1$ on it.

Consider the map $(h,t)\mapsto h g_0t h^{-1}$ from $H\times T$
to $\sigma H$. At $(1,t)$, after translation, its differential
contains $\Lie T$ and the image of $1-\Ad(g_0t)$ on the sum of the
root spaces. On this sum $1-\Ad((g_0t)^{f^2})$ is invertible for
general $t$, so the differential is surjective there.
On rational cocharacters the fixed space of $\theta$ and the image
of $\theta-1$ are complementary. Thus $T=S\cdot(\theta-1)T$,
where $(\theta-1)t=\theta(t)t^{-1}$.
Conjugating by $T$ reduces $g_0T$ to $sS$. This proves density.
Simultaneous diagonalization of $s$ and $S$ gives \eqref{eq:eigen}.
\end{proof}

The proof uses only dominance of the conjugation map. Power maps
from a component into the identity component need not be dominant
\cite[Example~1.1]{PR}.

\subsection{Polynomial identities}
For a character of $G$, including the polarization multiplier,
the same formula \eqref{eq:eigen} holds in dimension one.
For fixed $a$, an equation in Theorem~\ref{thm:uniform} restricted
to $sS$ takes the form
\begin{equation}\label{eq:laurent}
                       P_{\bar a}(z^a)=0,\qquad
                       \bar a=a\bmod M_\sigma .
\end{equation}
The Laurent polynomial $P_{\bar a}$ is obtained by raising the
constants $\xi_{i,j}$ to the power $a$ and leaving the characters
unchanged. Since $z\mapsto z^a$ is onto and the equation is invariant
under conjugation, the component identity is equivalent to
$P_{\bar a}=0$ in the group algebra of $X^*(S)$.

For the remainder of this section take $G=G_\ell$ over
$\overline{\Q}_\ell$. For a fixed $a$ and an embedding of the
coefficient field, the identity holds on a component if and only if
the corresponding equation holds at all but finitely many good places
with that Frobenius class in $\Sigma$. Indeed, an identity gives the
equation at all such places away from $\ell$ and the finite bad set.
If the identity fails, Zariski density gives a point of the Galois
image in that component where it fails. A whole open neighbourhood
in the profinite group then has this property. Taking conjugates and
passing to a finite quotient gives a positive density of failures by
Chebotarev. Since the numerical entries at the places are rational
integers independent of $\ell$, the identity test is independent of
$\ell$ and of the chosen embedding. This argument works for each
individual $a$. The uniform assertion about exceptional places will
require the sieve below.

Expand any algebraic coefficients in a rational basis of their field.
At actual Frobenius elements the equation is equivalent to the
vanishing of each resulting rational equation. The preceding argument
therefore gives the same equivalence for component identities.
For a rational equation the coefficients of $P_{\bar a}$ belong to
$\Q(\mu_{M_\sigma})$. An automorphism $\xi\mapsto\xi^u$ of this
field carries $P_{\bar a}$ to $P_{\overline{ua}}$. The orbits of the
units modulo $M_\sigma$ are classified by $\gcd(a,M_\sigma)$.
Moreover if $\gcd(u,f)=1$, the representative $s^u$ of $\sigma^u$
has the same order as $s$ and the same fixed torus. Its coset $s^uS$
again has dense conjugates by the proof of Lemma~\ref{lem:component}.
The same automorphism identifies the two tests. This proves the
claimed invariances of the predicted table.

\subsection{Reading the period from Frobenius roots}

The number $M_\sigma$ has an arithmetic meaning. For a good place $v$,
let $\Phi_v\subset\Qbar^\times$ be the multiplicative group generated
by the Frobenius roots of $X_v$.

\begin{proposition}\label{prop:intrinsic}
Outside a set of density zero on the class of $\sigma$,
\[
           \rk\Phi_v=\dim S,\qquad
           |\Phi_v^{\rm tors}|=M_\sigma .
\]
In particular both $\dim S$ and $M_\sigma$ are independent of $\ell$.
In Theorems~\ref{thm:uniform} and~\ref{thm:local} one may replace $f^2$
by $M_\sigma$. If $T^\theta$ is connected this gives $f$.
\end{proposition}

\begin{proof}
Fix $\ell$ and use all the eigenvalues in \eqref{eq:eigen} together,
writing $N=\dim V$. In the diagonal torus $(\Gm)^N$ we have a closed
translate $\xi S$, using faithfulness on $\langle s\rangle S$.
Its image in the quotient by permutations is closed since the
quotient map is finite. By density every element of the component
has its eigenvalues, in some order, in $\xi S$.
The image of $\xi$ modulo $S$ has order $M_\sigma$, by the definition
of $c_\sigma$ and faithfulness.

Only finitely many lattices of relations modulo roots of unity can
arise for the ordered Frobenius roots. Indeed, we may discard places
of absolute residue degree greater than one. For $q_v=p$, all roots
are units away from $p$, and their valuations above $p$, normalized
by $v_p(p)=1$, lie in $[0,1]$ with denominators bounded by $N!$.
The number of places in the splitting field above $p$ is also at
most $N!$. The kernel over $\Z$ of this valuation matrix is exactly
the lattice of relations modulo roots of unity. A monomial in the
kernel is an algebraic unit, all of whose archimedean absolute values
are the same by the Weil bounds. By the product formula they equal
one, so the monomial is torsion. The possible torsion orders are
bounded in terms of $N$ since the splitting field has degree at most
$N!$.

Let $R\subset\Z^N$ be the lattice of characters trivial on $S$.
Every Frobenius tuple ordered in $\xi S$ has relation lattice
containing $R$. For each possible strictly larger lattice choose one
vector outside $R$. The condition that one of the chosen monomials
is torsion of a possible order cuts out a finite union of proper
closed subsets of $\xi S$. Its image in the symmetric quotient
has smaller dimension than the image of $\xi S$, by finiteness.
The inverse image on the component is proper and closed. The finite
list of defining equations is defined over a finite extension of
$\Q_\ell$. Taking all conjugates of the coefficients and all conjugate
components still gives a proper subset on each component. Algebraic
Chebotarev \cite[Theorem~2.1]{PR}
gives density zero. At every remaining place the relation lattice
is $R$. The torsion subgroup is the image of $R$ evaluated on $\xi$,
which has order $M_\sigma$ by character duality for the quotient torus.
This also gives the rank. For any two choices of $\ell$ these formulas
hold on a common set of positive density, proving independence.
The final assertions follow from \eqref{eq:laurent} and the identity
test above.
\end{proof}

\section{Avoiding zeros at every positive power}\label{sec:sieve}

We isolate the part of the proof that takes place in a split torus.
For $x=(x_1,\ldots,x_u)$ we write $x^a=(x_1^a,\ldots,x_u^a)$ and
$x^\nu=\prod_i x_i^{\nu_i}$ for $\nu\in\Z^u$.
All implicit constants may depend on fixed polynomials and number
fields. We use $\mu_d$ for the group of $d$th roots of unity.

\subsection{A grid estimate}
\begin{lemma}\label{lem:grid}
Let $P$ be a nonzero Laurent polynomial in $u$ variables over $\Qbar$.
Assume that it has no factor $X^\nu-c$ for a nonzero primitive
$\nu\in\Z^u$ and $c\in\Qbar^\times$. At all sufficiently large rational
primes $\ell$, for every reduction to $\overline{\F}_\ell$ and every
$d\mid\ell-1$,
\[
 \#\{x\in\mu_d^u:\ \overline P(x)=0\}
             \ll_P d^{u-2}\bigl(d^{2/3}+d^2/\ell\bigr).
\]
\end{lemma}

\begin{proof}
For $u\leq1$ the polynomial is a unit in the Laurent ring.
For $u\geq2$ we make an integral monomial change of coordinates so
that projection to the first two coordinates preserves distinctness
of the support points and nonparallelism of any two nonparallel
support differences. These are finitely many nonempty open conditions
on a two by $u$ matrix. Intersect with the open condition that the first
two columns be independent. Left multiplication makes those columns
the identity, preserving all the conditions. We can choose integral
entries for the remaining columns by Zariski density, and complete
the matrix by the last $u-2$ rows of the identity. This change acts
bijectively on every grid.

Consider a primitive direction $v$ of a difference in the original
support. Split the support into cosets of $\Z v$, choosing an origin
$\eta$ on each occupied line. If $P=\sum c_\alpha X^\alpha$, put
\[
                    Q_\eta(t)=\sum_j c_{\eta+jv}t^j .
\]
These polynomials have no common nonzero root. Such a root $c$ would
make $X^v-c$ a factor. A B\'ezout identity in the one-variable
Laurent ring preserves this assertion in all sufficiently large
residue characteristics, for all the finitely many directions.
We may also keep every support coefficient nonzero.

Fix arbitrary nonzero values $y$ for the last $u-2$ coordinates after
the change of variables. If the resulting plane polynomial vanishes
on $X^w=c$ for $w\in\Z^2$ primitive, the terms on each line parallel
to $w$ must cancel separately. In particular each such occupied line
contains at least two points. All the original differences on these
lines are parallel to one primitive $v$, by our choice of projection.
In the new coordinates write $v=(kw,v')$, $k\ne0$. The cancellation
on every line gives $Q_\eta(c^k y^{v'})=0$, a contradiction.
This argument rules out a binomial component on \emph{every} slice.

Each irreducible component of a slice inside $(\Gm)^2$ has bounded
bidegree. The genus of its normalization and the number of zeros
and poles of the coordinates are bounded in terms of the support.
The component is not a translate of a subtorus. The estimate of
Corvaja and Zannier \cite[Theorem~2 and Corollary~2]{CZ} bounds its
intersection with $\mu_d^2$ by $O_P(d^{2/3}+d^2/\ell)$.
Equivalently, apply their theorem on the normalization to the two
coordinate functions raised to $d$th powers. The coordinate functions
are multiplicatively independent modulo constants, have nonzero
differentials for $\ell$ larger than their degrees, and $\ell\nmid d$.
Summing over the bounded number of components and $d^{u-2}$ slices
proves the result.
\end{proof}

\subsection{Choosing the auxiliary primes}
The next choice ensures that the grid estimate can be summed over
every possible nonidentity power.

\begin{lemma}\label{lem:primes}
Let $B/\Q$ be finite Galois. Fix a finite set of primes and prescribe
at each of them an exponent at least one and at least its exponent
in the conductor of $B\cap\Q^{\rm ab}$. Given $\eps>0$, there is an
even integer $M$ with those exact valuations such that for every
sufficiently large $Y$ there are $\gg Y/\log Y$ primes
$\ell\in[Y,2Y]$ split completely in $B$ with
\begin{equation}\label{eq:primes}
 \ell=1+Mh,\qquad (M,h)=1,\qquad
 \sum_{\substack{d\mid h\\d>1}}d^{-1/3}<\eps,\qquad h/\ell<\eps .
\end{equation}
\end{lemma}

\begin{proof}
Take $M$ divisible by the conductor and by all primes at most $R$,
respecting the prescribed valuations. Take $M>1/\eps$.
The condition $\ell\equiv1+M\bmod M^2$ is compatible with splitting
in $B$ because it acts trivially on $B\cap\Q(\mu_{M^2})$.
For fixed $M$, Chebotarev gives at least a constant times
\[
                    \frac{Y}{[B:\Q]\varphi(M^2)\log Y}
\]
candidates for all large $Y$, with an absolute constant.
Then $h\equiv1\bmod M$. Each $d>1$ dividing $h$ exceeds $R$ and is
coprime to $M$. For $d\le Y^{1/4}$ the candidates with $d\mid h$
lie in one reduced residue class modulo $M^2d$. The
Brun--Titchmarsh inequality \cite[Theorem~2]{MV} bounds their
proportion by $O([B:\Q]/\varphi(d))$, uniformly in $M$ once $Y$
is sufficiently large in terms of $M$. Thus the average contribution
of these divisors is at most
\[
             O\left([B:\Q]\sum_{d>R}\frac{d^{-1/3}}{\varphi(d)}\right).
\]
This tends to zero since $d/\varphi(d)\leq\tau(d)\ll_\delta d^\delta$
for every $\delta>0$, where $\tau$ is the divisor function.
The large divisors contribute at most $\tau(h)Y^{-1/12}=o(1)$
for each $h$. First take $R$ large, then $Y$ large. At least half
the candidates satisfy the required bound.
\end{proof}

\subsection{Two levels of congruence}

Fix a finite list of nonzero Laurent polynomials over $\Qbar$.
Remove all their binomial factors over $\Qbar$ and retain the
nonzero remainders $P$. Keep a list of the primitive vectors $\nu$
from the factors $X^\nu-c$ with $c$ a root of unity.
We will handle the other binomial factors separately, using the
arithmetic of Frobenius roots.

\begin{lemma}\label{lem:twolevels}
For $\eps$ sufficiently small in terms of these lists and primes
as in \eqref{eq:primes}, one can select at least three quarters of
$\mu_h^u$ in $(\F_\ell^\times)^u$. Above each selected point, all
but an $O(1/\ell)$ proportion of its lifts modulo $\ell^2$ have
the following property. Every lift $X$ of such a residue tuple
to $(\Z_\ell^\times)^u$ satisfies
\[
        P(X^a)\ne0\quad(a\geq1),\qquad
        X^\nu\text{ has infinite order for every listed }\nu .
\]
The first selection depends only on reduction modulo $\ell$.
The constants are uniform over embeddings of the coefficients into
$\overline{\Q}_\ell$.
\end{lemma}

\begin{proof}
Choose $x$ uniformly in $\mu_h^u$. For $d=h/\gcd(a,h)>1$,
$x^a$ is uniform in $\mu_d^u$, so Lemma~\ref{lem:grid} gives
\[
          \Pr\{\overline P(x^a)=0\}
                    \ll d^{-4/3}+1/\ell.
\]
There are $\varphi(d)$ classes $a\bmod h$ giving $d$. Taking the
union over these classes, all $d>1$ and all the remainders costs
at most a constant times
\[
       \sum_{\substack{d\mid h\\d>1}}d^{-1/3}
                   +\frac1\ell\sum_{d\mid h}\varphi(d)
            =\sum_{\substack{d\mid h\\d>1}}d^{-1/3}+\frac h\ell .
\]
This is less than $1/4$ for our choice of $\eps$.

For each lift modulo $\ell^2$ put
\[
                w_i=(X_i^h-1)/\ell\bmod\ell .
\]
These parameters are independent and uniform on $\F_\ell$, since
the derivative of the $h$th power is a unit at $x_i$.
For each $P$ let $Q_P$ be the first nonzero homogeneous part of
$P(1+Z_1,\ldots,1+Z_u)$, allowing degree zero. Require
\[
              Q_P(w)\ne0,\qquad \nu\cdot w\ne0
\]
after reduction, for all the indicated tests. The excluded proportion
is $O(1/\ell)$ by the elementary polynomial zero bound on a grid.
All coefficients can be taken integral at the primes in question,
and the finitely many nonzero leading forms stay nonzero. The
coefficients need not reduce into $\F_\ell$ for the grid bound.

For any further lift and any positive integer $k$,
\[
 \frac{X_i^{hk}-1}{k\ell}\equiv w_i\pmod\ell,\qquad
 \frac{P(X^{hk})}{(k\ell)^j}\equiv Q_P(w)\pmod\ell,
                      \qquad j=\deg Q_P .
\]
Indeed in the binomial expansion the term of index $l\geq2$ after
the first division has valuation at least $l-1-v_\ell(l)>0$
for odd $\ell$. The second congruence follows by substitution in
the expansion of $P$ at the identity, also for negative exponents.
The argument includes $\ell\mid k$. Applying it to the monomial
$X^\nu-1$ proves that $(X^\nu)^{hk}\ne1$ for every $k$.
This completes the proof.
\end{proof}

\section{From tori to Frobenius elements}\label{sec:monodromy}

We now prove Theorem~\ref{thm:uniform}. We keep the family $A_i$,
the equations and the number field fixed. We can discard all places
of absolute residue degree greater than one, of which $O_K(\sqrt x)$
have norm at most $x$. Write $p=q_v$ at the other places.

\subsection{An integral torus and a finite list of weights}
Write $\rho_\ell$ for the representation of $\Gamma_K$ on $T_\ell X$.
We recall the inputs on its image.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The rank $r$ of $H_\ell$ is independent of $\ell$, and there
is a single good place $\mathfrak q$ for which $\Phi_{\mathfrak q}$
is free abelian of rank $r$ \cite[\S1.1]{ZywinaOpen}.
\item After a finite Galois extension $L/K$ containing $K^\conn$,
the joint image of $\Gamma_L$ is the product of the individual images
$\Delta_\ell=\rho_\ell(\Gamma_L)$, at least after dropping finitely
many primes. This is Serre's independence theorem
\cite[Proposition~2.11]{ZywinaSplit}. Enlarging the independence field
by a fixed finite extension only passes to an open subgroup of the
product, which contains every factor off a finite set.
\item Let $\mathcal H_\ell$ be the closure of $H_\ell$ in
$\GL(T_\ell X)$. For all sufficiently large $\ell$ it is reductive
over $\Z_\ell$ and
\[
              [\mathcal H_\ell(\Z_\ell):\Delta_\ell]\ll 1 .
\]
Apply \cite[Theorem~1.2(a),(c)]{ZywinaOpen} to $X/L$. A place over
$\mathfrak q$ still has free Frobenius group of rank $r$, since all
the eigenvalues have been raised to a common positive power.
\end{enumerate}

Take $\ell$ split in the normal splitting field $B$ of the polynomial
at $\mathfrak q$, away from the finitely many prime divisors of its
nonzero root differences and of its constant term. The Frobenius
operator is semisimple. Its projections to the distinct eigenspaces,
given by polynomial interpolation, preserve the entire lattice and
the lattices of the summands. In these coordinates the closure of the
cyclic group in the generic fibre is the split torus with character
group $\Phi_{\mathfrak q}$ and weights the corresponding roots.
Choosing a basis of $\Phi_{\mathfrak q}$ realizes it by a fixed list
of monomials on the diagonal blocks. Since these weights generate
the lattice, the monomials give a closed immersion of split tori
also over $\Z_\ell$. This torus $T$ lies in $\mathcal H_\ell$, by
connectedness on the generic fibre and flatness over $\Z_\ell$.
It is maximal in both fibres since the rank of a reductive group
scheme is locally constant. We use standard structure results for
split reductive group schemes as in \cite[\S\S3--5]{Conrad}.

The common scalar torus lies in $T$. Indeed the complex absolute
values of the roots force the sum of the exponents of any relation
to vanish. Sending all the generating weights to $1\in\Z$ gives
the scalar cocharacter. The multiplier is the product of paired
weights. The roots of $H_\ell$ occur among differences of weights
of $V_\ell X$, by the inclusion of its Lie algebra in the endomorphism
algebra. Further, the lattice automorphisms permuting the weights form
a finite group because the weights generate. Thus the roots, Weyl
group orders, automorphisms $\theta$ of Lemma~\ref{lem:component},
and the subtori $S$ range over finite lists. Choose integral bases
for the character groups of these subtori. In \eqref{eq:laurent}
there are now only finitely many possible Laurent polynomials.
Indeed the phases have bounded order, and we can include all
embeddings of the finitely many algebraic coefficients.
We keep all the nonzero polynomials.

\subsection{Representatives in the image}

Choose an integer $e$ divisible by the factorials of the bounded
indices above. The action on cosets implies that $\Delta_\ell$
contains every $e$th power in $\mathcal H_\ell(\Z_\ell)$. For
$\ell\nmid 2e$, all pro-$\ell$ subgroups lie in $\Delta_\ell$,
since the $e$th power map is onto on each procyclic pro-$\ell$
group. This applies to the reduction kernel and to each integral
root group. By the split Bruhat decomposition modulo $\ell$,
followed by lifting,
\begin{equation}\label{eq:bruhat}
  \mathcal H_\ell(\Z_\ell)=T(\Z_\ell)\Delta_\ell
                         =\Delta_\ell T(\Z_\ell).
\end{equation}
Here the split torus normalizes the root groups and the usual
representatives of simple reflections are products of root elements.

Fix $\beta\in\Gal(L/K)$ mapping to $\sigma$ of order $f$ in $\Sigma$.
Write $m=f^2$. Choose an integral Borel $B_\ell$ containing $T$.
There is an element $g_0$ of the coset $\rho_\ell(\widetilde\beta)
\Delta_\ell$, where $\widetilde\beta$ is a lift to $\Gamma_K$,
normalizing $(T,B_\ell)$. In fact the given lift normalizes
$\mathcal H_\ell$ by schematic closure. Its conjugate pair can be
moved back by an element of $\mathcal H_\ell(\Z_\ell)$.
To see this, conjugate the two split maximal tori in the special
fibre, lift the conjugation by smoothness of the transporter, and
adjust the positive roots by an integral Weyl representative
\cite[Theorem~3.2.6 and Proposition~3.2.8]{Conrad}. After the
torus is fixed, the positive roots determine the Borel.
By \eqref{eq:bruhat} the correcting left factor can be chosen
in $\Delta_\ell$, since the remaining torus factor preserves the pair.
Normality of $\Gamma_L$ puts the result in the required coset.

Use $\theta,S,N_\theta$ as in Section~\ref{sec:components}, with the
split integral model of $S$. For $y\in T(\Z_\ell)$,
\begin{equation}\label{eq:norm}
       U=(g_0y)^m=g_0^m N_\theta(y)^f\in S(\Z_\ell),
       \qquad g_0^m=N_\theta(g_0^f).
\end{equation}
Indeed $g_0^f\in T(\Z_\ell)$ since it belongs to the generic torus
and preserves the lattice. All these equalities also hold after
reduction.

\subsection{Tests on the torus}

Put $D=\Delta_\ell\cap T(\Z_\ell)$ and $R_j=\Z/\ell^j\Z$.
Write $D_j$ for the image of $D$ in $T(R_j)$. This is also the
intersection of $T(R_j)$ with the reduction of $\Delta_\ell$, since
the reduction kernel lies in $\Delta_\ell$.
A failure of a prediction means the vanishing of an equation at
a degree for which there is no component identity. Component
identities themselves hold at all good unramified places, by
choosing an auxiliary prime different from the residue characteristic.

\begin{proposition}\label{prop:tests}
There is a set of split auxiliary primes containing $\gg Y/\log Y$
members of every sufficiently large $[Y,2Y]$ with the following
properties for every label $\beta$. On $g_0D_1$ one can impose a
first test depending only on $U\bmod\ell$, which includes regularity
of $U\bmod\ell$ and passes on a proportion $\gg1$ of each coset
of $D_1^2$ in $g_0D_1$. Over every passing element a second test
depending only on $U\bmod\ell^2$ fails on a proportion $O(1/\ell)$
of its lifts to $g_0D_2$.

If the reduction modulo $\ell^2$ of a Frobenius of label $\beta$ is
conjugate under the reduction of $\Delta_\ell$ to an element passing
both tests, no prediction fails at that place, in any positive degree.
Here we exclude a fixed finite set of places and the places over $\ell$.
\end{proposition}

\begin{proof}
We first construct the tests for elements in the indicated torus
coset. The last paragraph below handles arbitrary Frobenius lifts.

\smallskip
\noindent\emph{Choice of a grid.}
Put $j=2em$. By varying $y$ over a coset $y_0D^2$ we obtain in
\eqref{eq:norm} a coset containing
\[
                 (g_0y_0)^m S(\Z_\ell)^j ,
\]
by varying $y/y_0$ in $S(\Z_\ell)^{2e}$. Reduction of the norm map
is uniform on its image at either level when $y$ is uniform on the
coset. In Lemma~\ref{lem:primes} prescribe the valuations of $M$
at all primes dividing any of the finitely many $j$ to be large
enough for the conductor condition and for $j\mid M$ in every case.
For each $j$ the integer $J_0=\prod_{l\mid j,\ l\ {\rm prime}}l^{v_l(M)}$
is now fixed, even when $M$ is enlarged at other primes.

Let $u=\dim S$ and use the fixed coordinates of $S$.
In $\F_\ell^\times$ every coset of the $j$th powers contains a
representative in $\mu_{J_0}$, since this group contains the full
Sylow subgroups at primes dividing $j$. Also $\mu_h$ consists of
$j$th powers. Thus the possible reductions of $U$ in each such
coset contain a grid
\begin{equation}\label{eq:grid}
                  \prod_{i=1}^u\delta_i\mu_h,\qquad
                  \delta_i\in\mu_{J_0}.
\end{equation}
Its relative size is at least $M^{-u}$. Take the union over
\emph{all} choices of $\delta$ in \eqref{eq:grid}, with the tests
described below. The grids are disjoint or identical since
$(J_0,h)=1$. For each individual $y\bmod\ell$ the lifts of $U$
modulo $\ell^2$ are uniform among \emph{all} lifts in $S(R_2)$.
Indeed $D$ contains the torus reduction kernel, on which squaring is an
automorphism. Each coset of $D_1^2$ thus lifts to a full coset of
$D^2$. Varying in the kernel of $S$ acts on $U$ by the $m$th power,
an automorphism there.

\smallskip
\noindent\emph{Removing the finite phases.}
Lift each $\delta_i$ to its root of unity in $\Z_\ell^\times$.
There is a unique $X_i$ with $X_i^m=U_i/\delta_i$ reducing into
$\mu_h$, since $(m,h)=1$ and Hensel lifting applies.
At each level it is determined by $U_i$ at that level.
By the torus decomposition in Lemma~\ref{lem:component}, $g_0y$
is conjugate over $\overline{\Q}_\ell$ by an element of $T$ to $sz$
with $z^m=U$. Therefore $z_i=\xi_i X_i$, $\xi_i^{mJ_0}=1$.
For each nonzero polynomial in \eqref{eq:laurent} include all its
translates by coordinatewise multiplication by $\mu_{mJ_0}$.
This finite list covers the factors $\xi_i^a$ for every $a$.
It was fixed before the remaining prime divisors of $M$ were chosen.
The coefficients of these translates need not lie in $\Q_\ell$.

Remove binomial factors as in Lemma~\ref{lem:twolevels}.
For now retain only the remainders and the tests for torsion
constants. Choose $\eps$ small enough for the finitely many lists,
and finish the choice of $M$ by Lemma~\ref{lem:primes}.
Uniform $U$ on a grid gives uniform $\overline X\in\mu_h^u$.
Apply the first selection of Lemma~\ref{lem:twolevels} and require
also regularity of $\overline U$. This last restriction loses at most
$O(1/h)$ of the grid, since each root restricts to a fixed nonzero
character on $S$ and we can count in a coordinate with nonzero
exponent. This gives the required first proportion.
For a fixed surviving first level value the lifts of $X$ are uniform,
again by Hensel lifting. The second selection therefore has the stated
failure probability. If $u=0$ only constant tests are needed.

\smallskip
\noindent\emph{Nontorsion constants.}
For a genuine Frobenius conjugate to $sz$, the coordinates $z_i$,
and hence $X_i$, are monomials in its eigenvalues times roots of
unity. Indeed the weights on $S$ generate $X^*(S)$ by faithfulness.
These numbers are algebraic, are units away from $p$, and each
monomial $X^\nu$ has absolute value $p^{w/2}$ at every complex
embedding for some integer $w$. If $w\ne0$, $(X^\nu)^a=c$ is
impossible for all sufficiently large $p$ and all $a\ge1$ for a
fixed $c\ne0$. If $w=0$, omit the primes below the nonunit places
of $c$. Equality would imply that $c$ is a unit at every finite
place with all archimedean absolute values one, contrary to
Kronecker's theorem when $c$ is nontorsion. Only finitely many
$c$ are involved. This use of the Weil bounds is specific to
Frobenius elements.

\smallskip
\noindent\emph{Passing from congruence to conjugacy.}
Lift the given conjugation to $\Delta_\ell$. We are left with an
element $x$ of the same label satisfying $x\equiv g_0y\bmod\ell^2$.
Its power $x^m$ lies in $\mathcal H_\ell(\Z_\ell)$ and reduces to
the regular torus element $\overline U$. A conjugation by an element
of $\mathcal H_\ell(\Z_\ell)$ equal to $1$ modulo $\ell^2$ brings
$x^m$ into $T$. Indeed, having done this modulo $\ell^k$ for $k\ge2$,
lift the torus value and decompose the discrepancy at the next level
in the Lie algebra. On each root space $1-\Ad(\overline U)$ is
invertible, so conjugation at level $k$ removes the nontoral
discrepancy. Smoothness lifts each correction, and the corrections
converge. This conjugation preserves the label, since it belongs to
$\Delta_\ell$.

Now $x$ centralizes its own power, hence normalizes the identity
component $T$ of its centralizer in $H_\ell$. Consequently
$g_0^{-1}x$ lies in the integral normalizer of $T$ in $\mathcal H_\ell$
and reduces into $T$. Its Weyl element is trivial by finite
\'etaleness of the Weyl group, so $x=g_0\widetilde y$ with
$\widetilde y\equiv y\bmod\ell^2$ in $T(\Z_\ell)$.
For this actual lift the preceding three steps exclude every
nonidentity zero in \eqref{eq:laurent}.
\end{proof}

\subsection{Counting conjugates and using independence}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
At level two the two tests together pass on $\gg|T(R_2)|$ elements
of $g_0D_2$, because $D_2$ has bounded index.
Write $\Delta_2$ for the reduction of $\Delta_\ell$. Consider
\[
 (h,y)\longmapsto h(g_0y)h^{-1},\qquad h\in\Delta_2,\quad
                  g_0y\ \text{passing}.
\]
Any element of $\mathcal H_\ell(R_2)$ conjugating two passing elements
also conjugates their regular $m$th powers in $T$. Modulo $\ell$ it
normalizes $T$ by the identity components of the centralizers.
Lift that normalizer element and remove it. What remains has the
form $1+\ell Z$, with $Z$ in the Lie algebra over $\F_\ell$.
Since the conjugated power still belongs to $T$, all root components
of $Z$ vanish, by invertibility of $1-\Ad(\overline U)$ there.
Thus the conjugator is in the normalizer modulo $\ell^2$.
Each nonempty fibre of the displayed map has size at most
$|W|\,|T(R_2)|$, where $W$ is the Weyl group. In fact, after one
preimage is fixed, the relative conjugator determines $y$.
This gives $\gg|\Delta_2|$ distinct passing elements in the label.

Choose any $k$ distinct auxiliary primes. In the joint image of
$\Gamma_K$ including $\Gal(L/K)$, the coordinates over a fixed
label form a product of cosets of the respective $\Delta_2$.
This follows from independence over $L$. Take the union of the inverse images of the individual passing sets
at the $k$ primes, and then all its conjugates in the joint image,
transporting the labels by conjugacy. On each label the complement
before adjoining conjugates is a product of failure sets. Every Frobenius in this union satisfies
all the predictions by Proposition~\ref{prop:tests}. For fixed $k$
we omit the finitely many places over the chosen primes. By finite
Chebotarev the upper density of all exceptions is at most $(1-c)^k$
for a constant $c>0$ independent of $k$, since each conditional
passing proportion is at least $c$. Letting $k$ tend to infinity
proves the assertion. The dependence on the cyclic subgroup and
the degree was proved in Section~\ref{sec:components}.
\end{proof}

\section{What one point count determines locally}\label{sec:local}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Apply Theorem~\ref{thm:uniform} to equality of the two determinants
at $u=1$. If a count agrees at a retained place and degree $a$, then
\[
                 \det(1-x^a\mid V_\ell A)=
                 \det(1-x^a\mid V_\ell B)
\]
on the entire component. Replace $x$ by $tx$ for every common scalar
$t$. Since the scalars belong to $H_\ell$ and $u=t^a$ takes every
nonzero value, the two polynomials in $u$ agree. Evaluation at
Frobenius gives the polynomial equality at the place, and Tate's
theorem \cite[Theorem~1 and its corollaries]{Tate} gives the isogeny.
Both reverse implications follow at once.

For each $S$-weight $\lambda$ in \eqref{eq:eigen}, let
$Z_A(\lambda)$ and $Z_B(\lambda)$ denote the multisets of phases
on its weight spaces. The polynomial identity on the component
is equivalent to
\begin{equation}\label{eq:phases}
             Z_A(\lambda)^a=Z_B(\lambda)^a
                      \quad\text{for every }\lambda ,
\end{equation}
where powers are taken entry by entry.
Indeed, factor the polynomials over the fraction field of the
group algebra of $X^*(S)$. Multiplication by $a$ is injective on
this lattice. The phases have orders dividing $M_\sigma$, so the
answer depends only on $\gcd(a,M_\sigma)$ and is preserved on
passing to multiples. We may take the minimal successful divisors
of $M_\sigma$ as $D_\sigma$.
\end{proof}

In particular, $\mathcal P(A,B)$ has density
\begin{equation}\label{eq:local-density}
 \frac{1}{|\Sigma|}\#\{\sigma:\ V_\ell A|_S\simeq V_\ell B|_S\}.
\end{equation}
Indeed a successful exponent exists precisely when the two $S$-weight
multisets agree, since raising to $M_\sigma$ removes all phases.
Geometric isogeny of the reductions is equivalent to isogeny over
some finite extension. Also, for dimensions bounded by $g$, at
every retained place and every $a$ prime to $\prod_{p\le2g+1}p$
(the product is over primes), agreement forces isogeny over $k_v$
itself by the elementary Lemma~\ref{lem:rough} below.

\subsection{Two different extension degrees}
We give a variant in which the two counts need not be taken over
the same field.

\begin{corollary}\label{cor:unequal}
Let $g_A=\dim A>0$ and $g_B=\dim B>0$. Outside one set of density
zero the following holds for every $a,b\ge1$. Write
$d=\gcd(a,b)$, $e=a/d$, $e'=b/d$. Then
\begin{align*}
  N_{A,v}(a)=N_{B,v}(b)
   \quad\Longleftrightarrow\quad
    \Res_{k_{v,a}/k_{v,d}}(A_v\otimes k_{v,a})
     \sim_{k_{v,d}}
    \Res_{k_{v,b}/k_{v,d}}(B_v\otimes k_{v,b}).
\end{align*}
If equality holds, necessarily
\[
 e=\frac{g_B}{\gcd(g_A,g_B)},\qquad
 e'=\frac{g_A}{\gcd(g_A,g_B)},\qquad
 ee'\mid \frac{M_\sigma}{\gcd(d,M_\sigma)}.
\]
For the indicated $e,e'$ the answer depends only on the cyclic
subgroup up to conjugation and on $\gcd(d,M_\sigma)$.
\end{corollary}

\begin{proof}
Uniformly in $a\ge1$, the Weil bounds give
$N_{A,v}(a)=q_v^{ag_A}(1+O_{g_A}(q_v^{-a/2}))$.
If $ag_A\ne bg_B$, the leading terms differ by a factor at least
$q_v$ in one direction, ruling out equality for all large $q_v$.
This leaves only the indicated coprime pair $e,e'$.
The coefficients after a fixed power are integral polynomials
in the original coefficients by the fundamental theorem on symmetric
polynomials. Theorem~\ref{thm:uniform} therefore applies with variable
exponent $d$. The scalar argument gives the identity
\begin{equation}\label{eq:two-degrees}
               \det(1-u^e x^{ed}\mid V_\ell A)
                  =\det(1-u^{e'} x^{e'd}\mid V_\ell B)
\end{equation}
on the component. At Frobenius the left side is the polynomial of
the first Weil restriction over $k_{v,d}$, since Frobenius cycles
$e$ copies with return map $F_{A,v}^{ed}$. The right side has the
same interpretation. Apply Tate's theorem. Conversely the
$k_{v,d}$-points of the two restrictions are the points being counted.

For each fixed weight, the linear factors on the left of
\eqref{eq:two-degrees} have multipliers
$\xi^d\eta$ with $\xi\in Z_A(\lambda)$ and $\eta\in\mu_e$.
The right side uses $Z_B(\lambda)$ and $\mu_{e'}$.
Write $M'=M_\sigma/\gcd(d,M_\sigma)$. Ratios on the left include
all of $\mu_e$ for any weight present, whereas the ratios on the
right lie in $\mu_{\lcm(e',M')}$. Hence $e\mid M'$ since $(e,e')=1$.
Interchanging the sides gives $e'\mid M'$, as required.
\end{proof}

For an elliptic curve $E/K$ and a quadratic twist $E^\chi$,
take $A=E$ and $B=E\times E^\chi$. At places where
$\chi(\Frob_v)=-1$, the identity $(1-z)(1+z)=1-z^2$ gives
$N_{A,v}(2d)=N_{B,v}(d)$ for every odd $d$.

\subsection{A component of order two with period four}
Here is a small example of the extra factor $c_\sigma$.
Over $\Q$ let
\[
 E_1:\ y^2=x^3-x,\qquad E_2:\ y^2=x^3-2,\qquad
 L_0=\Q(\zeta_5),\qquad \Gal(L_0/\Q)=\langle\tau\rangle .
\]
Take $A=E_1^2$ and $B$ the image of $1-\tau^2$ on
$\Res_{L_0/\Q}E_{2,L_0}$. The Tate module of $B$ is $V_\ell E_2$
tensored with the two-dimensional summand of the regular representation
on which $\tau^2=-1$. Its eigenvalues at $\tau$ are $i,-i$.

The connectedness field of $A\times B$ is
$\Q(i,\sqrt{-3},\sqrt5)$. To verify this, after trivializing the
finite representation and defining both CM actions, the image lies
in the torus of two diagonal pairs $(x_1,y_1),(x_2,y_2)$ with
$x_1 y_1=x_2 y_2$, repeated on the multiplicity spaces.
This is the whole identity component. Indeed $61$ splits completely
in the two CM fields and in $L_0$. Its two Frobenius numbers
$\pi_j$ have norm $61$ in the respective CM fields and
$\pi_j/\bar\pi_j$ is nontorsion since the two prime ideals above
$61$ are distinct. Conjugating in the two CM fields independently
shows that $61,\pi_1,\pi_2$ are multiplicatively independent.
Thus the Frobenius at $61$ generates a dense subgroup of the
three-dimensional torus, using any $\ell\ne61$.
An element moving a CM field permutes the corresponding eigenspaces.
Among elements fixing both fields, membership in this torus is
equivalent to scalar action on the multiplicity factor of $B$,
that is, to fixing $\sqrt5$.

If $p\equiv23,47\bmod60$, both elliptic curves have trace zero and
Frobenius generates $\Gal(L_0/\Q)$. The normalized spectra of $A,B$
are respectively $i,-i$ and $1,-1$, each entry twice. Consequently
their counts agree exactly for $4\mid a$, although the component
has order two. For odd $a$ the counts are $(1+p^a)^2,(1-p^a)^2$,
and for $a\equiv2\bmod4$ they are
$(1+p^{a/2})^4,(1-p^{a/2})^4$. If both CM fields are inert and
$p\equiv\pm1\bmod5$, the spectra already coincide. If at least one
CM field splits, the two elliptic spectra cannot be matched up to
roots of unity, by the same conjugation argument as for $61$.
By Theorem~\ref{thm:local}, the tables of all degrees, multiples
of four, and no degrees thus have densities $1/8,1/8,3/4$.

\section{From a local equality to a geometric isogeny}\label{sec:descent}

In this section $X=A\times B$. Put
\[
       W(A,B)=\Hom_{\Kbar}(A,B)\otimes_\Z\Q .
\]
The action of $\Gamma_K$ on this space has finite image. It factors
through $\Sigma$, as does its action on $E_A$. Indeed every geometric
homomorphism is defined over a finite extension, and the Zariski closure
of the image of any open subgroup contains $H=H_\ell$.
By Faltings' theorem \cite{Faltings}, over $k=\overline{\Q}_\ell$
we have
\begin{equation}\label{eq:faltings}
 W(A,B)\otimes_\Q k=\Hom_H(V_A,V_B),\qquad
 E_A\otimes_\Q k=\End_H(V_A),
\end{equation}
where $V_A=V_\ell A\otimes k$ and similarly for $B$.
These identifications respect the component action by conjugation.
For example, apply Faltings over $K^\conn$, where the image is
Zariski dense in $H$. The representations of $H$ are semisimple.
We will use that a rank attained by a matrix in a rational space of
homomorphisms after scalar extension is a lower bound for the maximum
rank attained over $\Q$. Indeed the nonvanishing of one minor defines
a nonempty open set in an affine space, and its rational points are
Zariski dense even over $k$. A rational homomorphism can be multiplied
by a positive integer to obtain a morphism. Its Tate rank is twice
the dimension of its image.

\subsection{An isolated weight}
Fix $(T,B_\ell)$ in $H$ over $k$ and use the notation of
Section~\ref{sec:components}, with $B_\ell$ here denoting a Borel.
For a dominant weight $\lambda$, let $U_\lambda$ be the irreducible
module of highest weight $\lambda$, and let $M_{A,\lambda}$ be the
space of highest weight vectors of weight $\lambda$ in $V_A$.
Write $m_A(\lambda)=\dim M_{A,\lambda}$, and likewise for $B$.
The action of $\Sigma$ on the weights means the action using
representatives normalizing $(T,B_\ell)$. It is well defined, as
the representatives of a given component differ only by $T$.

\begin{lemma}\label{lem:cube}
Every $T$-weight of $V_A\oplus V_B$ is a vertex of the convex hull
of all these weights. All the weights of each $U_\lambda$ that
occurs form a single Weyl orbit, with multiplicity one in $U_\lambda$.
In particular, the full $\lambda$-weight space for a highest weight
in either representation is its highest weight space.

If a weight $\lambda$ is fixed by $\theta$ and a weight $\eta$ of
the joint representation satisfies $\eta|_S=\lambda|_S$, then
$\eta=\lambda$.
\end{lemma}

\begin{proof}
By Pink \cite[Theorem~5.10]{Pink} the connected group and the
tautological representation form a weak Mumford--Tate pair of
weights $\{0,1\}$, reversing the cocharacters if the dual convention
is used. In particular, as in the proof of
\cite[Proposition~3.1]{Orr}, the cocharacters conjugate into $T$
from the defining set span $X_*(T)_\Q$. To recall why, their
span is Weyl invariant. On the cocharacter space of the quotient
by the derived group the images span by generation. Each irreducible
root factor has nonzero projection of some such cocharacter, again
by generation. Taking differences with its Weyl translates gives
the entire reflection space of that factor. These spaces together
with the central directions give the assertion.

Choose a basis from the spanning set. In the resulting coordinates
all weights have entries in $\{0,1\}$, proving the vertex assertion.
In particular the constituents are minuscule, as also follows from
\cite[Corollary~5.11]{Pink}. Indeed the weight polytope of an
irreducible representation is the convex hull of the Weyl orbit
of its highest weight, whose weights all have multiplicity one.
Each weight of that representation must be a vertex, and two distinct
dominant weights have disjoint Weyl orbits.

Finally pull back the equality on $S$ by $N_\theta$. It gives
\[
                  \lambda=\frac1f\sum_{j=0}^{f-1}\theta^j\eta .
\]
All terms on the right are joint weights. A vertex can occur as
such an average only when every term equals it.
\end{proof}

The use of the \emph{joint} representation here is essential.
In particular, a fixed weight cannot coincide on $S$ with a weight
coming from a different geometric simple factor.

\subsection{Descent of an isogeny factor}
Write $A\preceq_k B$ if there is a homomorphism over $k$ from $A$
to $B$ with finite kernel. For $v$ and $\sigma$ as in
Theorem~\ref{thm:uniform}, an assertion about $\sigma$-invariant
maps is independent of the choice of representative of its class.

\begin{proposition}\label{prop:descent}
Outside one set of density zero, for every $a\ge1$, the following
statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $A_v\preceq_{k_{v,a}}B_v$, then
$m_A(\lambda)\le m_B(\lambda)$ for each highest weight $\lambda$
fixed by $\sigma$.
\item If $\sigma$ fixes $Z(E_A)$ pointwise, then
\[
 A_v\preceq_{k_{v,a}}B_v
    \quad\Longleftrightarrow\quad
 W(A,B)^{\sigma^a}\text{ contains a map with finite kernel}.
\]
For equal dimensions these are isogenies.
\item Suppose that $\sigma$ fixes a highest weight $\lambda$ of $V_A$
and $s^a$ acts as a scalar on $M_{A,\lambda}$ for the representative
$s$ of Lemma~\ref{lem:component}. Then $t_{A,v}(a)=t_{B,v}(a)$ implies
$m_A(\lambda)\le m_B(\lambda)$. If $\sigma$ fixes $Z(E_A)$ and
$\sigma^a$ fixes $E_A$ pointwise, this holds for every such $\lambda$.
In that case, for equal dimensions, trace equality implies both
conditions in \textup{(ii)}.
\end{enumerate}
\end{proposition}

\begin{proof}
Over a finite field, the factor condition is divisibility of
characteristic polynomials by semisimplicity and Tate's theorem.
Divisibility is given by vanishing of the remainder on division
by the monic characteristic polynomial of $A_v$. These are polynomial
equations in the coefficients. Apply Theorem~\ref{thm:uniform} to
these equations and to the trace equality.

For a fixed highest weight $\lambda$ of $A$, fixed also by $\sigma$,
Lemma~\ref{lem:cube} shows that the weight space for $\lambda|_S$
in either representation is exactly the corresponding highest
weight space, possibly zero. This space is preserved by $s$.
Evaluating the divisibility on $sz$ and factoring as in
\eqref{eq:phases} shows that the eigenvalue multiset of $s^a$ on
$M_{A,\lambda}$ is contained in that on $M_{B,\lambda}$. This proves
\textup{(i)}.

By \eqref{eq:faltings}, $E_A\otimes k$ is the product of the matrix
algebras $\End(M_{A,\lambda})$ with $m_A(\lambda)>0$, using the
isotypic decomposition. The action on the primitive central
idempotents is the permutation of these highest weights by $\sigma$.
Thus the assumption in \textup{(ii)} fixes every highest weight of $A$.
The inclusions of spectra give injections of the highest weight spaces
intertwining $s^a$, since $s$ has finite order. They extend uniquely
to an $H$-linear injection $V_A\to V_B$ by complete reducibility and
highest weight theory. Its conjugate by $s^a$ is still $H$-linear
and agrees on the highest weight spaces, hence is the same map.
By \eqref{eq:faltings}, taking invariants and using the rank observation
at the start gives a rational map in $W(A,B)^{\sigma^a}$ of full
source rank. Conversely such a map intertwines the $a$th power
of a lift of Frobenius, so gives the local factor inclusion by
Tate's theorem.

For \textup{(iii)}, compare the coefficient of the character
$a(\lambda|_S)$ in the two traces on $(sz)^a$. It is the trace of
$s^a$ on the corresponding highest weight space. On the $A$ side
it has absolute value $m_A(\lambda)$, taking any complex embedding
of the roots of unity. On the $B$ side it has absolute value at
most $m_B(\lambda)$. If $\sigma^a$ fixes $E_A$, then $s^a$ commutes
with every matrix algebra on a fixed multiplicity space, so the
scalar hypothesis holds. If all the highest weights are fixed and
the dimensions agree, all the multiplicity inequalities must be
equalities, with no remaining constituents on the $B$ side.
Equality in the triangle inequality implies that on each of these
spaces $s^a$ has the very same scalar action on both sides. The
intertwiners constructed in \textup{(ii)} now give an isomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global}]
In \textup{(i)}, a place in $\mathcal P(A,B)$ outside the exceptional
sets gives a geometric isogeny by Theorem~\ref{thm:local} and
Proposition~\ref{prop:descent}\textup{(ii)}. Conversely a geometric
isogeny is defined over a finite extension and gives a local isogeny
over a finite residue extension at all but finitely many places.
Part \textup{(iii)} of the proposition gives \textup{(ii)} of the
theorem since local isogeny implies trace equality. If $u$ is a
geometric isogeny fixed by $\sigma^a$, then $W(A,B)=u E_A$ is fixed
pointwise by $\sigma^a$ when $E_A$ is defined over $K$. This proves
the assertion on the exact degrees.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:density}]
By \eqref{eq:faltings} and equality of dimensions, geometric
nonisogeny gives a highest weight $\lambda$ with
$m_A(\lambda)>m_B(\lambda)$. Let $\Omega$ be its $\Sigma$-orbit.
Every weight in $\Omega$ has this same discrepancy.
Proposition~\ref{prop:descent}\textup{(i)} rules out all successful
degrees on every component fixing a point of $\Omega$, outside a set
of density zero. The stabilizer of $\lambda$ alone has proportion
$1/|\Omega|$, and its union of conjugates has at least this proportion.
Apply Chebotarev and use $|\Omega|\le 2g$. If $E_A$ is commutative,
every nonzero $m_A(\lambda)$ is one. The scalar condition of
Proposition~\ref{prop:descent}\textup{(iii)} is then automatic at each
fixed weight, proving the trace bound. Section~\ref{sec:sharpness}
proves attainment.
\end{proof}

Exactly the same orbit bound applies to the density of places where
$A_v\preceq_{\overline{k}_v} B_v$ if $A\not\preceq_{\Kbar} B$,
with $2\dim A$ in place of $2g$. In fact a surplus highest weight
exists by \eqref{eq:faltings} and the full source rank criterion.
There is a trace version in unequal dimensions as well. If $E_A$
is defined over $K$ and $\mathcal T(A,B)$ has positive upper density,
then $A\preceq_{\Kbar} B$. Indeed all the highest weight inequalities
in Proposition~\ref{prop:descent}\textup{(iii)} hold at a single
retained comparison.

\begin{example}\label{ex:trace}
The trace criterion can fail even when both centres are defined
over the ground field. In dimension four it can also exceed the
bound in Theorem~\ref{thm:density} without commutativity.
Work over $K=\Q(i,\sqrt{-3})$. Consider the two splitting fields over
$\Q$ of
\[
                X^4-5X^2+2,\qquad X^4-7X^2+5.
\]
For $X^4-aX^2+b$, adjoining the roots of the quadratic in $X^2$
first gives $\Q(\sqrt{a^2-4b})$. Neither quadratic root is a square
there, since its norm $b$ is not a rational square. Their product $b$
is also nonsquare in that field. The splitting field thus has degree
eight and acts on two chosen square roots by all signed permutation
matrices of degree two. Its three quadratic subfields are given by
the square classes of $b,a^2-4b,b(a^2-4b)$.
The classes $2,17,5,29,-1,3$ are independent. As every nontrivial
finite $2$-group has a quadratic quotient, the two extensions remain
disjoint of degree eight over $K$.

Take the tensor product $R$ of the two integral signed permutation
representations. Twist the fourth powers of elliptic curves with CM by
$\Q(i)$ and $\Q(\sqrt{-3})$, respectively, by the same $R$.
This uses the homomorphism into $\GL_4(\Z)$ acting on the four
factors. The resulting varieties are geometrically nonisogenous and
the centres of their endomorphism algebras are defined over $K$.
Each signed permutation representation has trace zero off its two
central elements. Thus the two first traces vanish together on a set
of density $1-(2/8)^2=15/16$, whereas the point count agreement set
has density zero by Theorem~\ref{thm:global}. Here $15/16>1-1/8$.
\end{example}

\subsection{The largest image of a local homomorphism}

When the component fixes every weight of $A$, we can measure even
partial matches of the two spectra. This holds at all places if the
algebraic monodromy group of $A$ is connected. Indeed projection
maps $H$ onto that connected group, carrying a maximal torus and
Borel onto such a pair. The projection of $s$ normalizes this pair,
so belongs to the projected torus.

\begin{proposition}\label{prop:rank}
Outside a set of places of density zero, whenever $\sigma$ fixes
all $T$-weights of $A$, for all $a\geq1$ one has
\[
 \max_{\phi\in\Hom_{k_{v,a}}(A_v,B_v)}\dim\im\phi
       =\max_{\phi\in W(A,B)^{\sigma^a}}\dim\im\phi .
\]
In particular, if $A$ has connected algebraic monodromy, then outside
one set of density zero and for every $a$, the existence of a nonzero
local homomorphism over $k_{v,a}$ is equivalent to the existence of a
nonzero geometric homomorphism fixed by $\sigma^a$.
\end{proposition}

\begin{proof}
Twice the maximum on the left is the degree of the greatest common
divisor of the two Frobenius polynomials. Indeed over $k$ the
maximum intertwining rank for the semisimple Frobenius operators
is the sum of the minima of the two multiplicities at each eigenvalue.
Tate's theorem and the rational rank observation give the assertion
over the finite field. Every possible gcd degree is detected by
rank conditions on the Sylvester matrix. By Theorem~\ref{thm:uniform}
it thus equals the generic gcd degree on the component, simultaneously
for all $a$. Concretely, use the vanishing of all minors of each size,
and the density in Lemma~\ref{lem:component} to compute generic rank
on $sS$.

By Lemma~\ref{lem:cube}, each weight of $A$ can match only the same
weight of $B$ on $S$. For a given common irreducible type $U_\lambda$
and any of its weights $\eta$, restriction gives an isomorphism
\[
 \Hom_H(V_A[\lambda],V_B[\lambda])
       \ \longrightarrow\ \Hom_k(V_A(\eta),V_B(\eta)).
\]
Here brackets denote isotypic summands and parentheses weight spaces.
This follows since $\eta$ belongs to no other type and has multiplicity
one in $U_\lambda$. The restriction commutes with conjugation by $s^a$,
because the weights are fixed. Thus the contribution to the generic
gcd from this one weight is the maximum rank on the multiplicity
spaces of an invariant map between the two isotypic summands.
It is the same for every weight of $U_\lambda$, and a maximizing
map has this rank at \emph{all} of them, since an $H$-map is the identity
on the irreducible factor tensored with a multiplicity map.
Summing over the $\dim U_\lambda$ weights and then over the common
types gives the largest rank in $\Hom_H(V_A,V_B)^{s^a}$.
Apply \eqref{eq:faltings} and descend the rank to $\Q$.
\end{proof}

\begin{example}\label{ex:qm}
In Proposition~\ref{prop:rank}, rationality of all geometric
endomorphisms alone would not suffice. By
\cite[Theorem~1.2.4]{CLV}, take two geometrically nonisogenous
simple fourfolds from the family of Cantoral-Farf\'an, Lombardo
and Voight and put $K=\Q(i)$. Both have endomorphism field $K$
and connectedness field $\Q(\zeta_8)$. Over $\overline{\Q}_\ell$
each Tate representation is two copies of a four-dimensional
orthogonal similitude representation with multiplier the cyclotomic
character. Indeed the quaternion algebra acts as a full two by two
matrix algebra on the multiplicity factor. Its Rosati involution is
symplectic, so the alternating polarization induces a symmetric form
on the other factor. The connected group on that factor is
$\mathrm{GSO}_4$, and the nonidentity component has determinant
the negative of the square of the multiplier
\cite[proof of Theorem~2.3.4]{CLV}.

At a good place inert in $\Q(\zeta_8)/K$, divide the eigenvalues
on each four-dimensional factor by $\sqrt{q_v}$. They are stable
under inversion with product $-1$. Both $1$ and $-1$ must occur,
since the other roots occur in reciprocal pairs. Thus both local
characteristic polynomials have the factor $X^2-q_v$, and Tate's
theorem gives a nonzero homomorphism over $k_v$. Globally the
geometric Hom space is zero. At the split places the projection of
the component to the first monodromy group lies in its identity
component, so every weight of $A$ is fixed as above. By
Proposition~\ref{prop:rank} the density of places with a nonzero
local homomorphism, even allowing arbitrary finite residue extensions,
is exactly $1/2$.
\end{example}

\section{A gap below the largest density}\label{sec:gap}

The density bound can be made sensitive to common factors.
For a geometrically nonisogenous pair of the same dimension $g$,
write, up to isogeny over $\Kbar$,
\[
                  A\sim C\times A',\qquad B\sim C\times B',
             \qquad \Hom_{\Kbar}(A',B')=0 .
\]
Such a decomposition follows by taking the minimum multiplicity
of each geometric simple factor. Put $h=\dim A'=\dim B'>0$ and
$\delta=\operatorname{dens}\mathcal P(A,B)$. No descent of this
decomposition to $K$ is assumed.

\begin{theorem}\label{thm:gap}
The density satisfies the following alternative.
\[
              \delta=1-\frac1{2h}
              \qquad\text{or}\qquad
              \delta\leq 1-\frac3{4h}.
\]
In the first case the two residual varieties $A',B'$ are of CM type
with commutative endomorphism algebras. There is a Galois extension
of $K$ of degree $2h$ such that, up to density zero, $\mathcal P(A,B)$
consists exactly of the places which do not split completely in it.
If $h=g$ in this case then $A,B$ are simple over $K$ and
$\End_K^0(A)=\End_K^0(B)=\Q$.
\end{theorem}

\begin{proof}
Continue with the joint group of Section~\ref{sec:descent}.
The two lists of highest weights with positive and negative
multiplicity discrepancy are denoted by $\Lambda_+$ and $\Lambda_-$.
Faltings' theorem gives disjoint irreducible supports for two
nonisogenous geometric simple factors. Consequently
\[
 \sum_{\lambda\in\Lambda_+}
       (m_A(\lambda)-m_B(\lambda))\dim U_\lambda=2h,
\]
and the analogous formula holds on $\Lambda_-$ with $A,B$
interchanged. These are the multiplicities left after cancelling
the common part. Each list is stable under $\Sigma$.

Assume $1-\delta<3/(4h)$. The stabilizer of every weight in either
list lies among the unsuccessful elements of $\Sigma$, by
Proposition~\ref{prop:descent}\textup{(i)} in the appropriate
direction. In particular every orbit has size $>4h/3$ and at most
$2h$. If two stabilizers were distinct, the larger would have size
at least $|\Sigma|/(2h)$, and at least half of the larger would lie
outside the smaller. The union would have size at least
$3|\Sigma|/(4h)$, a contradiction.

All these stabilizers therefore coincide with a normal subgroup $J$.
Each list consists of one orbit, since two orbits could not fit into
the dimension sum. Both the dimension of the irreducible type and the
absolute discrepancy are constant on each orbit. Their product must
be one, so both orbits have size $2h$ and $\Sigma/J$ acts regularly
on each. In particular each residual module consists of $2h$ distinct
characters of $H$. Its commuting algebra over $k$ is $k^{2h}$,
so the geometric endomorphism algebra is commutative of dimension
$2h$, as claimed.

By \eqref{eq:local-density} success is equality of the restricted
weight multisets. The common part cancels on restriction.
For two residual weights $\lambda,\eta$, their restrictions to $S$
agree precisely when their averages under $\langle\theta\rangle$
agree. Indeed pull back by the surjective norm $N_\theta$.
These averages are determined by the image of $\sigma$ in $\Sigma/J$,
which acts on the two residual lists. Thus success is constant on
cosets of $J$. The identity coset fails and two failing cosets
would have proportion $1/h$. This proves the equality and identifies
the extension as $(K^\conn)^J$.
If $h=g$, the transitive permutations of the $2g$ primitive
idempotents on either side leave only scalars in the commuting
algebra. Taking invariants in \eqref{eq:faltings} proves the last
assertion.
\end{proof}

\begin{corollary}\label{cor:second}
As $K$ and the geometrically nonisogenous pair of dimension $g$ vary,
the second largest value of $\operatorname{dens}\mathcal P(A,B)$ is
\[
        \begin{cases}
          1/4 & g=1,\\
          5/8 & g=2,\\
          1-1/(2g-2) & g\ge3 .
        \end{cases}
\]
\end{corollary}

\begin{proof}
Theorem~\ref{thm:gap} gives the upper bounds. For $g\ge3$ use
$3/(4g)\ge1/(2g-2)$ if $h=g$, and $h\le g-1$ otherwise.
In these dimensions equality is attained by adjoining a common
elliptic curve to the pair of dimension $g-1$ constructed in
Theorem~\ref{thm:sharpness}. For $g=1$ take the two CM elliptic
curves of Section~\ref{sec:local}. Simultaneous inertia in the two
independent quadratic fields has density $1/4$, and away from this
set their reductions are geometrically nonisogenous up to finitely
many exceptions.

For $g=2$ take the Jacobians over $\Q$ of the smooth projective curves
\[
                 y^2=x^5-1,\qquad
                 y^2=4x^5-30x^3+45x-22 .
\]
By \cite[Theorem~5.1 and Table~1a]{BS} they have full CM by the
fields $E_1,E_2$ defined by $X^4+5X^2+5$ and $X^4+10X^2+20$,
respectively. These are cyclic quartic fields with common real
subfield $\Q(\sqrt5)$. Indeed $E_1=\Q(\zeta_5)$, and multiplying
a root of the first polynomial by $\sqrt2$ gives a root of the
second. In $E_1(\sqrt2)$ the second field is fixed by the product
of complex conjugation on $E_1$ with the involution of $\Q(\sqrt2)$.
In particular their compositum has degree eight and the Jacobians
are geometrically simple and geometrically nonisogenous.

The action on each CM field is the restriction of the absolute
Galois action. To see this, compare the embeddings occurring in the
Lie algebra after Galois conjugation. The CM type has trivial
translation stabilizer in a cyclic quartic field, and the action on
the field is uniquely determined by its action on the type.
If the component fixes one of the fields, that side has a fixed
highest weight and the comparison fails. If its restrictions to both
are nontrivial, both cyclic subgroups contain complex conjugation on
the respective fields. For every weight $\lambda$ on either side its
orbit then contains the dual weight $\nu-\lambda$, in additive
notation. Every orbit average is $\nu/2$. The two restricted weight
multisets thus agree. Formula~\eqref{eq:local-density} gives
$1-1/4-1/4+1/8=5/8$.
\end{proof}

\begin{proposition}\label{prop:surface}
For geometrically nonisogenous abelian surfaces, the values of
$\delta$ strictly above $1/2$ are precisely
\[
                         \frac9{16},\quad\frac58,\quad\frac34 .
\]
All three occur for geometrically simple surfaces. In the first
case the density of agreement at degree one is $5/16$.
\end{proposition}

\begin{proof}
If $\delta>1/2$, each orbit of a surplus highest weight has size
at least three. The corresponding representations are one-dimensional,
with multiplicity one on the first side and zero on the second.
The involution $\lambda\mapsto\nu-\lambda$ commutes with the component
action and maps this orbit to itself, since a disjoint orbit of this
size would not fit. It has no fixed point on the orbit. A self-dual
line of multiplicity one could not have a nondegenerate alternating
pairing with multiplier $\nu$. Thus the orbit has size four.
The same argument applies to the other side.

By \eqref{eq:faltings} both varieties have commutative geometric
endomorphism algebras of dimension four. Their geometric simple
factors cannot be two distinct CM elliptic isogeny classes.
Transitivity would interchange them, hence their CM fields would
be isomorphic, making the elliptic curves geometrically isogenous.
Each surface is therefore geometrically simple with a quartic CM
field. The automorphism group of that field acts transitively on
its four embeddings, so the field is Galois. It cannot be biquadratic,
since every choice of a CM type on a biquadratic CM field is induced
from a quadratic subfield. In a cyclic quartic CM field all four
types are translates. Thus the two cyclic quartic fields $E_1,E_2$
are distinct.

The group $G=\Gal(KE_1E_2/K)$ is now a subgroup of $C_4\times C_4$
surjecting onto both factors. As in the preceding proof, the
comparison succeeds exactly for elements with both projections
nontrivial. Thus
\[
          \delta=1-\tfrac14-\tfrac14+1/|G|,\qquad
          |G|\in\{4,8,16\}.
\]
The two larger densities have already been realized. To get $9/16$
over $\Q$ take the fields given by the rows $[5,5,5]$ and $[8,4,2]$
of \cite[Table~1a]{BS}. The latter is defined by $X^4+4X^2+2$
and occurs for the curve $y^2=x^5-3x^4-2x^3+6x^2+3x-1$.
Their distinct real quadratic subfields force disjointness.

Finally an element projecting to a generator of $C_4$ acts by a
single four-cycle on the CM lines. Its characteristic polynomial
is $X^4+q_v^2$ by the determinant. The involution instead exchanges
each pair of dual lines. On each such plane the multiplier is $q_v$
and the trace is zero, giving $(X^2+q_v)^2$ for the full polynomial.
When $|G|=16$, four elements have both projections of order four
and one has both of order two. The other four successful elements
have different orders. Their two normalized spectra consist of
primitive eighth roots on one side and the two primitive fourth
roots, each repeated twice, on the other. They agree after taking
$a$th powers exactly for $8\mid a$. Thus for $\delta=9/16$ the densities
of all degrees, only multiples of eight, and no degrees are
$5/16,4/16,7/16$, respectively. For example at $p=19$ the two
Jacobians of the rows $[5,5,5]$ and $[8,4,2]$ have counts $400$
and $362$. They first agree at degree eight. For $|G|=4$ or $8$
the two nontrivial projections of any successful element have equal
orders, since $G$ is the graph of an isomorphism or the fibre
product over $C_2$. In these two cases the density of agreement at
degree one equals $\delta$.
\end{proof}

\section{Sharpness in every dimension and all rational densities}\label{sec:sharpness}

\begin{theorem}\label{thm:sharpness}
For every \(g\geq 1\) there are a number field \(K\), a cyclic extension
\(M/K\) of degree \(2g\), and two geometrically simple CM abelian
varieties \(A_1,A_2\) of dimension \(g\) over \(K\) which are not
geometrically isogenous, with the following properties. At every common
good place \(v\) of absolute residue degree one outside a finite set,
\begin{enumerate}
\item if \(v\) does not split completely in \(M\), the reductions are
      isogenous over \(k_v\),
\item if \(v\) splits completely in \(M\), the reductions have no
      nonzero homomorphism between them over \(\overline{k}_v\).
\end{enumerate}
In particular the density \(1-1/(2g)\) in Theorem~\ref{thm:density}
is attained for point counts and for Frobenius traces, both with
variable degree and with any one prescribed degree, including \(1\).
\end{theorem}

\begin{theorem}\label{thm:rational-density}
Let $\alpha\in[0,1]\cap\Q$. There are a number field $K$ and
abelian varieties $A,B$ of equal positive dimension over $K$ with
commutative geometric endomorphism algebras having the following
property. Outside a set of places of density zero, exactly one
of the following occurs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A_v\sim_{k_v}B_v$.
\item For every $a\ge1$ the two power traces differ and the two
point counts differ.
\end{enumerate}
The density of the first alternative is $\alpha$. If $\alpha<1$ one may
require $\Hom_{\Kbar}(A,B)=0$. For $\alpha=M/N$ with $0<M<N$ one
can take
\[
                           \dim A=\sum_{f=M+1}^N \frac{f}{\gcd(2,f)}.
\]
\end{theorem}

For comparison, Walji \cite[Theorem~1.2]{Walji} proves that the
matching densities of traces of pairs of irreducible complex Galois
representations over $\Q$, in varying dimension, are dense in
$[0,1]$. Here we allow the number field to vary and use products
of geometrically simple CM varieties. Theorem~\ref{thm:uniform}
already implies rationality for any given pair.

We first choose two CM types with identical counts on every coset
of every nontrivial subgroup of a cyclic group. We then descend
the varieties while retaining a prescribed generator on the
endomorphisms. Using tame inertia for this generator gives control
of its action on the Tate modules and lets us combine several pairs
independently.

\subsection{The CM types}
Put \(n=2g\) and \(C=\Z/n\Z\). We use cyclic CM fields \(E_i/\Q\) of
degree \(n\), with chosen generators \(s_i\) of their Galois groups.
Identify the embeddings of \(E_i\) into \(\Qbar\) with \(C\) by
\(x\mapsto s_i^x\). Complex conjugation corresponds to \(g\).
A CM type is the positive set of a sign function \(b\) on \(C\) with
\(b(x+g)=-b(x)\). It is primitive precisely when the translation
stabilizer of \(b\) is trivial, since a type induced from a proper
subfield is constant on the cosets of a nontrivial subgroup and conversely.

First suppose \(g\geq4\). Choose a prime \(\ell\equiv 1+n\pmod{2n}\)
by Dirichlet's theorem, and take \(E_1=E_2=E\) to be the subfield of
degree \(n\) in \(\Q(\zeta_\ell)\), with the same generator on each side.
The index \((\ell-1)/n\) is odd, so \(E\) is CM. Define \(d(x)\) by
the identity in the integral group ring of \(C\)
\[
   \sum_{x\in C}d(x)[x]=\prod_{p\mid n}\bigl([0]-[n/p]\bigr),
\]
where \(p\) ranges over primes. The elements \(n/p\) generate subgroups
of pairwise coprime orders, so the subset sums are distinct. Thus \(d\)
takes values in \(\{0,1,-1\}\), and translation by \(g\) negates it.
For every nontrivial subgroup \(D\subset C\), the image of this product
in \(\Z[C/D]\) vanishes because \(D\) contains some \(n/p\). In particular
the sum of \(d\) on each coset of \(D\) is zero.

The support \(S\) of \(d\) has size \(2^{\omega(n)}<g\), where
\(\omega(n)\) counts distinct prime divisors. Indeed, if \(n\) has
at most one odd prime divisor this follows from \(g\geq4\), with
\(g=4\) checked separately. For \(t\geq2\) odd prime divisors we have
\(g\geq3^t>2^{t+1}\). Let \(u\) vanish on \(S\), and off \(S\) take
it to be the sign of \(d(y-1)+d(y+1)\) at \(y\), choosing either sign
at zeros so that \(u(y+g)=-u(y)\). The two functions
\[
                 b_1=u+d,\qquad b_2=u-d
\]
define types \(\Phi_1,\Phi_2\) having equal cardinalities on every
coset of every nontrivial \(D\). Both are primitive, since for each
\(p\mid n\) the values at \(0\) and \(n/p\) are opposite. They are
not translates, as witnessed by
\[
 \sum_{x\in C}\bigl(b_1(x)b_1(x+1)-b_2(x)b_2(x+1)\bigr)
     =2\sum_{y\notin S}|d(y-1)+d(y+1)|>0.
\]
Indeed there are two consecutive points outside \(S\), and the first
point of a maximal gap of length at least two has just one neighbour
in \(S\).

For instance, in dimension six one may take \(E=\Q(\zeta_{13})\)
and \(s(\zeta_{13})=\zeta_{13}^2\). The construction gives the two sets
\[
                 \{0,1,2,9,10,11\},\qquad \{1,2,4,6,9,11\}.
\]
Both have counts \(1,2,2,1\) in the four residue classes modulo \(4\).
This accounts for the subgroup of order three. All other nontrivial
subgroups contain complex conjugation.

For \(g=1,2\), take distinct primes \(\ell_i\equiv1+n\pmod{2n}\) and use
the degree \(n\) subfields of \(\Q(\zeta_{\ell_i})\). These fields are
linearly disjoint. Every type is primitive, since every nontrivial
subgroup of \(C\) contains \(g\).
For $g=3$, take an imaginary quadratic field $I$ of prime conductor
$q_0\equiv3\bmod4$ and real cyclic cubic fields $R_1,R_2$ of distinct
prime conductors $q_1,q_2\equiv1\bmod6$. Use three distinct primes.
Take $E_j=IR_j$. Here $E_1\cap E_2=I$. On each field choose a
type with two embeddings restricting to the identity on $I$ and
one to conjugation. A subgroup of order three cannot preserve this
type, nor can complex conjugation, so the type is primitive.

All conductor primes can be chosen greater than $3$ and outside any
prescribed finite set. In each case the two primitive types give
geometrically nonisogenous varieties by the CM classification
\cite[\S3]{MilneCM}. For later use, identify the embeddings of the
two fields with $C$ using generators that agree on the intersection.
For every nontrivial subgroup $D$ of $C$ the counts on each coset
agree even after simultaneous Galois translation of the two types.
For $g\ge4$ this follows from the common field. When $D$ has even
order, each count is $|D|/2$ since $D$ contains complex conjugation.
The only remaining case is $g=3$, $|D|=3$. Its cosets are the
two fibres over the embeddings of $I$, and the two restrictions
of any Galois translation to $I$ agree.

\subsection{Choosing fields of definition}

\begin{lemma}\label{lem:cm-good}
Let $E/\Q$ be an abelian CM field and let a CM type on $E$ and a
fractional ideal lattice be given. Fix a finite set of rational
primes not containing $3$. There is a model of the corresponding
abelian variety, with its $\OO_E$-action, over a finite Galois
extension $L/\Q$ containing $E$, with good reduction at all places
above those primes and with $L/E$ unramified there.
\end{lemma}

\begin{proof}
Start with the given lattice, a compatible polarization and an
ordered basis of the $3$-torsion over $\Qbar$
\cite[\S3 and Proposition~7.9]{MilneCM}. The reflex field is
contained in $E$. Let $L_0$ be the fixed field of the stabilizer in
$\Gamma_E=\Gal(\Qbar/E)$ of the isomorphism class of all these data,
including the $\OO_E$-action. At each specified place the image of
an inertia element on the maximal abelian extension of the reflex
field is represented by an id\`ele $b$ which is a local unit there
and $1$ at all other finite places. By CM reciprocity
\cite[Lemma~9.7 and Theorem~9.17]{MilneCM}, the reflex norm
$u=N_\Phi(b)$ preserves the completed lattice, is $1$ at $3$ and
satisfies $u\bar u=\chi_{\rm cyc}$ for this inertia element. Indeed
the quotient is a positive rational number and a unit at every
finite place, with the reciprocity convention of that theorem.
Thus the transported polarized lattice with its marking and basis
is isomorphic to the original one. This proves that $L_0/E$ is
unramified at the specified places.

An automorphism preserving the polarization has finite order, and
if it fixes the basis at $3$ it is trivial. The unique isomorphisms
therefore give descent to $L_0$. CM gives potentially good reduction
\cite[Proposition~7.12]{MilneCM}. The finite inertia image on the
$3$-adic Tate module is trivial since it lies in the torsion-free
principal congruence subgroup modulo $3$. Apply the
N\'eron--Ogg--Shafarevich criterion and take the normal closure
over $\Q$. The conjugates of $L_0$ are unramified over $E$ at
all the specified places, hence so is their compositum.
\end{proof}

\subsection{Cyclic descent using inertia}

We use a family to mean one pair of types chosen above, or a
single primitive type on a cyclic CM field of prime conductor.
In each family all fields have the same degree $n$. When using
several families we take disjoint sets of conductor primes,
all greater than $3$.

\begin{lemma}\label{lem:independent}
For any finite collection of these families there are models over
a common number field $K_0$ and elements $\tau_i\in\Gamma_{K_0}$,
one for each family of degree $n_i$, with the following properties.
The action of $\tau_i$ on each endomorphism field of its family
generates the Galois group and is given by restriction.
The element $g_i=\rho_3(\tau_i)$ on the joint Tate module satisfies
$g_i^{n_i}=-1$ on family $i$ and $g_i=1$ on all others.
The classes of the $g_i$ generate a direct product of cyclic groups
of orders $n_i$ in the component group.
\end{lemma}

\begin{proof}
For a fixed family, omit its index and let $\tau$ be the product,
in any chosen order, of lifts of generators of tame inertia at
its distinct conductor primes. On each CM field $E$ of the family,
$s=\tau|_E$ is a generator. Indeed each prime conductor subfield
is totally ramified at its conductor and unramified at the other
primes. In degree six the actions on $I$ and $R_j$ have coprime
orders two and three.

We have
\[
                    \operatorname{Cl}(E)^{\langle s\rangle}=1.
\]
In fact if \(s\mathfrak a=(z)\mathfrak a\), the norm of \(z\) is a
positive rational unit, hence \(1\). By Hilbert's Theorem~90,
\(z=s(y)/y\), so \(\mathfrak a/(y)\) is an invariant fractional ideal.
Such ideals are generated by the products of all primes above each
rational prime. At unramified primes these products are principal.
For a subfield of \(\Q(\zeta_\ell)\) of prime conductor \(\ell\), the
only ramified prime is generated by the relative norm of \(1-\zeta_\ell\).
For \(IR_j\) each ramified
product is the extension of the unique prime above the corresponding
ramified rational prime in \(I\) or \(R_j\), since the other field
is unramified there. These ideals are principal by the same norm
argument for both \(R_j\) and \(I\).

Fix one of our types \((E,\Phi)\). Consider pairs \((X,\iota)\) of
this type over \(\Qbar\) with full \(\OO_E\)-action, up to isomorphisms
preserving the action. By the CM classification and its descent to
\(\Qbar\) \cite[\S3.11, Propositions 3.12, 3.13 and 7.9]{MilneCM},
these varieties are simple with endomorphism ring \(\OO_E\).
Their marked isomorphism classes form a torsor under
\(\operatorname{Cl}(E)\). Indeed the complex tori are
\(\C^\Phi/\Phi(\mathfrak a)\) for fractional ideals \(\mathfrak a\)
up to homothety, and the action of an integral ideal \(\mathfrak b\)
by \(X\mapsto X/X[\mathfrak b]\) replaces \(\mathfrak a\) by
\(\mathfrak b^{-1}\mathfrak a\).

Since \(E/\Q\) is abelian, the operation
\[
          (X,\iota)\longmapsto
          ({}^\tau X,{}^\tau\!\iota\circ s^{-1})
\]
preserves the type. It carries the action of \(\mathfrak b\) to that
of \(s\mathfrak b\), by the description using the kernel \(X[\mathfrak b]\).
In additive coordinates on the torsor it thus acts as \(a\mapsto s a+t\)
for a fixed \(t\). Since \(1-s\) is injective on the finite class
group, it is surjective. A fixed class gives an isomorphism
\(h\colon {}^\tau X\to X\) satisfying
\[
                  h\,{}^\tau\!\iota(z)\,h^{-1}=\iota(sz).
\]

Choose these pairs and maps for the whole family and take a finite
Galois extension $L/\Q$ containing its CM fields and defining the
pairs and maps. By Lemma~\ref{lem:cm-good} one may arrange good
reduction and no ramification over $\Q$ at the conductor primes
of every other family. Indeed the CM fields are unramified there.
First take good models in the fixed marked classes and transfer
the isomorphisms $h$ to these models. At each of the other
conductor primes, inertia fixes the models and their conjugates
and acts trivially on their $3$-adic Tate modules. By faithfulness
it fixes the isomorphisms and their conjugates as well. Hence
adjoining all these maps preserves the unramified condition.

Write \(e\) for the order of \(\tau|_L\). For each pair the product
\[
           H=h\,{}^\tau h\cdots{}^{\tau^{e-1}}\!h
\]
is an automorphism of \(X\), and \(h\,{}^\tau Hh^{-1}=H\) by cyclic
permutation. Consequently \(H\) belongs to
\((\OO_E^\times)^{\langle s\rangle}=\{1,-1\}\).
Choose one conductor prime $q$ of the family and adjoin to $L$
all roots of $X^{2^k}-q$ for sufficiently large $k$. This splitting
field is unramified at the other odd conductor primes. The lift of
tame inertia at $q$ acts with order $2^k$ on this splitting field.
Indeed $\Q_q(\mu_{2^k})/\Q_q$ is unramified, and the polynomial
is Eisenstein over it, giving a totally tamely ramified extension. The other
inertia elements in the product act trivially on this field.
We can therefore make the new order of $\tau$ divisible by $2e$.
The new product of isomorphisms is $1$ for each object. Thus the
maps give cyclic descent data, effective by Galois descent for
projective varieties, with the group laws descending as well.
For instance, tensoring the translates of an ample line bundle
gives an equivariant ample bundle, a power of which gives a
projective embedding to which linear descent applies.

Descend to the fixed field $K_i$ of $\tau_i$ in the enlarged
field for family $i$. On the descended endomorphisms the action
of $\tau_i$ is the prescribed generator by the identity for $h$.
In fact every element of $\Gamma_{K_i}$ acts on each endomorphism
field of this family by restriction, since on the enlarged field
it acts as a power of $\tau_i$.
Each $\tau_i$ fixes the other fields $K_j$ and acts trivially on
the corresponding Tate modules, by the unramified and good
reduction conditions. Hence all $\tau_i$ belong to $\Gamma_{K_0}$
for the compositum $K_0$ of the $K_i$.

On each variety in the $i$th family, $g_i$ acts by one cycle
on the $n_i$ embedding lines \cite[Proposition~7.3]{MilneCM}.
Its $n_i$th power is scalar, the product around this cycle.
Since $n_i$ is even, the product is minus the determinant, hence
$-\chi_3(\tau_i)^{n_i/2}=-1$ for the cyclotomic character $\chi_3$.
Here every inertia element in the product is away from $3$.
We check that the element acting as $-1$ on this entire family
and $1$ elsewhere belongs to the joint connected group $T$.
By the Mumford--Tate theorem for CM abelian varieties
\cite[\S\S4--5]{YuCM}, this group is the torus generated by all
Galois translates of the joint Hodge cocharacter. The cocharacter
in embedding coordinates consists of the indicator functions of
the CM types. The composita for the different families are linearly
disjoint by their conductors. Apply complex conjugation on the
$i$th family alone and subtract the original cocharacter. Every
coordinate in this family is now $1$ or $-1$, and the other
coordinates are zero. Evaluation at $-1$ gives the desired element. The matrices $g_i$ commute since they act on
disjoint summands. Finally $T$ preserves each embedding line, so a product
$\prod_i g_i^{a_i}$ in $T$ requires $n_i\mid a_i$ for every $i$.
This proves the last assertion.
\end{proof}

\subsection{The comparison on a component}

Apply Lemma~\ref{lem:independent} to a collection of pairs.
For each pair choose a divisor $f_i>1$ of $n_i$ and pass to the
fixed field $K$ in the connectedness field of the subgroup generated
by the classes of $g_i^{n_i/f_i}$. This leaves the connected
group unchanged. The component group is now
$\prod_i C_{f_i}$. On a component with coordinates $(u_i)_i$ use
the representative $\prod_i g_i^{v_i}$, where
$v_i=(n_i/f_i)u_i$ and $0\le u_i<f_i$. Index the embeddings in
each pair by the generators in the lemma.

If $u_i\ne0$, each orbit $O$ of translation by $v_i$ on the
embedding lines has length $l=f_i/\gcd(f_i,u_i)$. At a point of the
component given by the representative times $t\in T$, the
characteristic polynomial on the orbit is
\[
               X^l-(-1)^{lv_i/n_i}\prod_{x\in O}t_{i,\pm,x}.
\]
Here $t_{i,\pm,x}$ denotes the coordinate of $t$ on the line
labelled by $x$ for the two choices of type. The sign follows by
taking the $l$th power, using $g_i^{n_i}=-1$ on the pair.
The products agree on both sides. Indeed their pairings with
each simultaneous Galois translate of the Hodge cocharacter agree
by the coset counts. Thus this pair contributes identical spectra
on the whole component.

For $u_i=0$ the representative acts trivially on this pair.
All the characters from one side of these remaining pairs are
disjoint from those on the other by \eqref{eq:faltings}, since all
the geometric simple factors are pairwise nonisogenous. This
persists on multiplying the weights by any $a\ge1$, since the
character lattice is torsion-free. If even one such pair remains,
the trace identity fails for every $a$.

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
Use a single pair in dimension $g$ with $f=n=2g$. Let $M$ be the
connectedness field over $K$. It equals $KE_1E_2$, since the
chosen generator acts faithfully on each endomorphism field by
restriction, and the endomorphisms are defined over $M$. The
calculation on nonidentity components and Tate's theorem prove
the assertion at nonsplit places, even without the absolute
degree restriction, away from the finite set of bad or ramified
places and those above $3$.

Let $v$ have residue field $\F_p$ and split completely in $M$,
omitting also the finitely many ramified rational primes. Choose
$w$ above $v$ in $M$ and put $\mathfrak p_i=w\cap E_i$. All these
primes have residue degree one, so $p$ splits completely in
each $E_i$. By the Shimura--Taniyama formula
\cite[Theorem~8.1 and Remark~8.6(a)]{MilneCM}, Frobenius at $w$
on the $i$th variety is induced by $\pi_i\in\OO_{E_i}$ with
\[
                  (\pi_i)=\prod_{x\in\Phi_i}s_i^{-x}\mathfrak p_i .
\]
Here $s_i$ is the chosen generator on $E_i$, and the norm of
$w$ to $E_i$ is $\mathfrak p_i$. All primes in each indexed list
are distinct. Primitivity implies that the stabilizer of the ideal
$(\pi_i^a)$ is trivial for every $a\ge1$. Thus each conjugate of
$\pi_i^a$ generates $E_i$. If the fields differ, the two lists of
conjugates cannot intersect. If they agree, an intersection would
identify the supports of the two ideals up to translation, contrary
to the choice of types. The spectra are disjoint in every degree,
so by faithfulness of the Tate module there is no nonzero homomorphism
over $\overline{k}_v$. Chebotarev and the upper bounds in
Theorem~\ref{thm:density} prove the density assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rational-density}]
For $0<M<N$ write
\[
                    \frac MN=\prod_{f=M+1}^N(1-1/f).
\]
For each $f$ choose a pair with $n_f=\lcm(2,f)$, using disjoint
sets of conductor primes for different pairs. Use $f$ itself for
the chosen divisor of $n_f$ in the component calculation above.
Take $A$ to be the product of the first varieties and $B$ the
product of the second. Their simple factors are all geometrically
nonisogenous, so their endomorphism algebras are commutative
and their geometric Hom space is zero. The dimension is
$\sum_f n_f/2$. Theorems~\ref{thm:uniform} and~\ref{thm:local}
give the two alternatives by the component calculation. The
first holds exactly when every coordinate is nonzero, outside
the exceptional set, giving the displayed product by Chebotarev.
For the endpoints take elliptic curves with distinct CM fields
over a field defining both CM actions, or take the same elliptic
curve twice.
\end{proof}

\begin{remark}
For these examples, at places of absolute degree one the isogeny
test alone requires only finitely many exclusions. Indeed,
when $u_i=0$ the place splits completely in the fields obtained
by adjoining the two CM fields of this pair to $K$, over which
the respective endomorphisms are defined. Apply the split case
of the preceding calculation to each such pair. After cancelling
the pairs with $u_i\ne0$, no two roots on opposite sides have
equal positive powers. Within a pair this follows from primitivity
and the ideal supports, and across pairs from the distinct CM
fields generated by the powers. Thus geometric isogeny of the
reductions already implies isogeny over $k_v$ at these places.
\end{remark}

\section{Classifying the highest densities}\label{sec:range}

We refine the gap by determining the whole interval above
$1-1/h$ for a fixed residual dimension $h$. Let $N=2h$. The density here allows the extension degree to vary.

\begin{theorem}\label{thm:range}
For residual dimension $h$ the values of $\delta$ strictly above
$1-2/N$ are exactly
\begin{equation}\label{eq:range}
                1-\frac{2-1/d}{N},
\end{equation}
where $d$ is one of the following divisors of $N$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $1$,
\item an odd prime power,
\item a power of two if $N$ itself is a power of two.
\end{enumerate}
Throughout this interval the two residual varieties are geometrically
simple, with Galois CM fields of degree $N$ as endomorphism algebras.
The examples can be taken in dimension $h$.
\end{theorem}

Theorem~\ref{thm:range} also gives the equality cases for the
second largest density in Corollary~\ref{cor:second} when $g\ge3$.
One must have $h=g-1$ and attain the maximum for that residual
dimension. Indeed $h=g$ would require $d=(g-1)/(g-2)$, which
is nonintegral for $g>3$ and is the excluded value $2$ for $g=3$.

\begin{corollary}\label{cor:mindim}
For every integer $f\ge2$, the least dimension of a geometrically
nonisogenous pair of equal dimension with $\delta=1-1/f$ is
$f/\gcd(2,f)$. The minimum can be attained with two geometrically
simple varieties having this same density of isogeny already over
the residue field.
\end{corollary}

\begin{proof}
Take one factor in Theorem~\ref{thm:rational-density}, with
$M=f-1$ and $N=f$ in that theorem. Theorem~\ref{thm:density} gives
the lower bound $g\ge f/2$. If $f$ is odd and $g<f$, then
$h\le g<f$, so $\delta>1-1/h$. By Theorem~\ref{thm:range} we would
have $f=2d(f-h)$, impossible for odd $f$.
\end{proof}

\subsection{The action on the residual types}
Suppose $1-\delta<2/N$. The dimension sums in the proof of
Theorem~\ref{thm:gap} show that on each side every surplus orbit
has more than $N/2$ elements. Each side therefore has exactly one
orbit of size $N$, with discrepancy one and one-dimensional types.
In particular each residual variety is a product, up to isogeny,
of distinct simple varieties of CM type.

We explain why each side has only one simple factor. For a simple
factor $X$ with CM field $E$, the stabilizer of its geometric isogeny
class in $\Gamma_K$ acts transitively on the embeddings of $E$.
Indeed they are the primitive central idempotents in the corresponding
block of the geometric commuting algebra after scalar extension,
and the action on all the residual primitive central idempotents is
transitive. These are the idempotents of the original geometric
commuting algebra belonging to the simple factors with positive
surplus on this side. The multiplicities may have decreased, but
their embedding labels and the permutation action are unchanged.
This uses only the geometric isogeny classes, so no model of a
residual variety over $K$ is needed. For a marking $\iota:E\to\End^0_{\Kbar}(X)$ and a stabilizing
$\tau$, choose an isogeny $u:{}^\tau X\to X$. The action
$\alpha_\tau=\iota^{-1}\circ\Ad(u)\circ{}^\tau\!\iota$
is well defined independently of $u$, since $E$ is commutative.
It permutes embedding labels by right composition with its inverse. Hence
$\Aut(E)$ acts transitively on the embeddings, making $E/\Q$
Galois, and the stabilizer acts through its full automorphism group.

Fix a CM type $\Phi$ for $X$ and identify the embeddings with
$\Gal(E/\Q)$. Comparing the actions on the tangent spaces through $u$ gives
$(\tau|_E)\Phi=\Phi\alpha_\tau$. In particular the transported
type is a left translate, and the change of marking gives a right
translate \cite[Proposition~3.13]{MilneCM}. Thus each right
translate is a left translate by the preceding surjectivity.
For a primitive type the right stabilizer is trivial, since otherwise
the type is induced from the fixed field of a nontrivial subgroup.
There are $[E:\Q]$ right translates and at most that many left
translates, so the two sets agree. The classification of CM types
\cite[\S3]{MilneCM} shows that every conjugate of $X$ is geometrically
isogenous to $X$. Transitivity on the simple factors now proves
the assertion.

Write $R_+,R_-$ for the two permutation groups on the residual
weights. These are regular of order $N$, by the description using
the embeddings of a Galois field. Write $G\subset R_+\times R_-$
for the joint image. If $|G|=Nd$, the two projection kernels have
order $d$ and meet trivially. In particular $d\mid N$. The success
test depends only on $G$ by the orbit averages in the proof of
Theorem~\ref{thm:gap}. The union of the kernels consists of
$2d-1$ failures. As there are strictly fewer than $2d$ failures,
this is the whole failure set and \eqref{eq:range} follows.

\subsection{Why the parameter is a prime power}

Suppose $d>1$. Let $M\triangleleft R_+$ be the image of the kernel
of the second projection. On the rational span $W$ of the positive
residual weights, let $P_x$ and $P_M$ denote averaging over
$\langle x\rangle$ and $M$. This is a faithful action of $R_+$,
since it is faithful on the weights. For any $x\ne1$ in $R_+$
we may pair $x$ in $G$ with some $y\ne1$ in $R_-$, as the fibre has
$d$ elements. This pair succeeds. Thus every average $P_x\lambda$
of a positive residual weight equals an average of negative residual
weights. The latter are individually fixed by the second kernel.
It follows that $P_x W\subset W^M$. For $1\ne x\in M$, this implies
$P_x=P_M$, since $P_M P_x=P_M$ and $P_M$ fixes the image of $P_x$.

If two different primes divide $d$, choose elements of those orders
in $M$. In the coordinates of Lemma~\ref{lem:cube} the entries of
$P_M\lambda$ have denominators dividing each of the two primes, so
are integers in $[0,1]$. This forces the orbit of $\lambda$ under
$M$ to be a singleton, contradicting regularity.

For all $d>1$ the nonzero space $\ker P_M$ is $R_+$-stable and
no nonidentity element fixes a nonzero vector there, since the
image of $P_x$ is in $W^M$ for $x\ne1$. Thus the representation
on this space is faithful. Each abelian subgroup is cyclic, since
any one of its characters occurring over $\C$ must be faithful.
Every involution acts by $-1$, so there is only one involution,
complex conjugation in the CM field. The same restrictions hold
on $R_-$.

If $d$ is even, this involution belongs to $M$. It takes each weight $\lambda$
to $\nu-\lambda$ by the Rosati involution. Hence $P_M\lambda=\nu/2$,
and $P_x\lambda=P_M P_x\lambda=\nu/2$ for every $x\ne1$.
At least one coordinate of $\nu/2$ is a half-integer, since dual
weights are distinct vertices of the cube. This excludes elements
of odd prime order. Thus $N$ is a power of two.

\subsection{Realization for powers of two}

Theorem~\ref{thm:sharpness} gives $d=1$. Suppose $N$ is a power
of two. Choose two distinct large primes $q_i\equiv 1+N\bmod 2N$
and the degree $N$ cyclic subfields $E_i\subset\Q(\zeta_{q_i})$.
Every type is primitive, and the fields are disjoint.
Apply Lemma~\ref{lem:independent} with one type in each of two
families. The joint action on the two endomorphism fields is the
full product $C_N^2$. Passing to an intermediate extension
we can restrict this image to the subgroup of $(\Z/N\Z)^2$ given by
$x\equiv y\bmod N/d$. This has order $Nd$. Every nontrivial
projection has a power acting as complex conjugation. Hence all
weights on that side average to $\nu/2$. The two sides match
precisely off the two kernels, as required.

\subsection{Realization for odd prime powers}

Let $d=p^a>1$ with $p$ odd, $p^b\Vert N$ and $m=N/p^b$.
Choose distinct primes $q,r>N+1$ with $q\equiv1+N\bmod 2N$
and $r\equiv1\bmod 2d$. Let $\chi$ be a surjective character
modulo $q$ with values in $C_N=\Z/N\Z$, and $\psi$ a character
modulo $r$ with image the subgroup of order $d$ in $C_N$.
Take the fields $E_1,E_2$ of $\chi,\chi+\psi$, respectively.
They are cyclic CM fields with joint image
\[
          G=\{(x,y)\in C_N^2:\ x\equiv y\bmod N/d\}
\]
and common subfield $E_0$ of degree $N/d$. We choose the same
CM type in the coordinates $C_N=C_m\times C_{p^b}$ on both sides.

On $C_m$ write $e(z)$ for the coefficients of
$\prod_{l\mid m,\ l\ {\rm prime}}([0]-[m/l])$.
As in Section~\ref{sec:sharpness}, these take the values $0,\pm1$,
are negated by complex conjugation, and sum to zero on every coset
of a nontrivial subgroup. Let $u$ vanish on the support of $e$
and take opposite signs on the remaining conjugate pairs.
On $C_{p^b}$ let $t(j)$ equal $1$ if the representative of $j$
in $[0,p^b)$ is less than $p^{b-1}$ and $-1$ otherwise.
Every coset of the subgroup of order $p$ has mean
$\bar t=2/p-1$. Use the sign function
\[
                       u(z)+e(z)t(j).
\]
It is a CM type, since $m$ is even and complex conjugation adds
$m/2$ on the first coordinate only. It has no nontrivial stabilizer.
A shift of order $p$ does not preserve $t$, and for a prime $l\mid m$
the shift $m/l$ changes $e(0)=1$ to $-1$ at a point where $u=0$.

The summand $e(z)(t(j)-\bar t)$ has mean zero on every coset of
every nontrivial subgroup of $C_N$. Indeed such a subgroup contains
one of prime order. The remaining function $u(z)+\bar t e(z)$
depends only on $C_m$. The two projections of any element of $G$
have the same image in $C_m$. Therefore, when both projections
are nontrivial, their averages on the two types agree, and the same
holds after translating the pair by any element of $G$.

The descent lemma below realizes these types over a common number
field that retains the full image $G$. To check the weight criterion,
the connected torus has cocharacter space spanned by the simultaneous
Galois translates of the joint Hodge cocharacter, by the CM theorem
\cite[\S\S4--5]{YuCM}. Its coordinates are the indicator functions
of the two types. Averaged weights with the same index on the two
sides agree on every one of these translates by the preceding
calculation, hence agree as elements of the rational character space.
Nontriviality of both projections therefore suffices for success.
The two fields are distinct, so the two primitive types are geometrically
nonisogenous and the kernel obstruction is necessary. This gives
\eqref{eq:range}.

\begin{lemma}\label{lem:joint-descent}
The two primitive types just specified have models $X_i$ over a
common number field $K$ with $K\cap E_1E_2=\Q$. The action on their
geometric endomorphism rings $\OO_{E_i}$ is given by restriction
to $E_i$.
\end{lemma}

\begin{proof}
Write $E=E_1E_2$. We first find a pair of marked isomorphism classes
whose joint stabilizer surjects onto $G=\Gal(E/\Q)$. Use the
adjusted action of Section~\ref{sec:sharpness}, precomposing
the transported marking by the inverse restriction to the CM field.
On each class group torsor with origin the lattice $\OO_{E_i}$ this
is an affine action with linear part the usual Galois action.

Its translation part takes values in
$A_i=\ker(1+c:\Cl(E_i)\to\Cl(E_i))$, where $c$ denotes complex
conjugation and we write the class groups additively.
To see this, choose a polarization compatible with the CM action
on the origin. By \cite[Proposition~3.17]{MilneCM}, for a lattice $\mathfrak a$ the alternating form
$\Tr_{E_i/\Q}(z x\bar y)$ gives a polarization whose kernel has
annihilator ideal
$(z)\mathfrak D_{E_i}\mathfrak a\bar{\mathfrak a}$
in $\OO_{E_i}$. This follows by computing the dual lattice with
the inverse different. Applying the formula to the transported
polarization shows that the class of $\mathfrak a\bar{\mathfrak a}$
is trivial, since the annihilator at the origin has the invariant
class of the different.

The translations by $\Gamma_E$ form a subgroup $R\subset A_1\oplus A_2$.
It is $G$-stable by conjugation. Modulo $R$ the affine action thus
gives a cocycle on $G$ with values in $A=(A_1\oplus A_2)/R$.
This cocycle is a coboundary. On the odd part of $A$, $1-c$ is
invertible. On the $2$-part, $1-s$ is invertible for $s=(1,1)$.
Indeed the ideal argument of Section~\ref{sec:sharpness} again
reduces $s$-invariant ideal classes to products of primes above
ramified rational primes. For $E_1$ they are principal. In $E_2$
the prime above $q$ has $d$th power extended from the unique prime
of $E_0$ above $q$, which is principal. The product of the primes
above $r$ has $d$th power $(r)$ by the inertia order. Thus the
fixed classes have odd order. Invertibility on the $2$-part passes
to stable subgroups and quotients by finiteness. For either central
element $z=c,s$ and cocycle $b$ the identity
$(1-z)b(x)=(1-x)b(z)$ proves the coboundary assertion on the
indicated part. Lifting the resulting fixed point modulo $R$ to the
two torsors, we can correct every lift of every element of $G$
by a translation in $R$. This proves surjectivity of the stabilizer.

Choose a finite Galois field of definition $L/\Q$ containing $E$
and defining the two marked objects and isomorphisms for the
stabilizer. Only finitely many isomorphisms need be chosen, by first
defining the objects and then taking representatives of the finite
group acting on their coefficients. In the resulting stabilizer in
$\Gal(L/\Q)$ choose a subgroup $D$ minimal for surjectivity to $G$.
The kernel lies in every maximal subgroup of $D$, by minimality.
Thus every maximal subgroup is normal, since $G$ is abelian.
The finite group $D$ is nilpotent. Its Sylow $2$-subgroup is cyclic,
since the Sylow $2$-subgroup of $G$ is cyclic and the kernel lies in
the Frattini subgroup. Equivalently, in the direct product of the
Sylow subgroups, the $2$-part of any lift $\tau$ of $s$ must generate
the Sylow $2$-subgroup, by minimality.

We check the obstruction to making the isomorphisms into descent
data. For either object $X$ write $F=E_i$. Choose isomorphisms
$h_x:{}^x X\to X$ for $x\in D$ respecting the adjusted markings.
Their composition factors
\[
                 b(x,y)=h_x\,{}^x h_y\,h_{xy}^{-1}
                    \in\OO_F^\times
\]
form a $2$-cocycle for the usual action on $F$. Its class is killed by two. Indeed, choose a polarization $\lambda$
over $L$, which exists by projectivity, and define $a_x\in F^\times$
by
\[
             (h_x^\vee)^{-1}\,{}^x\lambda\,h_x^{-1}=\lambda a_x .
\]
Transporting first by $h_y$ and then by $h_x$ gives
$a_x x(a_y)=a_{xy}/(b(x,y)\overline{b(x,y)})$.
Thus $b\bar b$ is a coboundary with values in $F^\times$.
Here the Rosati involution is complex conjugation. The map
\[
         H^2(D,\OO_F^\times)\longrightarrow H^2(D,F^\times)
\]
is injective. In fact $H^1(D,\operatorname{Prin}(F))=0$ for the
group of principal fractional ideals. A cocycle is trivial on the
kernel acting trivially, since this group of ideals is torsion-free.
For the cyclic quotient a principal ideal of norm one has a generator
of norm one, by positivity of the CM norm, so Hilbert's Theorem~90
applies. This proves injectivity by the long exact sequence.
A lift of the simultaneous complex conjugation in the Sylow
$2$-subgroup is central in $D$. Its action on the coefficients
induces the identity on cohomology, because the combined action by
conjugation on the group and by the element on the coefficients
is inner \cite[II, Example~1.27(d)]{MilneCFT}. Hence $[\bar b]=[b]$ and $2[b]=0$.

Let the Sylow $2$-subgroup of $D$ have order $2^k$.
Take a cyclic extension of $\Q$ of degree $2^{k+1}$ disjoint
from $L$, for instance inside a fresh prime conductor cyclotomic
field. In the product Galois group above $D$ take the fibre product
$D'$ of $D$ and this cyclic group over the Sylow $2$-quotient of $D$.
Thus $D'$ is the product of the odd part of $D$ with $C_{2^{k+1}}$.
Choose a lift $\tau'$ of $\tau$ in $D'$. Its order is twice that
of $\tau$, and its cyclic subgroup has odd index.
The product of the isomorphism $h_\tau$ around the old cycle is
a unit fixed by a generator of $\Gal(F/\Q)$, hence is $\pm1$.
The doubled product is $1$. The inflated obstruction thus restricts
to zero on $\langle\tau'\rangle$. Restriction followed by
corestriction multiplies by the odd index
\cite[II, Proposition~1.30]{MilneCFT}, so the obstruction,
killed by two, vanishes on $D'$ for each object. Changing the
isomorphisms by units gives descent data. Descend to the fixed
field $K$ of $D'$ in the compositum. Since $D'$ still surjects
onto $G$, this field has the claimed intersection with $E$.
The adjusted markings give the asserted action.
\end{proof}

\section{Realizing the trace and point count tables}\label{sec:realization}

A component and its powers impose constraints on one another.
We give the exact constraints, allowing the dimension to vary.
In particular the traces in a given row can follow an arbitrary
pattern. The point counts in that row then follow a divisibility
rule.

\subsection{The compatibility condition}

Fix an element $\sigma$ of order $f$ in the component group. Use the
finite set of indices
\[
          \mathcal I_f=\{(b,d): b\mid f,\ d\mid(f/b)^2\}.
\]
Row $b$ refers to $\sigma^b$ and to all generators of
$\langle\sigma^b\rangle$. Column $d$ in that row refers to all
degrees $a$ with $\gcd(a,(f/b)^2)=d$. Let $\mathcal F$ consist of
the indices where equality of the two power traces fails as a
component identity. By Theorem~\ref{thm:uniform}, these are exactly
the failures at the retained places. Let $\mathcal D_b$ be the
successful columns for point counts in row $b$.

\begin{theorem}\label{thm:realization}
The possible sets $\mathcal F\subseteq\mathcal I_f$ are precisely
the sets satisfying
\begin{equation}\label{eq:closure}
 (b,d)\in\mathcal F,\quad c\mid\gcd(d,f/b)
 \quad\Longrightarrow\quad
 \left(bc,\gcd\left(d/c,(f/(bc))^2\right)\right)\in\mathcal F .
\end{equation}
The point count and isogeny tables are then given by
\begin{equation}\label{eq:trace-count}
 d\in\mathcal D_b
 \quad\Longleftrightarrow\quad
 (b,d')\notin\mathcal F\ \text{ for every }\ d\mid d'\mid(f/b)^2 .
\end{equation}
Every such joint table occurs for two abelian varieties over $\Q$
of the same positive dimension, of CM type over $\Qbar$, on a cyclic
subgroup of order $f$. After a finite base extension the component group
can be taken to be that cyclic group.
\end{theorem}

Indeed, an identity at the index on the right of \eqref{eq:closure}
can be evaluated at $x^c$ for $x$ in the component of $\sigma^b$.
It gives the identity on the left, proving necessity. Two such
implications with divisors $c_1,c_2$ compose to the implication
for $c_1c_2$, since $(f/(bc_1c_2))^2$ divides $(f/(bc_1))^2/c_2$.
At any place,
equality of the two Frobenius polynomials at degree $a$ is equivalent
by Newton's identities to equality of the traces at every degree $ja$
with $j\ge1$. The gcd classes of these multiples give precisely the
columns in \eqref{eq:trace-count}. Apply Theorem~\ref{thm:local}.

In particular, on one component the trace table is arbitrary. One may
prescribe row $1$ freely and declare every entry in all other rows a
failure. Thus every set of divisors of $f^2$ closed under taking
multiples among these divisors is a point count table. Taking just
$\{f^2\}$ gives least period $f^2$. More generally the possible
point count tables on the cyclic subgroup are exactly those for
which each row is closed under multiples and the failures satisfy
\eqref{eq:closure}. For sufficiency take the trace table to be the
point count table itself.

For example, for $f=2$ there are four indices. Failure at either
$(1,2)$ or $(1,4)$ forces failure at $(2,1)$, and there are no other
conditions on traces. Thus if one trace fails at degree two on the
nonidentity component, the two varieties cannot be geometrically
isogenous. Conversely they can be geometrically nonisogenous and have
equal traces in every degree on that component.

\subsection{A family of CM varieties}

We prove sufficiency by constructing, for any $(b,d)$, a formal
difference whose trace fails precisely at the indices forced by
$(b,d)$. Products of varieties are written additively, and we
subtract their traces with the indicated integer multiplicities.
Tensoring by a permutation representation means taking the product
of the Weil restrictions for its orbits, after base change to the
corresponding fields. We separate the positive and negative terms
at the end. We can suppose $f>1$. For $f=1$ take two copies of one
CM elliptic curve for equality, and elliptic curves with different
CM fields for failure, using Faltings' theorem on the identity
component.

Put $F=\Q(\zeta_{7f^2})$, $\Delta=\Gal(F/\Q)$, and let $c_0$
denote complex conjugation. Choose two CM types $\Psi_+,\Psi_-$
on $F$ containing $1$. Outside $\{1,c_0\}$ they agree on one
conjugate pair and differ on another. There are at least three
conjugate pairs. Take a prime $q\equiv1\bmod 14f^2$, and choose
a lift $\gamma$ of a generator of tame inertia at $q$.
Work on $3$-adic Tate modules. The degree $f$ quotient of
$\Gal(\Q(\zeta_q)/\Q)$ gives a character
$X:\Gamma_\Q\to C_f=\Z/f\Z$ with $X(\gamma)=1$.
Write $P_j$ for the subfield of degree $j$ for $j\mid f$.
All of these fields are totally real.

The construction below uses cyclic characters
$\phi:\Gamma_\Q\to C_n$ with $1<n\mid f$ of the form $X\bmod n$
plus an even character supported on fresh prime conductors away
from $7qf$. Thus the field $L_\phi$ of $\phi$ is totally real,
disjoint from $F$, and $\phi(\gamma)=1$. The extra characters
will be chosen explicitly below. We also use a scalar $\omega\in\mu_n$
and one of the two types $\Psi=\Psi_\pm$.
On $E_\phi=FL_\phi$ take the type
\begin{equation}\label{eq:flip}
  \Phi=(\Psi\times C_n)\setminus\{(1,0)\}\ \cup\ \{(c_0,0)\},
\end{equation}
using the indicated coordinates on the embeddings.

Since \(q\) splits in \(F\), we may normalize the Kummer character
\[
 \chi\colon \Gal(\Qbar/F)\longrightarrow \Z/f^2\Z
 \quad\text{of } F(q^{1/f^2})/F
 \qquad\text{by}\qquad \chi(\gamma)=1 .
\]
This extension is totally ramified at each prime over \(q\).
If \(\kappa\) denotes the cyclotomic character modulo \(f^2\), then
\begin{equation}\label{eq:real-kummer}
 \chi(\tau^{-1}\gamma\tau)=\kappa(\tau)^{-1}
 \qquad(\tau\in\Gal(\Qbar/\Q)).
\end{equation}
Indeed, conjugation acts on the Kummer group by its action on the
roots of unity.

Index these data by $i$, writing $n_i,\phi_i,\omega_i,\Psi_i$,
$E_i$ and $\Phi_i$ for their entries.
By Lemma~\ref{lem:cm-good} we may take an abelian variety $X_i$
of type $(E_i,\Phi_i)$ with the full $\OO_{E_i}$-action over a
finite Galois extension $M_i/\Q$ containing $E_i$, unramified
over $E_i$ above $q$, with good reduction there.

Let \(C_i\) be the cyclic shift on \(X_i^{n_i}\) with last vector
sent to \(\omega_i\) times the first. Thus \(C_i^{n_i}=\omega_i I\)
and \(C_i^{f^2}=1\). Twist \(X_i^{n_i}\) over \(M_i\) by
\(h\mapsto C_i^{\chi(h)}\), taking the convention in which this
matrix multiplies the Tate action. Write \(U_i\) for the Weil
restriction of this twist from \(M_i\) to \(\Q\).

On the geometric factor indexed by \(\tau|_{M_i}\), mark the
\(E_i\)-action by sending \(x\) to the transport by \(\tau\) of
the original action of \((\tau|_{E_i})^{-1}x\).
All copies then have the same type \(\Phi_i\), since \(E_i/\Q\)
is abelian. The element \(\gamma\) cycles the factors in orbits of length \(n_i\),
since \(\gamma\) has order \(n_i\) on \(E_i\) and $M_i/E_i$
is unramified above $q$.
The operator \(\gamma\) shifts the \(j\)-indices by one, up to
the choice of sign for indexing weights. Its \(n_i\)-th power acts
trivially before twisting. After twisting it acts on each copy
by the same marked scalar
\begin{equation}\label{eq:real-inertia}
 \tau\bigl(\omega_i^{\kappa(\tau)^{-1}}\bigr)=\omega_i ,
\end{equation}
since \(\chi(\tau^{-1}\gamma^{n_i}\tau)=n_i\kappa(\tau)^{-1}\)
by \eqref{eq:real-kummer}.
This is why we used a Kummer character in passing to \(\Q\).

Include a fixed elliptic curve \(E_0/\Q\) with CM by \(\Q(i)\)
and good reduction at \(q\). Let \(T\) be the identity component
of the algebraic monodromy group of the product of \(E_0\) and all
the \(U_i\). Tensoring factors by nonzero permutation representations
of \(\Gal(P_f/\Q)\) only repeats copies geometrically and leaves
the connected group acting diagonally on the copies.
Indeed, over a finite extension the restrictions and twists split,
and passing to this extension leaves the connected monodromy
group unchanged.
By the Mumford--Tate theorem for CM abelian varieties
\cite[\S\S4--5]{YuCM}, \(T\) over an algebraic closure is the
torus generated by the Galois translates of the joint Hodge
cocharacter. In the marked coordinates that cocharacter is the
tuple of the indicator functions of the CM types, repeated on
every copy. Write \(t_{i,\delta,j}\) for the coordinates of
\(t\in T\).

We record how to read the characters on the smaller orbits within
a row. Put $g=\rho_3(\gamma)$ for the joint representation. For
$u\mid f$ and one block of degree $n=n_i$, put
\[
             R=\gcd(n,u),\qquad m=n/R,\qquad
 W_{i,\delta,z}(t)=\prod_{\substack{x\in C_n\\x\equiv z\bmod R}}
                                  t_{i,\delta,x}\quad(z\in C_R).
\]
By \eqref{eq:real-inertia}, $g^n$ on this block is the marked
scalar $\omega_i$. The action of $g^u t$ cycles the $m$ spaces in
each orbit. Thus its $a$th power has trace zero if $m\nmid a$.
For $m\mid a$ the trace is
\begin{equation}\label{eq:real-trace}
       D_i m\sum_{\delta\in\Delta,\ z\in C_R}
           \delta(\omega_i)^{ua/n} W_{i,\delta,z}(t)^{a/m},
\end{equation}
where $D_i$ is the dimension of each coordinate space, accounting
for all copies. Indeed the $m$th power has the scalar
$\delta(\omega_i)^{u/R}W_{i,\delta,z}(t)$ on each such space.
Taking suitable positive powers of the varieties allows us to
equalize the $D_i$ within each family with the same $n$.

\begin{lemma}\label{lem:real-weights}
Within a family with the same $n>1$, two characters $W_{i,\delta,z}$
are equal exactly when their $\Psi_i,\delta,z$ agree and their
characters $\phi_i$ agree modulo $R$.
\end{lemma}

\begin{proof}
Pair $W_{i,\delta,z}$ with a translate of the joint Hodge cocharacter.
Write $\eta\in\Delta$ for the translation on $F$ and $\xi$ for
the independent variables on the real cyclotomic fields. Since
the conductors are coprime to $7f$, these variables can be varied
independently of $\eta$. By \eqref{eq:flip} the pairing is
\begin{equation}\label{eq:real-pairing}
 m\,\one_{\delta\eta^{-1}\in\Psi_i}
  +(\one_{\delta\eta^{-1}=c_0}-\one_{\delta\eta^{-1}=1})
       \one_{\phi_i(\xi)\equiv z\bmod R}.
\end{equation}
The pairings determine the character by the CM theorem. When
$R>1$, dependence on the common variable $X$ singles out the pair
$\{\delta,c_0\delta\}$. For $R=1$ the same pair consists of the
two positions with value strictly between $0$ and $n$.
The choice of $\Psi_\pm$ prevents exchanging these positions.
Indeed on an outside pair the two initial types agree, so reversing that
pair changes the value. The other outside pair distinguishes the
two types. Finally for $R>1$ the last indicator in
\eqref{eq:real-pairing} must agree. Its value as a function of
$X\bmod R$ with all other coordinates zero determines $z$, and
then the other coordinates determine $\phi_i\bmod R$. This proves
both directions.
\end{proof}

\subsection{A difference for one index}

Fix $(b,d)\in\mathcal I_f$. We give the data for a single family
as above. For each $p\mid f$ temporarily write
\[
 e=v_p(f),\qquad r=v_p(b),\qquad h=e-r,\qquad s=v_p(d).
\]
Thus $0\le s\le 2h$. Define
\[
             l_p=\begin{cases}r &s<h,\\ e&s\ge h,\end{cases}
                 \qquad n=\prod_{p\mid f}p^{l_p}.
\]
The following two choices have distinct purposes. Below $h$ a
permutation representation detects a valuation directly. At and
above $h$ we need phases as well, and the underlying CM fields
will keep track of which phases can cancel.

\begin{enumerate}[label=\textup{(\roman*)}]
\item For $s<h$ include a tensor factor
\begin{equation}\label{eq:real-low}
            p\,\operatorname{reg}_{p^{r+s}}
                   -\operatorname{reg}_{p^{r+s+1}},
\end{equation}
where $\operatorname{reg}_j$ is the regular permutation representation
of $\Gal(P_j/\Q)$. Its trace at $\gamma^{ua}$ is
$p^{r+s+1}\one_{v_p(ua)=r+s}$.
\item For $s\ge h$ use a variable $j_p\in C_{p^h}$ and put
$\zeta_{p^h}=\exp(2\pi i/p^h)$, identifying the roots of unity
in a fixed algebraic closure. With $k=s-h$, define integers
$w_p(j_p)$ by the following formal sum of roots of unity.
\begin{equation}\label{eq:real-high}
 \sum_{j\in C_{p^h}}w_p(j)[\zeta_{p^h}^j]
   =\begin{cases}
    p\displaystyle\sum_{\zeta\in\mu_{p^k}}[\zeta]
        -\displaystyle\sum_{\zeta\in\mu_{p^{k+1}}}[\zeta],& k<h,\\[4pt]
    \displaystyle\sum_{\zeta\in\mu_{p^h}}[\zeta],& k=h .
   \end{cases}
\end{equation}
In particular, for $h=0$ there is just the term $[1]$.
\end{enumerate}

For each $p$ with $r>0$ also introduce a bit
$\epsilon_p\in\{0,1\}$. Choose independent even characters
$Y_p,Z_p$ onto $C_{p^e}$, using a different prime conductor
congruent to $1\bmod 2p^e$ for each variable that occurs, away
from $7qf$. Use fresh conductors for each family. For each choice
of $j=(j_p)$ and $\epsilon=(\epsilon_p)$ take the character
$\phi=\phi_{j,\epsilon}$ given by
\begin{equation}\label{eq:real-fields}
   \phi\bmod p^{l_p}
       = X+p^r j_p Y_p+\epsilon_p p^{r-1} Z_p\bmod p^{l_p}.
\end{equation}
Omit the middle term if $s<h$ and the last if $r=0$.
Use the marked scalar
$\omega_j=\prod_{p:\,s\ge h}\zeta_{p^h}^{j_p}$,
where the comparison $s\ge h$ is made at each prime.

For $n>1$ take the difference of the two blocks with $\Psi_+$ and
$\Psi_-$, using these same $\phi,\omega_j$ in each. Normalize all
multiplicities $D_i$ in the family as in \eqref{eq:real-trace}.
Sum over $j,\epsilon$ with coefficients
\[
                  (-1)^{\sum_p\epsilon_p}\prod_{p:\,s\ge h}w_p(j_p)
\]
and tensor by all the factors \eqref{eq:real-low}.
This is a difference of equal dimensions since the two initial types
have the same size. If $n=1$, every prime has $r=0$ and $s<h$.
Simply tensor $E_0$ by all the factors \eqref{eq:real-low}.
The resulting formal difference again has dimension zero.

\subsection{The order of the component}

It is essential here that the simultaneous twists still give an
element of order $f$ modulo the connected group. Include
$\Res_{P_f/\Q}(E_0\otimes P_f)$ as a common summand. It ensures
that the order is a multiple of $f$, since $g$ cycles $f$ copies
which the connected group preserves individually. We prove $g^f\in T$,
working with any finite collection of the families above.

On the permutation factors and $E_0$ the $f$th power acts trivially.
On a block of degree $n$ the required coordinates are
$\delta(\omega_j)^{f/n}$, by \eqref{eq:real-inertia}. We produce
them using the cocharacters generating $T$. Fix one family and one
$p$ with $s\ge h>0$. In $C_n$ write $a_j$ for the element with
$p$-coordinate $p^r j_p$ and all other prime coordinates zero.
Translate the joint Hodge cocharacter by $Y_p=1$ alone and subtract
the original cocharacter. By \eqref{eq:flip} and
\eqref{eq:real-fields} the result is zero outside this family and on
each of its blocks equals
\[
                 (e_1-e_{c_0})\otimes(e_0-e_{a_j}),
\]
using coordinate vectors on $\Delta$ and $C_n$. Translate further by
$X=x$ as $x$ runs through $C_n$, meaning any lift to $C_f$.
Evaluate the resulting cocharacter at $\zeta_{p^e}^{x_p}$, where
$x_p=x\bmod p^e$, and multiply these elements of $T$. On the row
$\delta=1$ at coordinate $y$ the product is
\[
                \zeta_{p^e}^{y_p-(y-a_j)_p}
                   =\zeta_{p^h}^{j_p}.
\]
The row $c_0$ has its inverse. Translate the construction to each
pair $\delta,c_0\delta$ and raise it to the power
$\kappa(\delta)f/n$, using one representative of each pair.
Multiplying over primes and families gives exactly $g^f$.
Thus the class $\sigma$ of $g$ has order $f$. In particular this
argument uses the joint torus even when various blocks have
isomorphic geometric constituents.

\subsection{The trace on every row}

For the difference just constructed, we show that the trace on
$(g^u t)^a$, as a function of $t\in T$, is nonzero precisely on
the indices in \eqref{eq:closure} forced by $(b,d)$, including
$(b,d)$ itself. Fix $u\mid f$. At a prime $p\mid f$ put
$t_p=v_p(u)$ and $A=v_p(a)$, retaining $e,r,h,s$ from the
construction. The required condition at this prime is
\begin{equation}\label{eq:real-local}
 0\le w:=t_p-r\le\min(h,s),\qquad
 \min(A,2(h-w))=\min(s-w,2(h-w)).
\end{equation}
Indeed $w$ is the valuation of $c=u/b$ in \eqref{eq:closure}.

For $n=1$ this follows directly from \eqref{eq:real-low}, since
the trace on $E_0$ is nonzero at $t=1$. Suppose $n>1$. If $m\nmid a$
the trace is zero by \eqref{eq:real-trace}. Otherwise we group equal
characters $W_{i,\delta,z}$ there. Raising them to $a/m$ preserves
distinctness. When $t_p<r$ the bit $\epsilon_p$ is invisible modulo
$R=\gcd(n,u)$ in \eqref{eq:real-fields}. The two signs cancel by
Lemma~\ref{lem:real-weights}. We may therefore assume $t_p\ge r$
at every prime. Now the bits are distinguished, since the $Z_p$
are independent. The two types, the $\delta$ and the orbit positions
are distinguished as well.

For $s<h$ there is no $p$-part in $m$. The condition from
\eqref{eq:real-low} is $w+A=s$, exactly \eqref{eq:real-local}.
For $s\ge h$ we have $v_p(m)=h-w$. Equation~\eqref{eq:real-local}
requires $A\ge h-w$, so the preliminary condition $m\mid a$
discarded no required degree. In this case two indices $j_p$
are grouped together precisely when they agree modulo $p^w$,
by \eqref{eq:real-fields}. Put $B=ua/n$ and $k=s-h$, so $v_p(B)=w+A-h$.
The action of $\delta$ multiplies $B$ by a $p$-adic unit, which
does not affect vanishing. The sum to evaluate in each group is
\[
                \sum_{j\equiv j_0\bmod p^w}
                            w_p(j)\zeta_{p^h}^{j B}.
\]
If $w<h-k$, all nonzero coefficients lie in the zero class.
By \eqref{eq:real-high} the full sum is $p^{k+1}$ when
$v_p(B)=k$ and zero otherwise. This requires $A=s-w$.
If $w\ge h-k$, the coefficients are constant within each class,
and nonzero on the zero class. A nonzero sum occurs exactly when
$p^{h-w}\mid B$, by a geometric series. This requires
$A\ge 2(h-w)$. These two cases give precisely
\eqref{eq:real-local}, including $h=0$.

The sums over the groups of indices factor over the primes by
independence of the variables in \eqref{eq:real-fields}.
In each successful local calculation the class $j_0=0$ has
nonzero sum. Choosing these classes simultaneously therefore
gives a nonzero coefficient whenever \eqref{eq:real-local} holds
at all primes. Linear independence of distinct characters proves
the assertion about the trace.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:realization}]
For each index in $\mathcal F$ take the corresponding difference.
Its failure set lies in $\mathcal F$ by \eqref{eq:closure}, and
the union is $\mathcal F$. A projection from the joint connected
monodromy group onto the connected group of any subfamily is
surjective, so a nonzero trace function stays nonzero in the
joint calculation. Choose positive integer multiplicities for the
differences so that none of these failures cancels in the sum.
For each failing index and the representative exponent $d$ in
that index, identical cancellation is a proper linear condition
on the multiplicities. Finitely many such conditions cannot cover
the positive integer lattice. By Theorem~\ref{thm:uniform} the
representatives determine all exponents.

Take the products of the positive and negative terms with the
common summand used above. They have the same positive dimension.
We keep all terms on their respective sides, even if there are
isomorphic factors on both. The component order and the asserted
tables now follow. Passing to the fixed field of
$\langle\sigma\rangle$ in the connectedness field retains precisely
this subgroup as the component group, since the connected group
does not change under finite extension.
\end{proof}

\begin{corollary}\label{cor:partitions}
For a finite list of equal-dimensional varieties, record at
each index the partition of the list by equality of power traces.
Precisely the following rule is required for simultaneous realization
over $\Q$ on a cyclic subgroup of order $f$. For each implication
in \eqref{eq:closure} the partition at the target refines the
partition at the source. The partition by equality of point counts
is the common refinement of the trace partitions at all multiples
in the same row.
\end{corollary}

\begin{proof}
Necessity and the assertion about counts follow pairwise.
For each index $x$ let $P_x-Q_x$ be the difference constructed
above for $x$. Number the parts of its prescribed partition from
$0$ to $C_x$ and let $c_x(i)$ denote the number for variety $i$.
Give that variety the summand
\[
              N_x\bigl(c_x(i)P_x+(C_x-c_x(i))Q_x\bigr)
\]
and use the common summand for the component order. All dimensions
agree. If two indices of the list are in the same part at $y$,
their coefficients agree at every $x$ whose failure forces a
failure at $y$. Thus the traces agree at $y$. For different parts
at $y$, the term for $x=y$ gives a nonzero trace difference.
Choose the positive integers $N_x$ simultaneously outside the
finitely many cancellation subspaces as before.
\end{proof}

\subsection{Consequences for densities}

\begin{corollary}\label{cor:cyclic-density}
For a cyclic component group of order $f$, the possible values
of $\operatorname{dens}\mathcal P(A,B)$ are exactly
\[
       \frac1f\sum_{b\in I}\varphi(f/b),
\]
where $I$ ranges over the sets of divisors of $f$ closed under
taking divisors. For $f=p^e$ these values are $0,1$ and
$1-p^{-j}$ for $1\le j\le e$.
\end{corollary}

\begin{proof}
A nonempty point count row remains nonempty on replacing its
index $b$ by a divisor $b'$ of $b$. Indeed we may raise a point
of the component of $\sigma^{b'}$ to the power $b/b'$ before
testing a successful identity. Conversely, prescribe all entries
in the rows of $I$ to be successes and all others failures.
This satisfies \eqref{eq:closure}. Now apply Chebotarev, counting
the generators in each row.
\end{proof}

\begin{corollary}\label{cor:number-tables}
For a cyclic component group of order $p^e$ the number of possible
point count tables is $\binom{2e+2}{e+1}$. Exactly
$\frac1{e+2}\binom{2e+2}{e+1}$ of them correspond to geometrically
isogenous pairs.
\end{corollary}

\begin{proof}
In row $b=p^j$ write the success condition as $v_p(a)\ge s_j$,
where $0\le s_j\le2(e-j)$ or $s_j=\infty$ for an empty row.
By \eqref{eq:closure} the precise condition on these thresholds
is that $y_j=j+s_j$ be nondecreasing. Indeed from row $j+1$ a
success at exponent $a$ forces success at $pa$ in row $j$,
and iteration gives all the implications. If the last nonempty
row is $r$, the finite sequence satisfies
\[
             j\le y_j\le 2e-r\quad(0\le j\le r).
\]
It describes a lattice path from $(0,0)$ to $(2e-r,r+1)$
with its $(j+1)$st north step at horizontal position $y_j$,
staying below or on the line $y=x+1$. By reflection the number is
\[
 \binom{2e+1}{r+1}-\binom{2e+1}{r-1}
    =\binom{2e+2}{r+1}-\binom{2e+2}{r},
\]
with a negative lower entry giving zero. Sum over $r$ and add
the empty table. Geometric isogeny is exactly success on the
identity component by \eqref{eq:faltings}, so the corresponding
count is the summand for $r=e$.
\end{proof}

\section{Counting the exceptional places}\label{sec:bounds}

Let $E(x)$ count the places of norm at most $x$ at which the table in
Theorem~\ref{thm:uniform} differs from the prediction for the Frobenius
component. Thus a place counts once even if the prediction fails at
several extension degrees. Put
\[
 d=\max_\ell\dim H_\ell,\qquad r=\rk H_\ell,\qquad b=d-r .
\]
We take the maximum over the auxiliary primes of
Section~\ref{sec:monodromy}. Thus $b$ is the maximum number of roots.
For $g_i=\dim A_i$ we have
\[
 b\le 2\sum_i g_i^2,\qquad d\le 1+\sum_i (2g_i^2+g_i).
\]
Indeed the image lies in the product of the symplectic similitude
groups with a common multiplier. A maximal torus of the ambient
group containing $T$ contributes only weight zero to the ambient
Lie algebra, leaving at most $2\sum_i g_i^2$ nonzero weights
counted with multiplicities.

\begin{theorem}\label{thm:bounds}
For fixed data, if $b>0$ then
\[
 E(x)\ll \frac{x\log\log x}{\log x}
               \left(\frac{(\log\log x)^2}{\log x}\right)^{1/b}.
\]
If $b=0$ then $E(x)\ll x\exp(-c\sqrt{\log x})$ for some $c>0$.
Under the Riemann hypothesis for the Dedekind zeta functions of number
fields,
\[
 E(x)\ll x^{\,1-1/(2(d+1))}.
\]
For exceptions on the conjugacy class of $\sigma$ alone one may replace
$d$ in this estimate by
\[
 d_\sigma=\max_\ell\bigl(\dim H_\ell-r+\dim (T^\theta)^\circ\bigr),
\]
where $\theta$ is the action associated to $\sigma$ at $\ell$.
For any prescribed table, the bounds with $b$ and $d$ apply also to the
error in its count relative to its density times $\Li(x)$.
\end{theorem}

The second moment uses only reduction modulo $\ell$. A first moment
counts the failures of the lift from $\ell$ to $\ell^2$. Thus the two
estimates require fields of comparable degrees.

\subsection{Functions on flags}
Fix $\beta\in\Gal(L/K)$ above $\sigma$, work over $K_\beta=L^{\langle\beta\rangle}$, and put
$C=\langle\beta\rangle$. Each unramified place with Frobenius conjugate
to $\beta$ has a place above it in $K_\beta$ of the same norm with
Frobenius $\beta$ in $L/K_\beta$. It suffices to bound exceptions at
these latter places. We use the primes $\ell\in[Y,2Y]$ of
Proposition~\ref{prop:tests}, numbering $J\asymp Y/\log Y$.

For $j=1,2$ and $R_j=\Z/\ell^j\Z$, let $\Pi_j$ be the joint image of
$\Gamma_{K_\beta}$ on $C$ and on the representation over $R_j$.
Its kernel over $C$ is the reduction $\Delta_j$ of $\Delta_\ell$.
Write $\gamma$ for the element with label $\beta$ represented by $g_0$
of Proposition~\ref{prop:tests} at either level. Let
\[
 D_j=\Delta_j\cap T(R_j),\qquad
 V_j=(R_u B_\ell)(R_j),\qquad
 P_j=\langle\gamma,D_j,V_j\rangle .
\]
Here $R_u$ denotes the unipotent radical. The group $P_j$ is the
stabilizer of the chosen Borel in the action of $\Pi_j$ on the flags
of $\mathcal H_\ell$ over $R_j$. Indeed, $\Delta_j$ contains all the
root groups and the kernel of reduction to the residue field, by the
bounded index in Section~\ref{sec:monodromy}. Bruhat decomposition
and smooth lifting of the Borel give transitivity, and the normalizer
of the Borel in $\mathcal H_\ell$ is the Borel itself. In particular,
with $N_\ell=(\dim H_\ell-r)/2$ and $s_\ell=\dim(T^\theta)^\circ$,
\[
 [\Pi_j:P_j]\ll \ell^{jN_\ell},\qquad
 \mathcal A_j=P_j/\bigl(V_j(\theta-1)D_j\bigr),\qquad
 |\mathcal A_j|\ll\ell^{js_\ell}.
\]
The quotient $\mathcal A_j$ is abelian since $\gamma$ acts on $D_j$
through $\theta$ and $\gamma^{|C|}\in D_j$. Its kernel over $C$ is
$D_j/(\theta-1)D_j$, of order $|D_j^\theta|\le |T(R_j)^\theta|$.
The last quantity is $O(\ell^{js_\ell})$ by Smith normal form on the
character lattice and the finite list of actions $\theta$.
We suppress $\ell$ in this notation.

Call an element regular here if its $m$th power modulo $\ell$ is
regular semisimple in the connected group, where $m=\ord(\sigma)^2$.
This definition makes sense on every label in $C$.
On the coset $\gamma D_j V_j$ the tests, including regularity,
are functions of the image in $\mathcal A_j$. First pass to the torus
part $\gamma y$ with $y\in D_j$. Its $m$th power is unchanged
by multiplying $y$ by $(\theta-1)D_j$. If that power is regular modulo
$\ell$, every element of $\gamma y V_j$ is conjugate to $\gamma y$
by $V_j$. In fact the filtration of $V_j$ by root height is preserved
by $\gamma y$. On each successive quotient $1-\Ad((\gamma y)^m)$
is invertible, so $1-\Ad(\gamma y)$ is invertible too. Successive
conjugations remove the unipotent part. Regularity can be checked on the
torus part since the $m$th power lies in the Borel and has that
torus projection.

On the label $\beta$ divide the indicator of passing the first test
by its mean on each coset of the squares of $\ker(\mathcal A_1\to C)$.
These means are bounded below by a positive constant by
Proposition~\ref{prop:tests}. On every other label set the function
equal to $1$. Denote the resulting bounded nonnegative function on
$\mathcal A_1$ by $u_\ell$. On $\mathcal A_2$ let $v_\ell$ indicate
the elements with label $\beta$ passing the first test and failing
the lift. Its mean is
$O(1/\ell)$, since the kernel of reduction in the torus is contained
in $\Delta_2$ and the lift estimate applies over each passing value.

We use ordinary induction of class functions, so a value of an induced
function is the sum over fixed cosets. Put
\[
 M_\ell=\Ind_{P_1}^{\Pi_1}1,\qquad
 I_\ell=\Ind_{P_1}^{\Pi_1}u_\ell,\qquad
 B_\ell^*=\Ind_{P_2}^{\Pi_2}v_\ell .
\]
The function $M_\ell$ counts fixed flags and $0\le I_\ell\ll M_\ell$.
We will bound its second moment without a pointwise cutoff.
For a
Frobenius giving an exception with label $\beta$,
\begin{equation}\label{eq:bound-lifts}
 I_\ell(\Frob)\ll B_\ell^*(\Frob).
\end{equation}
Indeed, each contributing flag modulo $\ell$ lifts uniquely to a fixed
flag modulo $\ell^2$. Its lifts form a torsor under the tangent space
of the flag variety, and the linear part of Frobenius on this space
has no eigenvalue $1$, as is seen on its $m$th power from the root
spaces. Conjugate the lifted flag to the chosen one by $\Delta_2$.
Two choices of a conjugating element modulo $\ell$ differ by a
stabilizer element, which does not affect the image in the abelian
quotient. Thus the projection reduces to the passing class in $\mathcal A_1$,
and the second test must fail by Proposition~\ref{prop:tests}.

For distinct $\ell,\ell'$ the joint group at level one is the fiber
product over $C$ by independence over $L$. Its action on pairs of flags
is transitive since even the two kernels over $C$ act transitively.
Hence $I_\ell I_{\ell'}$ is induced from the
product of the two functions on $\mathcal A_1\times_C\mathcal A'_1$,
inflated to the stabilizer of a pair. The product has mean one and is orthogonal to
every nontrivial real character of this abelian group. Indeed, on
each label the two variables in the kernels range independently, and
averaging over their squares gives $1$. The same assertions hold for
$u_\ell$ alone.

\subsection{Prime sums}
For any of the induced functions just used, let $F$ be the fixed field
of the flag stabilizer or of the stabilizer of a pair, and let $E/F$
be the extension given by the abelian quotient $A$ in question.
Then
\begin{equation}\label{eq:bound-fields}
 n_F=[F:\Q]\ll Y^{d-r},\qquad n_F |A|^{1/2}\ll Y^{d_\sigma},\qquad
 \log|\Delta_E|\ll [E:\Q]\log Y .
\end{equation}
The second bound follows from $2N_\ell+s_\ell\le d_\sigma$ at each
auxiliary prime. The last estimate applies to all intermediate fields below.
Their normal closures over $\Q$ have degree $Y^{O(1)}$, by taking
the compositum over the bounded number of conjugates of the fixed
base field, and ramify only at a fixed set of rational primes and
at the one or two auxiliary primes. The local different bound
$v(\mathfrak D)\le e-1+e\,v_p(e)$ over $\Q_p$ gives the assertion
for the normal closure, and root discriminants decrease in subfields.
For every character $\chi$ of $A$,
\begin{equation}\label{eq:bound-conductor}
 \log Q_\chi=\log\bigl(|\Delta_F|\,N\mathfrak f_\chi\bigr)
 \ll n_F\log Y .
\end{equation}
Indeed $\mathfrak f_\chi$ divides
$\mathfrak f_\psi\mathfrak f_{\chi\psi^{-1}}$ for every $\psi$.
Average the logarithms and apply the conductor-discriminant formula.

Summing an induced function on primes of $K_\beta$ amounts to summing
the original function on primes of $F$ of relative degree one. This
follows by identifying fixed cosets with degree one primes above an
unramified prime. Throughout, omit the fixed finite set of excluded
primes and all primes above the $J$ auxiliary primes. For a bounded
function on $A$ the cost of these omissions and of allowing higher
relative degrees is $O(n_F(J+\sqrt x))$ in a count up to $x$.

We first give the unconditional estimate. Choose
\[
 Y=\begin{cases}
 c_0\bigl(\log x/(\log\log x)^2\bigr)^{1/b},& b>0,\\
 \exp(c_0\sqrt{\log x}),& b=0,
 \end{cases}
\]
with $c_0>0$ sufficiently small. Write $S(h)$ for the sum of $h$
over the retained primes of $K_\beta$ up to norm $x$ and put
$P=\Li(x)$. For bounded $h$ on $A$, Theorem~1.4 of \cite{TZ} applied
with the whole abelian group gives
\begin{equation}\label{eq:bound-TZ}
 S(\Ind h)=P\,\mathbb E h
   -\Li(x^\lambda)\,\mathbb E(h\eta)+O(P/Y).
\end{equation}
Here and below $\mathbb E$ denotes uniform average. The middle term
occurs only for a possible exceptional real zero $\lambda$ with real
character $\eta$, possibly trivial. In fact the logarithm of the
parameter in that theorem is $O(Y^b\log Y)$ by
\eqref{eq:bound-fields}--\eqref{eq:bound-conductor}, and $n_F\ll Y^b$.
Both exponential errors are therefore $O(1/Y)$ after reducing $c_0$.
For a trivial extension of $\Q$ use the ordinary prime number theorem.
The weights of the individual classes sum to one. The omission error
above is absorbed as well. In particular,
\[
 S(I_\ell I_{\ell'})\le P+O(P/Y),\qquad
 S(B_\ell^*)\ll P/Y .
\]
In the first inequality the contribution of a trivial exceptional
character is nonpositive. In the second, the absolute value of the
exceptional coefficient is at most the mean of $v_\ell$.

\subsection{The first moment and a possible real zero}
For $S(I_\ell)$, the nontrivial real characters in
\eqref{eq:bound-TZ} have coefficient zero. The remaining issue
is a possible zero of the zeta function of the field of one flag.
We show that it cannot be close enough to matter. The argument
uses a torus in the full finite image.

Let $\Omega/K_\beta$ be the Galois extension with group $\Pi_1$,
and take $F=\Omega^{P_1}$ and $F_0=\Omega^{D_1}$.
Since $D_1$ has bounded index in $T(\F_\ell)$, we have
\[
            [F_0:\Q]\ll\ell^{\dim H_\ell-r}\ll Y^b .
\]
The extension $\Omega/F_0$ is abelian. The root discriminant
argument and the averaging of conductors in
\eqref{eq:bound-fields}--\eqref{eq:bound-conductor} apply to it.
By \cite[Theorem~3.1, (3-1)--(3-2)]{TZ}, for a constant $c_1>0$
depending only on the fixed data, $\zeta_\Omega$
has at most one real zero, necessarily simple, in
\begin{equation}\label{eq:zero-zone}
                  1-\frac{c_1}{Y^b\log Y}<s<1 .
\end{equation}
Indeed, for the abelian extension $\Omega/F_0$ the logarithm of
the parameter $|\Delta_{F_0}|\max_\chi N\mathfrak f_\chi\,
[F_0:\Q]^{[F_0:\Q]}$ is $O(Y^b\log Y)$.

Suppose $\lambda$ in this interval were a zero of $\zeta_F$.
Form the integral virtual character of $\Pi_1$
\[
       \Theta=\sum_{\chi\in\operatorname{Irr}(\Pi_1)}
                     \ord_\lambda L(s,\chi,\Omega/K_\beta)\,\chi .
\]
Meromorphic continuation by Brauer induction suffices. By induction
of Artin $L$-functions and Frobenius reciprocity, its restriction to
each cyclic subgroup is a character with nonnegative multiplicities,
the orders of Hecke $L$-functions. Moreover
\[
   \Theta(1)=\ord_\lambda\zeta_\Omega\le1,\qquad
   \langle\Theta,M_\ell\rangle=\ord_\lambda\zeta_F>0 .
\]
Degree zero would give zero on each cyclic subgroup, so the degree
is one. Hence $|\Theta(g)|=1$ for every $g$, and the integral virtual
character has norm one and positive degree one. It is a linear
character, real by complex conjugation. Its inner product with
$M_\ell$ forces it to be trivial on $P_1$. It is also trivial on all
root groups since these have odd order. The group $\Delta_1$ is generated by $D_1$ and the root groups.
To see this, write an element by Bruhat decomposition, move the
torus factor to one end, and observe that every root element lies
in $\Delta_1$. Together with $\gamma$ these generate $\Pi_1$, so
$\Theta$ is trivial. This would
give a zero of $\zeta_{K_\beta}$ in \eqref{eq:zero-zone}, impossible
for large $Y$ since the field is fixed.

Any exceptional term from $\zeta_F$ outside this interval is
$O(P/Y)$ by the choice of $Y$, reducing $c_0$ if needed.
Consequently $S(I_\ell)=P+O(P/Y)$.

\subsection{The estimate under the Riemann hypothesis}
Work on $[x,2x]$, set $Y=x^{1/(2(d_\sigma+1))}$ and fix a nonnegative smooth
function $w$ supported in $(1/2,3)$ and at least one on $[1,2]$.
Use the weight $w(N\mathfrak p/x)\log N\mathfrak p$ in $S$, and now
put $P=x\widehat w(1)$, where $\widehat w$ is the Mellin transform.
For bounded $h$ on $A$ we have
\begin{equation}\label{eq:bound-smooth}
 S(\Ind h)=P\,\mathbb E h+
 O_w\bigl(\sqrt x\,n_F |A|^{1/2}\log x\bigr).
\end{equation}
Here the constant also depends on the fixed data and a bound for $h$.

For clarity, the smoothed explicit formula for one Hecke character
$\chi$ gives the main term $\mathbf 1_{\chi=1}P$ with error
$O_w(\sqrt x(\log Q_\chi+n_F))$ before omissions. Indeed, the completed
function and Hadamard product in \cite[(2.5)--(2.8), (3.1)]{GM} give
\[
 \sum_\rho\frac{1}{1+(T-\operatorname{Im}\rho)^2}
 \ll\log Q_\chi+n_F\log(3+|T|)
\]
by taking real parts of the logarithmic derivative at $2+iT$ and
using the functional equation to cancel the real constant in the
zero sum. In the Mellin integral of
$-(L'/L)(s,\chi)\widehat w(s)x^s$ move the line from $2$ to $-1/2$.
The pole at $1$ gives the main term, the residue at zero is $O_w(n_F)$,
and the new integral is $O_w(x^{-1/2}(\log Q_\chi+n_F))$ by the
functional equation and Stirling's formula. The displayed zero bound
allows the horizontal segments to be chosen at inverse polynomial
distance from the zeros, where the partial fractions in (3.1) of
\cite{GM} have polynomial growth. Every nontrivial zero has real part
$1/2$ by the factorization of $\zeta_E$ into Hecke functions.
Rapid decay of $\widehat w$ now bounds the zero sum as claimed.
Prime powers, higher relative degrees and omitted primes cost at most
$O_w(n_F(\sqrt x+J)\log x)$, by counting above rational primes.
Finally the sum of the absolute Fourier coefficients of $h$ is at most
$|A|^{1/2}(\mathbb E|h|^2)^{1/2}$ by Parseval. This proves
\eqref{eq:bound-smooth} using \eqref{eq:bound-conductor}.

By \eqref{eq:bound-fields} the error in \eqref{eq:bound-smooth} is
$O(\sqrt x\,Y^{d_\sigma}\log x)=O(P/J)$.
Since $u_\ell$ and $u_\ell u_{\ell'}$ on the respective abelian
quotients have mean one, this estimates the first and mixed second
moments directly. For $B_\ell^*$ the mean is $O(1/\ell)$.

\subsection{The diagonal terms}
In both settings we claim $S(I_\ell^2)\ll P$. It suffices to bound
$S(M_\ell^2)$, the sum of the permutation character on ordered
pairs of flags at the same prime. The number of orbits is bounded. The split group on the special fibre has one orbit for each Weyl
element by Bruhat decomposition, and $\Delta_1$ has bounded index
in it. The fixed field of each orbit stabilizer has absolute degree
\[
                 O([\Pi_1:P_1]^2)=O(Y^b).
\]
Its root discriminant has logarithm $O(\log Y)$ as before.
The prime sum of the permutation character for one orbit is bounded
above by the corresponding prime sum in this field. In the
unconditional case apply \eqref{eq:bound-TZ} with trivial abelian
extension. Any exceptional contribution is nonpositive. Under the
Riemann hypothesis apply \eqref{eq:bound-smooth} with trivial group,
using $b\le d_\sigma$. Each orbit contributes $O(P)$, proving the claim.

\subsection{Completion of the count}
In either setting $S(1)=P+O(P/J)$ by the corresponding prime
ideal estimate for the fixed field $K_\beta$, and
\[
 S(I_\ell)\ge P-O(P/J),\qquad
 S(I_\ell I_{\ell'})\le P+O(P/J)\quad(\ell\ne\ell'),\qquad
 S(B_\ell^*)\ll P/J .
\]
Together with the diagonal bound, expansion gives
\[
 S\left(\left(\sum_\ell I_\ell-J\right)^2\right)\ll JP .
\]
The primes with $\sum_\ell I_\ell<J/2$ thus have total weight
$O(P/J)$. By \eqref{eq:bound-lifts}, every remaining exception of
label $\beta$ has $\sum_\ell B_\ell^*\gg J$, so these too have weight
$O(P/J)$. Restoring the omitted primes and summing over the finitely
many labels proves the unconditional bounds. In the smoothed estimate
divide by $\log x$ on $[x,2x]$ and sum dyadically. Finally, for a
prescribed table the count differs by at most $E(x)$ and a bounded
term from the count of the corresponding classes in $\Sigma$.
The fixed extension Chebotarev estimates of \cite[Theorem~1.1]{TZ}
and \cite[Corollary~1.2]{GM} finish the proof.

\section{A single point count over a large extension}\label{sec:finite}

Chidambaram and Keller \cite[Theorem~1.1 and Lemma~7.1]{CK} show that
the first $g$ counts determine the isogeny class of a $g$-dimensional
abelian variety over $\F_q$ for $q$ sufficiently large in terms of $g$.
Their invariant measures the length of an initial segment of counts.
In particular their examples in every dimension $g\geq 2$ rule out
the first count alone. Theorem~\ref{thm:finite} instead allows us
to choose the index of the count in advance, independently of $q$.  The proof in
this section uses the truncated Vojta inequality of \cite[Theorem~A]{OAI}.
The descent from an extension to the ground field is elementary.

\begin{lemma}\label{lem:rough}
Let $\alpha,\beta\in\Qbar^\times$ each have degree at most $d$ over
$\Q$.  If $\alpha/\beta$ is a root of unity, every prime divisor of
its order is at most $d+1$.  In particular, if every prime divisor
of $n$ exceeds $2g+1$, two abelian varieties over $\F_q$ of dimension
at most $g$ that are isogenous over $\F_{q^n}$ are isogenous over $\F_q$.
\end{lemma}

\begin{proof}
If a prime $r>d+1$ divides the order, raise $\alpha$ and $\beta$ to
the same power to obtain $a,b$ with $a/b$ of order $r$.  Put
$s=a^r=b^r$, $K=\Q(s)$ and $e=[K(a):K]$.  Then
\[
     s^e=N_{K(a)/K}(a)^r,\qquad e\leq d<r.
\]
Since $e$ and $r$ are coprime, $s=c^r$ for some $c\in K^\times$.
At least one of $a/c,b/c$ is a primitive $r$-th root of unity.
It lies in $\Q(a)$ or $\Q(b)$, contradicting $r-1>d$.
For the last assertion, pair the Frobenius eigenvalues with
multiplicities so that their $n$-th powers agree.  Each eigenvalue
has degree at most $2g$, so each pair agrees already over $\Qbar$.
Apply Tate's isogeny theorem \cite{Tate}.
\end{proof}

\subsection{A bound for the exponent}

Write $h$ for the absolute logarithmic projective height, with
$h(z)=h([1:z])$ for a number.  A vanishing sum is called
nondegenerate if no proper nonempty subsum vanishes.  The next lemma
is the specialization to ground field $\Q$ of the common exponent
bound in \cite[\S6.3 and Appendix~D.2]{Goel} for $m\ge3$, after
dividing by $c_m u_m^n$. For $m=2$ one can compare the two heights
directly. We give a proof
directly from \cite[Theorem~A]{OAI} to specify the uniformity in
the field and the coefficients.

\begin{lemma}\label{lem:finite-exponent}
Fix $m\geq 2$ and $d\geq 1$.  Let $c_i,u_i\in\Qbar^\times$ for
$1\leq i\leq m$ and suppose
\[
       [\Q(c_i/c_m,u_i/u_m:1\leq i<m):\Q]\leq d.
\]
If $\sum_{i=1}^m c_i u_i^n=0$ is nondegenerate and some $u_i/u_j$
is not a root of unity, then
\[
                 n\ll_{m,d} 1+h([c_1:\cdots:c_m]).
\]
\end{lemma}

\begin{proof}
For a number field $E$ write $\delta_E=\log|\operatorname{disc}E|/[E:\Q]$.
For $y=[y_1:\cdots:y_m]$ with nonzero coordinates and $E=\Q(y)$ put
\[
  R_E(y)=\frac{1}{[E:\Q]}
     \sum_{\substack{v\ {\rm finite}\\
                 v(y_i/y_m)\ne 0\ \text{for some }i}}
             \log \#k_v .
\]
First we show that every nondegenerate relation $\sum_i y_i=0$
of degree $[E:\Q]\leq d$ satisfies
\begin{equation}\label{eq:finite-height}
                h(y)\ll_{m,d} 1+\delta_E+R_E(y).
\end{equation}
This is immediate for $m=2$.  In $\mathbb P^{m-1}$ let $H$ be the
hyperplane $\sum_i y_i=0$, let $T$ be the open torus, and put
$D=H\setminus T$.  Let $U$ be the open subset of $H\cap T$ obtained
by removing all proper nonempty zero subsums.

Consider an integral closed subvariety $Y\subset H$ over $\Q$
meeting $U$.  Every geometric component $Y_0$ meets $U$ by Galois
conjugacy.  The connected stabilizer of $Y_0\cap T$ under translation
in $T$ is trivial.  Indeed, a positive-dimensional stabilizing
subtorus $S$ would give, at any $y\in Y_0\cap U$,
\[
                \sum_i (y_i/y_m)\chi_i|_S=0,
       \qquad \chi_i(t)=t_i/t_m .
\]
The restrictions cannot all coincide since $\chi_m=1$ and the
$\chi_i$ generate the character group.  Grouping equal characters
and using linear independence gives a proper zero subsum.
By \cite[Theorem~5.16(c), with zero divisor]{VojtaII},
$Y_0\cap T$ is of log general type.

We prove \eqref{eq:finite-height} on $Y\cap U$ by induction on
$\dim Y$, starting with the immediate case of dimension zero.
Take a projective resolution $\pi:Z\to Y$ over $\Q$ on which
$B=(\pi^{-1}D)_{\mathrm{red}}$ is a divisor with simple normal
crossings.  By the preceding paragraph $L=K_Z+B$ is big.
On the open where $\pi$ is an isomorphism the lift $z$ of $y$ has
field $E$.  The truncated count of $B$ at $z$ equals $R_E(y)+O(1)$.
Indeed, after removing finitely many primes the morphism extends
to proper models and the support of the inverse image of $D$ is the
support of $B$.  Contact is then equivalent to the vanishing of
some coordinate on reduction, even if the reduction leaves the
isomorphism open.  Each excluded prime $p$ costs at most $\log p$
in the normalized count, as in \cite[(15.2)]{OAI}.

Apply \cite[Theorem~A]{OAI} with auxiliary bundle $L$ and
$\varepsilon=1/2$.  Outside a proper closed subset of $Z$ this gives
\[
                 \tfrac12 h_L(z)\leq \delta_E+R_E(y)+O(1).
\]
For some positive integer $b$, the bundle $bL-\pi^*\mathcal O_Y(1)$
has a nonzero section.  Off its zero divisor we have
$h(y)\leq b h_L(z)+O(1)$.  The images of the two exceptional sets
and the complement of the isomorphism open lie in a proper closed
subset of $Y$.  Induction on its components proves the estimate,
starting with $Y=H$ for the desired uniform constant.

Now put $y=[c_i u_i^n]_{i=1}^m$, $C=h([c_1:\cdots:c_m])$ and
$H_u=\max_i h(u_i/u_m)$.  Write $F$ for the field in the hypothesis.
Then $E\subset F$.  Every place counted by $R_E(y)$ has a place
above it in $F$ at which some $c_i/c_m$ or $u_i/u_m$ is a nonunit.
For $t\in F^\times$ the normalized sum of $\log\# k_w$ over its
nonunit places is at most $2h(t)$.  Allowing a factor $[F:E]$
for the change of normalization gives
\[
                  R_E(y)\ll_{m,d} C+H_u .
\]
Also $\delta_E\leq\delta_F\ll_{m,d}1+C+H_u$.  To see the second
bound, choose a primitive element $\theta$ for $F$ as an integral
linear combination of the displayed generators of $F$ with
coefficients between $0$ and $\binom d2$.  Each pair of distinct
embeddings excludes one hyperplane in this grid, so such a choice
exists.  Then $h(\theta)\ll_{m,d}1+C+H_u$.  If $a$ is the positive
leading coefficient of its primitive minimal polynomial over $\Z$,
then $a\theta$ is integral and $\log a\leq d h(\theta)$.  The
discriminant of the order generated by $a\theta$, given by the
product of the squared differences of its conjugates up to sign,
gives the asserted bound.

Comparing individual coordinate ratios in \eqref{eq:finite-height}
now gives
\[
           n H_u\leq h(y)+C\ll_{m,d}1+C+H_u .
\]
Some $u_i/u_m$ is nontorsion, so Northcott's theorem bounds $H_u$
away from zero in terms of $d$.  This proves the lemma.
\end{proof}

\subsection{Separation of weights}

\begin{proposition}\label{prop:finite-weights}
Let $P(X)=\sum_{\nu\in I} c_\nu X^\nu$ be a Laurent polynomial
with nonzero coefficients.  Suppose the coefficients and the
coordinates of $\alpha\in(\Qbar^\times)^s$ lie in a common number
field of degree at most $d$.  Fix a complex embedding and suppose
$|\alpha_j|=q^{w_j/2}$ with $q>1$ and $w_j\in\Z$.  There is a
constant $C_{|I|,d}$ such that for
$n>C_{|I|,d}(1+h([c_\nu]_{\nu\in I}))$ the equality $P(\alpha^n)=0$
implies
\[
      P(t^{w_1}\alpha_1^n,\ldots,t^{w_s}\alpha_s^n)=0
                     \quad\text{in }\Qbar[t,t^{-1}].
\]
\end{proposition}

\begin{proof}
Partition the terms into minimal vanishing subsums.  Within each
part all ratios of the bases $\alpha^\nu$ are roots of unity by
Lemma~\ref{lem:finite-exponent}, since passing to a subtuple cannot
increase projective height.  Their absolute values agree, so
$\sum_j w_j\nu_j$ is constant within the part.  Multiplication by
the corresponding power of $t$ preserves the relation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Let $\alpha_i$ and $\beta_j$ be the two lists of Frobenius
eigenvalues, with multiplicities.  Their joint splitting field has
degree at most $(4g)!$.  Apply Proposition~\ref{prop:finite-weights}
to the difference of the two products $\prod_i(1-X_i)$ and
$\prod_j(1-Y_j)$ in disjoint variables, after cancelling the
constant terms.  There are at most $2^{2g+1}$ terms, the coefficients
are $\pm1$, and all weights are one.  The case of two empty lists
is immediate.  Thus for $n>N(g)$ equality of point counts gives
\[
             \prod_i(1-t\alpha_i^n)=\prod_j(1-t\beta_j^n).
\]
By \cite{Tate} this is precisely isogeny over $\F_{q^n}$.
Conversely, isogeny over this field gives equality of point counts.
Lemma~\ref{lem:rough} gives the assertion over $\F_q$ when all prime
factors of $n$ exceed $2g+1$.

For the converse let $r\mid n$ be prime with $r\leq 2g+1$.
Take $q=r^2$.  By Honda--Tate theory \cite[Theorem~1]{HondaTate}
the real Weil numbers $r$ and $-r$ give elliptic curves $E_+$ and
$E_-$ with characteristic polynomials $(X-r)^2$ and $(X+r)^2$.
These give the required pair for $r=2$.  For odd $r$ let $B$ be
the simple variety corresponding to $\pi=r\zeta_r$, where $\zeta_r$
has order $r$.  Its centre $K=\Q(\zeta_r)$ has no real places
and a unique place $v$ above $r$.  The only possibly nonzero local
invariant of its endomorphism algebra is
\[
            [K_v:\Q_r]\,\frac{v(\pi)}{v(q)}
                        =\frac{r-1}{2}=0\quad\text{in }\Q/\Z .
\]
Thus the division algebra is $K$ and $\dim B=(r-1)/2$.  The
Frobenius roots of $B$ are the $r\zeta_r^j$ for $1\leq j<r$.
Their $r$-th powers agree with those of $E_+^{(r-1)/2}$, while
the original multisets differ.  In either case the pair becomes
isogenous over $\F_{q^r}$ and hence over $\F_{q^n}$.  Multiplying
both varieties by the same power of $E_+$ gives dimension exactly
$g$ and preserves the difference over $\F_q$.
\end{proof}

\begin{proposition}\label{prop:small}
The prime divisor condition in Theorem~\ref{thm:finite} alone
does not suffice, even in dimension two. The threshold for isogeny
over the extension must satisfy
\[
 N(g)\ge
 \begin{cases}
  7 & g=2,3,\\
  \max\{14,2\lfloor g/2\rfloor\} & g\ge4.
 \end{cases}
\]
\end{proposition}

\begin{proof}
Over $\F_4$ consider the two Frobenius polynomials
\[
      (X^2-4)^2,\qquad X^4-3X^3+7X^2-12X+16 .
\]
The first comes from a product of two supersingular elliptic
curves with Frobenius $2$ and $-2$. The second is ordinary and
occurs by Honda--Tate, since its middle coefficient is odd and
the roots of $Y^2-3Y-1$ lie in $[-4,4]$. For degree seven,
Newton's identities give the following data.
\[
\begin{array}{c|rrr}
 & \Tr(F^7)& [X^2]\det(X-F^7)&\det(1-F^7)\\\hline
 \text{first}  &0&-32768&268402689\\
 \text{second} &3& 16387&268402689
\end{array}
\]
Thus the two surfaces have the same count at the prime degree
$7>2\cdot2+1$ and remain nonisogenous there. In fact both also
have nine points over $\F_4$. Restricting the two surfaces from
$\F_4$ to $\F_2$ gives fourfolds with equal counts and distinct
traces $0,6$ at degree fourteen. Indeed over $\F_{2^{14}}$ each
is a product of two conjugate surfaces.

For each $m\ge1$ put $Q=9^m$. Over $\F_Q$ take the Weil restriction
$A$ from $\F_{Q^2}$ of an elliptic curve of trace $2$.
Take $B$ to be the product of the elliptic curves over $\F_Q$ with
traces $2\sqrt Q$ and $0$. All three exist by Honda--Tate theory.
For the trace $2$ the curve is ordinary. For the trace $0$ the
roots are $\pm i\sqrt Q$ and $3$ is inert in $\Q(i)$.
Over $\F_{Q^2}$ the two surfaces have the same count $(Q^2-1)^2$,
but the traces are $4$ and $0$, respectively. Restrict both
surfaces further from $\F_Q$ to $\F_9$. These varieties of dimension
$2m$ have equal counts at degree $2m$ and distinct traces $4m$ and
$0$, since after this extension each becomes a product of $m$
conjugate surfaces with the same local polynomial as the original.

Multiplication by common factors preserves all these collisions
in higher dimensions.
\end{proof}

\begin{example}
There are also collisions between ordinary surfaces. For degree
three take the two polynomials over $\F_5$ in the form
$X^4-tX^3+cX^2-5tX+25$ with
$(t,c)=(-1,8),(-5,14)$. Both are ordinary Weil polynomials.
Indeed the roots of $Y^2-tY+c-10$ lie in $[-2\sqrt5,2\sqrt5]$
and $5\nmid c$, so each occurs by the ordinary case of Honda--Tate
theory. Newton's identities give the same count $14560$ over
$\F_{125}$ and traces $8,10$.
\end{example}

\begin{corollary}\label{cor:finite-density}
For fixed $g\geq 1$, the set of indices $n$ for which the single
count over $\F_{q^n}$ distinguishes all $\F_q$-isogeny classes of
dimension at most $g$ for every $q$ has natural density
$\prod_{r\leq 2g+1,\ r\ \mathrm{prime}}(1-1/r)$.
\end{corollary}

\begin{proof}
Outside a finite set of indices the condition is coprimality to
the product of the primes up to $2g+1$.
\end{proof}

\begin{remark}
For smooth projective varieties $X,Y$ over $\F_q$ with sums of
Betti numbers at most $b$ each, equality of their point counts
over $\F_{q^n}$ for $n$ sufficiently large in terms of $b$ implies
equality of the traces of the $n$-th power of Frobenius in each
cohomological degree.  Indeed, apply Proposition~\ref{prop:finite-weights}
to the difference of the two alternating sums in the trace formula.
Purity assigns weight $i$ to degree $i$, and integrality of the
characteristic polynomials bounds the joint splitting degree by
$(2b)!$ \cite[\S1]{WeilI}.
If also $n$ is divisible by
$\operatorname{lcm}\{r\geq 1:\varphi(r)\leq b^2\}$, the zeta
functions over $\F_{q^n}$ agree.  In fact each ratio of two roots
has degree at most $b^2$.  The roots in each minimal vanishing
subsum therefore have equal $n$-th powers, and the signs in that
subsum force the multiplicities from the two varieties to agree.
\end{remark}

\subsection{A variant for individual Galois representations}\label{sec:powertraces}

The common exponent estimate also gives a different route from
variable powers to fixed powers. In this application there is no
need to vary the auxiliary prime.

\begin{corollary}\label{cor:algebraic}
Use the height input of Theorem~\ref{thm:finite}. Let
$\rho_i:\Gamma_K\to\GL_{n_i}(E)$ be a finite family of continuous
semisimple representations over a finite extension $E/\Q_\ell$,
unramified outside a finite set. Suppose that, away from a set of
places of density zero, each Frobenius eigenvalue is algebraic over
$\Q$ of degree at most $D$, for one fixed $D$.
Fix an embedding $\Qbar\hookrightarrow\overline{\Q}_\ell$
and finitely many polynomial equations with algebraic coefficients
in the coefficients of the characteristic polynomials of
$\rho_i(\Frob_v)^a$. Then, outside a single set of density zero, for all $a\ge1$
each equation holds exactly when it holds on the whole component
of the joint algebraic monodromy group. On a fixed component of
order $f$ the answer is periodic modulo $f^2$.

In particular, if two such representations have equal power traces
for some exponent $a_v\ge1$ at each place in a set of positive upper
density, then for one fixed positive $a$ their power traces agree
on a subset of positive upper density.
\end{corollary}

\begin{proof}
Expand any one equation as a sum $\sum_j c_j u_j^a$, with fixed
nonzero algebraic $c_j$ and $u_j$ monomials in the Frobenius roots.
The number of terms is bounded. The field generated by all the roots
and coefficients has degree at most a fixed $d$, for instance the
degree over $\Q$ of the number field generated by the coefficients
of the equations times $D^{\sum_i n_i}$.
Let $\Sigma$ be the component group of the joint Zariski closure.
Choose a positive $M$ divisible by $|\Sigma|^2$ and all integers
$r$ with $\varphi(r)\le d$.

Suppose the equation holds at a sufficiently large $a$, uniformly
in the place. Split it into minimal vanishing subsums. By
Lemma~\ref{lem:finite-exponent} each ratio within a subsum is a
root of unity of order dividing $M$. Dividing by one of the powered
terms shows that the equation holds at every positive $a'$ congruent
to $a$ modulo $M$. In particular it holds at a representative
between $1$ and $M$.

For the finitely many small exponents and the representatives
$1,\ldots,M$, algebraic Chebotarev \cite[Theorem~2.1]{PR} excludes
every equality not holding identically on the component, with
one exceptional set of density zero. The connected group is reductive
by semisimplicity. Lemma~\ref{lem:component} and \eqref{eq:laurent}
transfer the component identity back to $a$.
This gives periodicity from the first exponent. For general
coefficients the further reduction to gcd classes can fail. For
example a character of order three on a generating component can
be compared with a prescribed primitive cube root of unity.
For the final assertion one of a finite list of exponents must occur
on a subset of positive upper density.
\end{proof}

In equal dimension with the first monodromy group connected, the last
conclusion supplies the fixed exponent hypothesis of
\cite[Theorem~1.2]{PR} from the varying exponent hypothesis in
\cite[Remark~1.3]{PR}. The restriction on the algebraic degrees here
is substantive. For abelian varieties the proof in
Sections~\ref{sec:components}--\ref{sec:monodromy} gives the result
without the height input.

\subsection{Computing an admissible extension degree}\label{sec:effective}

\begin{proposition}\label{prop:effective}
With the effective form of the truncated inequality in
\cite{OAIEff}, one may take a computable function $N(g)$ in
Theorem~\ref{thm:finite}. Consequently there is an algorithm which,
given only $g$, returns a prime degree for a single point count
determining the original isogeny class for every $q$.
\end{proposition}

\begin{proof}
We describe a terminating procedure. Its purpose is to remove
unknown height constants, with no claim of a feasible running time.
We use the version of the effective input which, in positive
dimension and for an integer constant prescribed in advance, computes
a proper exceptional set for that constant. It takes finite
presentations of both heights and of the contact test. We give
the presentations since effectivity of a bound up to an unspecified
bounded function would not suffice here.

Set $d=(4g)!$. For $2\le m\le 2^{2g+1}$ run the induction proving
\eqref{eq:finite-height} on the hyperplane of length $m$, over $\Q$.
On a positive-dimensional branch use the same $\pi:Z\to Y$, $B$
and $L=K_Z+B$, and put $J=\pi^*\mathcal O_Y(1)$. Both $L$ and $J$
are big. Find a positive $t$ and a nonzero section of $tL-2J$.
Thus $A=tL-J$ is big. Present $L$ by two projective maps $P,N$ with
$L=P^*\mathcal O(1)-N^*\mathcal O(1)$, which exist by twisting
both sides by a high power of a very ample bundle. For $A$ use
the $t$-fold Segre products of the two lists, adjoining the map
$\pi$ as an additional factor on the negative side. The maximum
norm of a list of pairwise products is the product of the two
maximum norms at every place. These choices give the exact identity
\[
                    h_A(z)=t h_L(z)-h(\pi(z))
\]
as in \cite[Lemma~2.3]{GoelSegre}.

For contact, embed the graph by Segre coordinates $z_{ij}=x_i y_j$
where $y=\pi(z)$ and $x$ combines the other projective factors,
including an embedding of $Z$. Use the list of homogeneous equations
$\prod_j z_{ij}=0$, one for each $i$. These cut out the support of
$B$. With $x,y$ separately primitive at a finite place their product
list is primitive. Some $x_i$ is a unit, so all these equations
vanish on reduction exactly when a coordinate of $y$ vanishes.
Their coefficients are primitive. With no places excluded, the
normalized contact count over the point field $E$ is precisely
$R_E(y)$.

For clarity we detail how to obtain finite inputs uniformly in the
branch. It suffices to search for the following data over $\Q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Use the closure of the graph of finitely many rational maps
from $Y$ to projective spaces, retaining the first projection to $Y$.
Include the maps giving $P,N$ among these projections. The graph
comes with a known dense open on which $\pi$ is an isomorphism.
\item On a finite affine cover specify smooth local coordinates
in the \'etale sense, with the reduced boundary given by a product
of distinct local parameters. Check smoothness and independence of
the differentials by Jacobian minors and check the equality of
supports by radical ideals. One can demand a strict normal crossings
resolution in characteristic zero. Local frames for $L$ are given
by top differentials divided by this product.
\item Give local units and their inverses identifying the transition
functions of $L$ with those of the displayed difference of line
bundles. Give the local expressions of a nonzero section of $tL-2J$
and check regularity and agreement on overlaps.
\end{enumerate}
All these checks are polynomial ideal computations, using principal
opens and extra variables for inverses. One may enumerate the
equations, covers, local data and $t$ together. Such data exist by
resolution of singularities, principalization of the boundary,
global generation after twisting and bigness. Indeed a projective
resolution, with its projective embedding and the two maps, is the
closure of its graph over the common isomorphism open. Thus the
search terminates. The statement about bigness used here is the
one proved in the argument for \eqref{eq:finite-height} and need
not be decided by the search.

Take the effective input on $Z$ with identity modification, one
nonempty affine chart in the graph, degree bound $d$, tolerance
$1/t$ and prescribed constant zero. On a chart where a coordinate
of each projective factor is nonzero the coordinate lists just given
are polynomial lists in affine coordinates. The base field is encoded
by the polynomial $T$ for the primitive element $0$ of $\Q$.
Use the homogeneous contact option with the single list above.
These are the patch, height and contact data of \cite{OAIEff}.
The output is an equation on the chosen patch, with the complement
of the patch included in the exceptional set. Off that set and on
the isomorphism open the inequality is
\[
 h_L(z)\le \delta_E+R_E(y)+\frac{t h_L(z)-h(y)}{t},
       \qquad\text{hence}\qquad h(y)\le t(\delta_E+R_E(y)).
\]
Take the image of the exceptional set and include the complement
of the isomorphism open. Equivalently, substitute the rational
inverse on a dense open and clear denominators, retaining the
discarded locus. Decompose the resulting proper closed set over
$\Q$ and repeat for the components meeting $U$. This is a finite
tree by strict dimension decrease. For zero-dimensional leaves,
eliminate to obtain integer polynomials for the coordinate ratios.
The logarithm of the sum of the absolute coefficients of such a
polynomial bounds the height of a root. Sum the bounds over the
ratios, using the bit length of each coefficient sum times
$\log 2$ as a computable upper bound.
Let $z_0\log 2$ bound all these terminal heights and let $T_0$ be
the largest $t$ used, taking $z_0=0$ or $T_0=1$ for empty lists.

It remains to evaluate these bounds on a minimal vanishing subsum
of the determinant difference in Theorem~\ref{thm:finite}.
If two different weights occur, the ratio of the absolute values
of the corresponding terms, ordered by size, is at least $q^{n/2}$
in every archimedean embedding. Thus $h(y)\ge(n/2)\log q$.
The roots are integral and units away from the characteristic $p$,
so $R_E(y)\le\log p$. A primitive integral generator of the joint
splitting field can be taken to be a linear combination of the at
most $4g$ roots with integer coefficients between $0$ and $\binom d2$,
by the hyperplane argument above. All its conjugates have magnitude
at most $4gd^2\sqrt q$. The discriminant of the power basis therefore gives
\[
 \delta_E\le C_g\log q,\qquad
 C_g=(d-1)\bigl(1+\lceil\log_2(8gd^2)\rceil\bigr).
\]
It follows that a sufficient choice is
\[
                     N(g)=2\max\{T_0(C_g+1),z_0\}.
\]
For a larger $n$ each minimal subsum has a single weight, which
is exactly what the determinant argument needs. Taking any prime
above $\max\{N(g),2g+1\}$ completes the procedure.
\end{proof}

\section{One Frobenius trace over a finite field}\label{sec:one-trace}

We now replace the count in Theorem~\ref{thm:finite} by a single
trace. There is a finite criterion also in this case. It must allow
interactions between different primes.

\begin{theorem}\label{thm:one-trace}
Use the height input of Theorem~\ref{thm:finite}. Fix $g\ge4$.
For all sufficiently large $n$ in terms of $g$, the following test
is necessary and sufficient for equality of $\Tr(F^n)$ to imply
isogeny over $\F_{q^n}$ for every finite field $\F_q$ and every
pair of abelian varieties of dimension $g$ over $\F_q$.

First require $\lcm(1,\ldots,g)\mid n$ and $2^v>g$, where
$v=v_2(n)$. Put $T=2^{v-1}$. For each odd prime $p$ put
$t_p=p^{v_p(n)}$ and $P_p=pt_p$. Take the following list of pairs
of integers, with the first entry denoting dimension.
\[
 (1,2),\qquad (T,-2T),\qquad
 \left(\frac{(p-1)t_p}{2},-t_p\right)
       \quad (p\text{ odd prime},\ (p-1)t_p\le2g).
\]
Require the second coordinate to distinguish all nonnegative
integer combinations of the list with first coordinate $g$.
For the version allowing both dimensions to vary from $0$ to $g$,
use first coordinate at most $g$ throughout the test.
\end{theorem}

For example, in dimension six suppose $v_2(n)=3$, $v_3(n)=1$,
$5\mid n$ and $7\nmid n$. The preliminary divisibilities hold,
but the test fails. The entries for $3$ and $7$ sum to $(6,-4)$,
as do the entry for $2$ and two copies of $(1,2)$.
Two distinct pairs of odd primes can also cause a coincidence.
For $g=24$ take $n=2\lcm(1,\ldots,24)$ times any arbitrarily
large prime greater than $29$. Then $25+29=27+27$. The entries
for $5$ and $29$ give $(24,-6)$, as do two entries for $3$
and six copies of $(1,2)$.

\subsection{Necessity and supersingular roots}

If some $m\le g$ does not divide $n$, take the Weil restrictions
from $\F_{4^m}$ to $\F_4$ of an ordinary and a supersingular
elliptic curve. Both traces vanish at $n$ since no factor is fixed
by the permutation, but the varieties over every extension have
different Newton polygons. Add common factors to reach dimension
$g$. If $1\le v$ and $2^v\le g$, work over $\F_4$. The simple
variety for $2\zeta_{2^j}$, $j\ge2$, has dimension $2^{j-2}$ by
Honda--Tate, since the local degree at $2$ is even. Compare $j=v+2$
with the product for $j=v+1$ and $2^{v-1}$ copies of the elliptic
curve for $2$. Dividing the powered roots by $2^n$, one side has
$i,-i$ equally often and the other $1,-1$ equally often. Again the
traces agree and the spectra differ.

Assume the preliminary conditions, so $v\ge3$. Normalize the
powered spectra by $q^{n/2}$. Each entry of the list gives one
of the following multisets of normalized roots, whose sums are the second
coordinates.
\[
 \{1,1\},\qquad 2T\text{ copies of }-1,\qquad
 t_p\text{ copies of each nonidentity }p\text{th root}.
\]
All are simultaneously realizable over $\F_{\ell^2}$. Choose a prime
$\ell$ congruent to $-1$ modulo $2^{v+1}$ and every listed $P_p$.
Use $\ell$, $\ell\zeta_{2^{v+1}}$ and $\ell\zeta_{P_p}$ in
Honda--Tate theory. The nonreal numbers have local degrees two at
$\ell$, so their conjugates occur once. The multisets have disjoint
supports. This proves necessity, in fact for every $n$.

Conversely all supersingular roots $\alpha=\sqrt q\,\eta$ with
$\eta$ a root of unity contribute only combinations of this list.
Indeed $\Q(\alpha)$ contains $\eta^2$. A surviving odd prime $p$
requires that the order of $\eta$ be divisible by $P_p$, and
$\varphi(pP_p)=(p-1)P_p>2g$. Two surviving odd primes are impossible
since
$\varphi(P_p)\varphi(P_{p'})>8g^2/15>2g$ for $p\ne p'$.
If the order has $2$-part $2^a$ with $a\ge4$, then the full
cyclotomic degree of $\eta$ divides $[\Q(\alpha):\Q]$.
Indeed if $\alpha\in\Q(\eta^2)$, then $\sqrt q\in\Q(\eta)$.
Every quadratic subfield of $\Q(\eta)$ lies in $\Q(\eta^2)$, since
the kernel of restriction to $\Q(\eta^2)$ is generated by a
square in the units modulo the order of $\eta$. Indeed, on the
$2$-part its generator is $1+2^{a-1}\equiv(1+2^{a-2})^2\bmod 2^a$,
and its odd part is trivial. This would put $\eta$ in
$\Q(\eta^2)$, a contradiction. Hence the degree over
$\Q(\eta^2)$ is two, proving the claim. It follows that $a\le v+1$,
and no odd prime can survive along with the sign $-1$, since
$2^v\varphi(P_p)>2g$.
Thus every nonreal residual $p$-orbit occurs with multiplicity
divisible by $t_p$, and $-1$ with multiplicity divisible by $2^v$.
The multiplicity of $1$ is even by the alternating pairing.
This proves the assertion for supersingular roots.

\subsection{The other roots}

Suppose now that the traces agree. Partition both lists of roots
together into classes modulo roots of unity. By
Lemma~\ref{lem:finite-exponent}, for $n$ sufficiently large in
terms of $g$, the powered sums agree separately in every class.
Indeed the minimal zero subsums have bounded length, splitting
degree at most $(4g)!$ and coefficients $\pm1$. All supersingular
roots form one class, already treated.

Fix another class, choose a root $\alpha$ in it, and take an even
multiple $M$ of all torsion orders of ratios in both lists together.
The stabilizer of the class is $\Gamma_F$ for $F=\Q(\alpha^M)$,
since the class is exactly the fibre of the $M$th power.
The field has no real embedding, as a real conjugate would be
$\pm q^{M/2}$. Thus $D=[F:\Q]$ is even, and each side has at most
$2g/D$ roots in this class, by conjugacy. We can assume $D\le g$,
since with at most one root per side equality already gives
identical powered lists.

At each prime $p$ write the $p$-parts of the ratios to $\alpha$
as powers of a primitive $p^a$th root, with $p^a$ their maximum
order. The exponents $x\bmod p^a$ include two with unit difference
if $a>0$. The action of $\Gamma_F$ on them is affine,
$x\mapsto ux+b$, with linear part given by the cyclotomic
character. We call the coordinates that remain after taking
$n$th powers the residual coordinates. A common translation of
their origins in both lists just rescales the equality of sums.

\paragraph{Odd primes.}
Let $p$ be odd, $r=v_p(n)$ and $c=v_p(D)$. We have $c\le r$,
since $D\le g<P_p$. We claim $a\le r+1$. If $a=r+1$, choose
the origin in the residual coordinate $\Z/p\Z$ so that the
action is linear. Every joint residual label with nonzero
$p$-coordinate has multiplicity divisible by $p^{r-c}$ on
each side.

To see this, it suffices to consider $a\ge r+1$. The affine image
modulo $p$ has no nontrivial translation. A lift of such a translation
would have all cycles of length $p^a$ by the valuation of
$1+u+\cdots+u^{j-1}$ for $u\equiv1\bmod p$, exceeding the capacity
of one side. Thus the image has order prime to $p$ and has a fixed
point. In the product of cyclotomic groups for the primes under
consideration the image of $\Gamma_F$ has index dividing $D$.
It contains the element with multiplier $(1+p)^D$ at $p$ and
$1$ elsewhere. Raise an affine lift to a power prime to $p$ to
kill the translations at all other primes. The new multiplier has
$v_p(u-1)=c+1$ when $a>c+1$. For every residue class except
possibly one modulo $p$ the displacement $(u-1)x+b$ has valuation
at most $c+1$. Each such exponent has orbit length divisible by
$p^{a-c-1}$, since the displacement of the $j$th iterate is
multiplied by the geometric sum of valuation $v_p(j)$. If
$a\ge r+2$, at least one such orbit occurs and
$Dp^{a-c-1}\ge 2P_p>2g$, impossible. For $a=r+1$ the lift
preserves every residual coordinate. Hence the claimed divisibility
holds outside one residue, and is automatic when $c=r$. If there
is a residue at which it fails, that residue is fixed by the
whole group by uniqueness. Use it as origin, or any fixed point
if there is no failure.

\paragraph{The prime two.}
Write $c=v_2(D)<v$, and suppose $a\ge v+1$. Put
$J=F\cap\Q(\mu_{2^a})$. The group $U=\Gal(\Q(\mu_{2^a})/J)$
contains a multiplier $u\ne-1$ of order $l\ge 2^{a-1-c}$.
If $J$ is real, $[F:J]$ is even and we may take a generator of
$U\cap(1+4\Z/2^a\Z)$. If $J$ is nonreal, $U$ injects into the
cyclic quotient by $\{\pm1\}$, and we take a generator of $U$.

Choose an affine lift $x\mapsto ux+b$ of $u$. For use below,
if $D=2$, $a=v+1$, $T=g$ and $p=T+1$ is prime, impose the
following convention. When the cyclotomic image on
$\mu_{2^{v+1}}\times\mu_p$ is the product of its projections,
choose the lift with trivial $p$-multiplier.

If $b$ is odd, every cycle
has length at least $2l$. For $u\equiv1\bmod4$ the length is
$2^a$ by the geometric sum formula. For $u\equiv-1\bmod4$ put
$j=v_2(1+u)<a$. The square has displacement of valuation $j$
everywhere and multiplier $1\bmod4$, giving length
$2^{a-j+1}=2l$ for the lift. Such cycles exceed $2g/D$.
Thus $b$ is even. The $(l/2)$th iterate cannot fix both an
even and an odd exponent, as its multiplier is nontrivial.
On one parity all cycles therefore have length divisible by $l$,
since the affine group here is a $2$-group.

As both parities occur, $Dl\le2g$. This forces $a=v+1$, $D=2^c$
and $l=2^v/D$. Call the indicated parity negative. Its total
multiplicity on either side is zero or $l$, since $2l>2g/D$,
and when present it is one orbit under the chosen lift. The whole
group preserves parity, since interchanging the parities would
again require at least $2l$ roots on one side. If $a\le v$ only
the positive sign occurs.

\subsection{Separating the residual coordinates}

Write the difference of the two powered sums in this class, after
division by a common factor, as a signed sum of roots
$\pm\prod_p\zeta_p^{j_p}$ with the product over residual odd primes.
The integer coefficients are differences of multiplicities.

Suppose first $D>2$. On collecting terms by one coordinate $j_p$,
all $p$ coefficient sums are equal in the field of the remaining
roots, by irreducibility of the $p$th cyclotomic polynomial over
that field. If their common value is nonzero, it is divisible as
an algebraic integer by $p^{r-c}$, with $r=v_p(n)$ and $c=v_p(D)$.
One complex conjugate therefore has absolute value at least
$p^{r-c}$ by the norm. Counting terms across the $p$ sums gives
\[
                 4g/D\ge p^{r-c+1},\qquad
                 D/p^c\le 4g/P_p<4.
\]
Thus $D=2p^c$. For every other prime we can separate the
relation into zero sums with that coordinate fixed. The same
reasoning applies after each separation. If $D=2p^c>2$ there
is no residual sign and only the one possible prime $p$ left.
A nonzero difference would require equal coefficients at all
$p$ positions, of one sign and magnitude at least $p^{r-c}$.
This exceeds the one-sided capacity since $Dp^{r-c+1}>2g$.
For all other $D>2$ only the signs remain after separation. At
each odd label the differences for the two signs must be equal.
If a positive difference occurs, the sum of all positive
differences for the negative sign is at least $l$, by invariance
under the lift above and its orbit length on that parity.
The positive sign repeats this mass, exceeding the capacity.
Interchange the sides for a negative difference. Thus the
powered spectra agree whenever $D>2$.

Now let $D=2$, so the capacity per side is $g$. At most one
odd coordinate in any label is nonzero. In fact when $t_p>1$
we have $t_p^2\ge P_p>g$, and for two such primes a multiplicity
would be divisible by their product. When $t_p=1$ we have $p>g$,
and a nonzero coordinate has at least $(p-1)/2$ conjugates under
$\Gamma_F$. In combination with any $t_{p'}>1$ this costs at
least $3(p-1)/2>g$ roots, by the divisibility at each label.
Two different primes greater than $g$ would require at least
$(p-1)(p'-1)/2>g$ conjugates by cyclotomic disjointness.

We claim that a negative sign has all odd coordinates zero.
When present it has mass $T=2^{v-1}>g/2$ in one orbit.
It cannot have a nonzero coordinate with $t_p>1$, since this
would make $T$ divisible by $p$. If $p>g$ occurs, the orbit
size of that coordinate divides $T$ and is $p-1$ or $(p-1)/2$.
The latter requires $F$ to be the quadratic subfield of
$\Q(\zeta_p)$ and hence $p\equiv3\bmod4$, impossible since
$(p-1)/2$ would be an odd divisor of $T$ larger than one.
Thus $p-1=T=g$. Both the original $2$-coordinate and the
residual $p$-coordinate then label the $T$ roots bijectively,
by the orbit bound for the chosen lift and the size of the
$p$-orbit.

If the cyclotomic image on $\mu_{2^{v+1}}\times\mu_p$ is the
product of its projections, our chosen lift fixes the $p$ labels.
This contradicts their bijection with a single $2$-orbit.
Otherwise the image has index two in the full product and is
the kernel of a product of two nontrivial quadratic characters
cutting out $F$. Since $F$ is imaginary and $p\equiv1\bmod4$,
the $2$-character takes value $-1$ at $-1$. Thus a multiplier
$-1$ at two can be paired with a nonsquare at $p$.
The former acts affinely with order at most two. The latter
acts on the nonzero labels with order $p-1=T\ge4$. This too
contradicts the bijection, proving the claim.

\subsection{Reduction to the finite list}

The remaining signed multiplicities for $D=2$ are $z_0$ at $1$,
$z_-$ at $-1$, and $z_{p,j}$ at $\zeta_p^j$, $1\le j<p$.
Cyclotomic irreducibility for each $p$ gives
\[
       z_{p,j}=z_p,\qquad z_0-z_-=\sum_p z_p,\qquad
       t_p\mid z_p,\quad T\mid z_- .
\]
Indeed the first equality follows by collecting the coefficients
of the powers of $\zeta_p$ over the field of the other roots.
The divisibilities are the orbit calculations above.

Together with its conjugate class, each unit of multiplicity in
our class accounts for one dimension. Reproduce the signed
difference by taking $z_0$ copies of the first entry of the list,
$z_-/T$ copies of the second, and $2z_p/t_p$ copies of the entry
for $p$, putting negative coefficients on the other side.
This uses exactly the uncancelled dimensions on each side.
The second coordinates agree by the displayed relation. All
cancelled terms can be replaced by equal numbers of the first
entry on both sides. Do the same for classes with identical
powered spectra, whose Galois orbits contribute equal integral
dimensions. For the supersingular class use its actual list
decomposition.

A nonzero difference from a nonsupersingular class cannot disappear
in this replacement. Its total uncancelled dimension across the
two sides exceeds $g$. Indeed a nonzero odd contribution costs
at least $(p-1)t_p>2g/3$ and a negative sign costs $T>g/2$.
If only one such contribution occurs, the scalar term forced
by the relation would give at least $P_p$ or $2T$ dimensions
on one side, impossible. Thus at least two occur. Cancelling
the resulting list difference would require at least the same
total dimension again, exceeding $2g$. This proves sufficiency
and completes the proof of Theorem~\ref{thm:one-trace}.

\begin{corollary}
In fixed dimension $g\ge4$, after the preliminary divisibilities,
form the numbers $P_p+P_{p'}$ for unordered pairs of odd primes,
allowing repetition, with $\varphi(P_p)+\varphi(P_{p'})\le2g$.
Include $4T$ once if $T\le g$. The last test in
Theorem~\ref{thm:one-trace} is exactly that these numbers be
pairwise distinct.
\end{corollary}

\begin{proof}
Relative to $2g$, the loss in the second coordinate is $P_p$ per
odd entry and $4T$ for the negative sign. Each odd entry costs
more than $g/3$ dimensions and the sign costs more than $g/2$.
Thus the positive even losses are precisely the indicated numbers.
Odd losses are $P_p\le3g$ or $P_p+4T>3g$, with no repetitions.
\end{proof}

\end{document}